\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,mathtools,mathrsfs}
\usepackage[margin=1.08in,headheight=14pt]{geometry}
\usepackage{needspace,enumitem,xurl}
\usepackage[svgnames]{xcolor}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\usepackage{etoolbox}
\usepackage{orcidlink}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{slashbig}{002F}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{circleplustext}{2295}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circlemultiplytext}{2297}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{bracehtipdownleft}{23DF}
  \pdfglyphtounicode{bracehtipdownright}{23DF}
  \pdfglyphtounicode{bracehtipupleft}{23DE}
  \pdfglyphtounicode{bracehtipupright}{23DE}
  \pdfglyphtounicode{mapsto}{21A6}
  \pdfglyphtounicode{arrowhookleft}{21AA}
\fi
\hypersetup{
  pdfauthor={Xiang Fan},
  pdftitle={Generalized Whittaker models, wavefront sets and Goldie rank for real reductive groups},
  pdfsubject={Representations of real reductive Lie groups},
  pdfkeywords={Generalized Whittaker models, wavefront cycles, Goldie rank polynomials, strict exactness, local descent},
  colorlinks=true,allcolors=Navy,breaklinks=true}
\allowdisplaybreaks[2]
\setlist[enumerate]{label=(\arabic*),ref=\arabic*,leftmargin=2.1em,
  itemsep=.25em,topsep=.45em}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\begin{document}
\title[Whittaker models, wavefront sets and Goldie rank]{Generalized Whittaker models, wavefront sets\\
 and Goldie rank for real reductive groups}
\author[Xiang Fan]{Xiang Fan\\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\patchcmd{\authors}{\\,}{\,}{}{}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{fanx8@mail.sysu.edu.cn}
\begin{abstract}\mathversion{normal}
For irreducible Casselman--Wallach representations of real
reductive groups we prove the analogue of the M\oe glin--Waldspurger
theorem conjectured by Gourevitch and Sahi. The wavefront set
equals the Whittaker support (Conjecture~5.1 of the 2025 Kunming
list), and each coefficient of the wavefront cycle equals the
corresponding generalized Whittaker multiplicity.

We answer the support question of Gomez, Gourevitch and Sahi
(2021, \S1.3, Question~(6)). For any Casselman--Wallach representation
the model is nonzero exactly on the union of the real closures of
the orbits in the Whittaker support. At each maximal orbit the
multiplicity equals the local character coefficient, even when the leading
term misses that orbit. All other nonzero models are infinite dimensional.

We prove their 2017 exactness conjecture over $\mathbb R$ using a
regularized period. The Hausdorff Whittaker quotient is strictly
exact on smooth Fr\'echet representations of moderate
growth.

The Goldie rank formula proposed in the Kunming list
(Section~5, Problem~3) fails already for $\mathrm{SL}_3(\mathbb R)$. Consider a coherent
family on a finite central cover of an open subgroup of the real
points of a connected reductive algebraic group. On the closed
integral chamber the multiplicity at a given orbit is a fixed
nonnegative integer times the Goldie rank polynomial if and only
if it is finite at the regular irreducible base point.

For real classical groups and metaplectic covers we consider
irreducible representations with generic $L$-parameters, genuine
in the covering case. We prove the Descent and
Generalized Whittaker Conjecture of Jiang, Liu, Luo, Ma and Zhang (Conjecture~1.3)
and deduce their Wavefront Set Conjecture (Conjecture~1.1).
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Does the character determine every Whittaker multiplicity?
At a real nilpotent covector $\xi$, the
\emph{generalized Whittaker model} consists of continuous linear
forms transforming by $\exp U\mapsto e^{i\xi(U)}$ on a polarized
subgroup \cite[Definition~2.4 and Lemma~2.8]{GS}.

Over a $p$-adic field M\oe glin and Waldspurger
\cite[Theorem~I.16 and Corollary~I.17]{MW} and Varma
\cite[Theorem~1]{Var} recovered the maximal orbits admitting models
and their multiplicities from the local character expansion.
Gourevitch and Sahi
\cite[following Theorem~A]{GS} conjectured both formulas over the
reals. Theorem~\ref{th:tri} and Corollary~\ref{cor:all} prove them
for irreducible Casselman--Wallach representations \cite[\S1]{SZ},
including Conjecture~5.1 of the Kunming list \cite[\S5]{OP}.
Gourevitch and Sahi also allow direct sums, where two maximal
orbits can have different dimensions and require different terms.

Can every Whittaker functional on a closed subrepresentation
extend equivariantly? Theorem~\ref{th:exact} proves the exactness
conjecture of Gomez, Gourevitch and Sahi \cite[end of \S1.2]{GGS}
over $\mathbb R$.

Problem~3 of the Kunming list \cite[\S5]{OP} asks for proportionality
to the Goldie rank polynomial \cite[(1.1e)]{MPV}.
At an irreducible base point with trivial Weyl stabilizer,
Theorem~\ref{th:goldie} shows that the only obstruction is infinite
multiplicity. For real classical groups with generic parameters
\cite[\S3.1]{JLZ}, Theorem~\ref{th:desc} proves the descent
conjecture of Jiang, Liu, Luo, Ma and Zhang and hence their
Wavefront Set Conjecture
\cite[Conjectures~1.3 and~1.1, Corollary~1.6]{JLLMZ}.

\Needspace{6\baselineskip}
\subsection{Multiplicities at real nilpotent orbits}
Let $G$ be a \emph{real reductive Lie group} in the sense of
Sun and Zhu \cite[\S1]{SZ}. Thus $G$ has finitely many
components, its Lie algebra $E$ is reductive, and the connected
subgroup with Lie algebra $[E,E]$ has finite center.
Let $\pi$ be a nonzero \emph{Casselman--Wallach representation} of $G$.
Thus $\pi$ is a smooth Fr\'echet representation of
\emph{moderate growth} \cite[\S1]{SZ} with two finiteness
properties. It is \emph{admissible}, meaning that each irreducible
type of a maximal compact subgroup occurs with finite multiplicity,
and the center of the enveloping algebra acts through a
finite-dimensional quotient. Such representations have finite length.

Write $\Theta_\pi$ for the \emph{distribution character} of $\pi$,
the trace of the integrated representation. We work with the closed
\emph{wavefront cone}
\[
 \mathcal C(\pi):=\{0\}\cup\operatorname{WF}_1(\Theta_\pi)\subset E^* .
\]
Here $\operatorname{WF}_1$ is the smooth \emph{wavefront fiber} at
the identity \cite[\S3.1]{Mat92}. A nonzero direction belongs to
this fiber if no smooth cutoff equal to one near the identity makes
the Fourier transform rapidly decreasing in an open cone about that
direction. We use exponential coordinates and the phase $e^{-i\eta(X)}$.
We order real orbits by inclusion of their closures in the ordinary
topology.

Use an invariant nondegenerate symmetric form to identify $E$ with
$E^*$. A \emph{nilpotent covector} $\xi$ corresponds to an element
$f\in[E,E]$ with nilpotent adjoint action.
For $\mathcal O=G\xi$, choose a real $\mathfrak{sl}_2$-triple
$(e,h,f)$, so $[e,f]=h$, $[h,e]=2e$ and $[h,f]=-2f$.
On the $1$-eigenspace of $\operatorname{ad}h$ choose a Lagrangian
$\mathfrak l$, a maximal isotropic subspace for $(X,Y)\mapsto\xi([X,Y])$.
The resulting \emph{polarization} is the sum of $\mathfrak l$
and all eigenspaces of degree at least two. Let $M$ be its exponential
and put $\psi_\xi(\exp U):=e^{i\xi(U)}$.
We use the positive character convention of Gomez and Zhu
\cite[Definition~3.7 and Lemma~4.8]{GZ}, with their grading
element equal to $-h$. The model is
the continuous dual of the \emph{Hausdorff quotient} by the character relations,
\begin{equation}\label{eq:polar}
 \operatorname{Wh}_{\mathcal O}(\pi)
   :=\operatorname{Hom}^{\mathrm{cont}}_M(\pi,\mathbb C_{\psi_\xi}),
 \qquad
 \pi_{M,\psi_\xi}:=\pi\big/\overline{\langle\pi(n)v-\psi_\xi(n)v:
                                     n\in M,\ v\in\pi\rangle}.
\end{equation}
At zero we take $M=\{1\}$. We discuss the choices and the tensor
product convention in Section~\ref{sec:exact}.

To recover a multiplicity, write the homogeneous expansion of
the character as $t\to\infty$ in the form
\[
 \Theta_\pi(\exp(X/t))\sim\sum_b t^b\theta_b(X),\qquad
 \theta_b(X)=\int_{E^*} e^{i\eta(X)}\,d\nu_b(\eta).
\]
Here $\nu_b$ is a distribution and need not be a measure.
Let $\mathcal O$ be a maximal orbit in $\mathcal C(\pi)$ and
write $2d=\dim\mathcal O$. The term that counts the functionals
at $\mathcal O$ is the coefficient of $t^d$, even if higher
powers of $t$ occur. We will show that near each $\xi\in\mathcal O$
\begin{equation}\label{eq:localm}
 \nu_d=m_{\mathcal O}(\pi)\,\mu_{\mathcal O},
 \qquad
 d\mu_{\mathcal O}:=(2\pi)^{-d}\left|\omega^d/d!\right|,
\end{equation}
where the symplectic form $\omega$ at $\xi$ is induced by
$(X,Y)\mapsto\xi([X,Y])$. Thus the \emph{orbital coefficient}
$m_{\mathcal O}(\pi)$ is determined locally.

\begin{mainthm}\label{th:tri}
Let $\pi$ be a nonzero Casselman--Wallach representation of $G$.
For every real nilpotent orbit $\mathcal O$ we have
\begin{equation}\label{eq:trich}
 \dim\operatorname{Wh}_{\mathcal O}(\pi)=
 \begin{cases}
 m_{\mathcal O}(\pi) & \text{if $\mathcal O$ is maximal in $\mathcal C(\pi)$},\\
 \infty & \text{if $\mathcal O\subset\mathcal C(\pi)$ is not maximal},\\
 0 & \text{if $\mathcal O\cap\mathcal C(\pi)=\varnothing$}.
 \end{cases}
\end{equation}
The coefficients in the first line are positive integers.
\end{mainthm}

Let $W(\pi)$ be the set of real nilpotent orbits with nonzero model.
Its maximal elements form the \emph{Whittaker support}
$\mathrm{WS}(\pi)$. Write $\max_{\mathbb R}$ for the maximal
orbits in the real closure order. Theorem~\ref{th:tri} gives
\begin{equation}\label{eq:support}
 \mathrm{WS}(\pi)=\max_{\mathbb R}\mathcal C(\pi),\qquad
 \mathcal C(\pi)=\bigcup_{\mathcal O\in\mathrm{WS}(\pi)}
                         \overline{\mathcal O}
                =\bigcup_{\mathcal O\in W(\pi)}\mathcal O .
\end{equation}

\subsection{Whittaker support and the leading term}
Following Gourevitch and Sahi \cite[\S4.1]{GS}, we reserve
\emph{wavefront set} $\mathrm{WF}(\pi)$ for the maximal orbits
with nonzero coefficient in the leading term of the real character
expansion. We use our orbit labels throughout. For irreducible $\pi$,
Corollary~\ref{cor:all} shows that all maximal orbits in
$\mathcal C(\pi)$ have the same dimension and occur in this term.
Thus
\[
  \mathrm{WF}(\pi)=\mathrm{WS}(\pi),\qquad
  m_{\mathcal O}(\pi)=\dim\operatorname{Wh}_{\mathcal O}(\pi)
       \quad(\mathcal O\in\mathrm{WF}(\pi)).
\]
These are the two assertions conjectured by Gourevitch and Sahi,
with the measure in \eqref{eq:localm} and the character convention
translated in Section~\ref{sec:exact}. The first also gives the
comparison proposed by Jiang, Liu, Luo, Ma and Zhang
\cite[after (1.3)]{JLLMZ}. The Kunming list \cite[\S5]{OP}
uses $\mathrm{WF}$ for the union of the orbit closures. In that
notation \eqref{eq:support} gives both the equality of maximal
orbits and the equality of the corresponding closed sets.

For a direct sum on $\mathrm{SL}_2(\mathbb R)^3$,
Example~\ref{ex:mixed} gives two incomparable maximal orbits
of dimensions four and two. One summand has a discrete series
on each of the first two factors, the other on the third.
Both models are one-dimensional. The leading term detects only
the four-dimensional orbit. At the two-dimensional orbit
the coefficient \eqref{eq:localm} comes from the next homogeneous
term. Thus one must localize before taking the leading term.

Matumoto showed that a nonzero algebraic Whittaker functional forces the
complexified covector to lie in the common zero set of the
highest-degree parts of the operators annihilating the module
\cite[Corollary~4]{Mat87}. For linear real reductive
groups he proved the nonvanishing criterion for the nilpotent
orbits of largest possible dimension \cite[Theorem~A]{Mat92}.
When the \emph{Gelfand--Kirillov dimension} equals the dimension
of the unipotent radical of a minimal parabolic, he also related
these multiplicities to the leading term \cite[Theorem~C]{Mat92}.
For a finitely generated module, apply products of at most $n$
Lie algebra elements to a finite generating set. The dimension
of their span is eventually polynomial in $n$, and its degree
is the Gelfand--Kirillov dimension \cite[\S3.2]{Prem07}.
For general linear groups Gomez, Gourevitch and Sahi
\cite[Theorem~E and Remark~1.2.2]{GGS} proved the criterion for
all orbits and asked how far it extends. Theorem~\ref{th:tri}
extends it to all real reductive groups in the category under
consideration. Formula \eqref{eq:support} answers their later
question of how to recover all model orbits from the maximal ones
\cite[\S1.3, question~(6)]{GGS20}.
For connected reductive algebraic groups over finite extensions of
$\mathbb Q_p$, Deng \cite[Theorem~1.1]{Deng} proves the analogous criterion
for smooth admissible representations of finite length.

For irreducible $\pi$ the formal sum of the maximal real orbits
weighted by their coefficients is the \emph{wavefront cycle}
\cite[(1.2)]{SV00}.
Two orbits with the same complexification can have different
coefficients, as in Section~\ref{sec:signs}.
In the setting of Schmid and Vilonen \cite[(1.1)--(1.3) and
Theorem~1.4]{SV00}, the Kostant--Sekiguchi correspondence
identifies it with the \emph{associated cycle} of the underlying
module. Take a filtration invariant under a maximal compact subgroup
and good in the sense that the associated graded module is finitely
generated over the symmetric algebra. Count each irreducible
component of its support with the length of the module at its
generic point. Each such length therefore counts independent
Whittaker functionals.

\subsection{Exactness and the regularized period}
Let $\tau$ be a closed subrepresentation of $\pi$.
To extend every Whittaker functional from $\tau$ to $\pi$,
it suffices to embed $\tau_{M,\psi_\xi}$ topologically in
$\pi_{M,\psi_\xi}$. Even injectivity requires proof, since
we take the closures of the relations in two different spaces.
We say that a sequence of Fr\'echet spaces is
\emph{strictly exact} if it is exact and the maps induce
topological isomorphisms from the quotients by their kernels
onto their images. For a Casselman--Wallach representation
$\pi$, write $\pi^\vee$ for its \emph{smooth contragredient},
the Casselman--Wallach representation paired with $\pi$ by a
nondegenerate continuous invariant bilinear form
\cite[\S2, (2)]{SZ}. To define the \emph{regularized period}, integrate a
matrix coefficient against $\psi_\xi^{-1}$ on $M$ and take
the limit over expanding smooth cutoffs as in \eqref{eq:period}.

\begin{mainthm}\label{th:exact}
For every real nilpotent orbit $\mathcal O=G\xi$ and every choice
of $M$ in \eqref{eq:polar}, the functor $\pi\mapsto\pi_{M,\psi_\xi}$
takes short exact sequences of
smooth Fr\'echet representations of moderate growth to strictly
exact sequences of Fr\'echet spaces. Its continuous dual
$\operatorname{Wh}_{\mathcal O}$ is exact as a contravariant
functor to vector spaces. In the Casselman--Wallach category the representations
with finite-dimensional model form a \emph{Serre subcategory},
that is, they are closed under subobjects, quotients and extensions.

If $\pi$ is Casselman--Wallach, the regularized period gives a
nondegenerate pairing
\[
       \pi_{M,\psi_\xi}\ \times\
       (\pi^\vee)_{M,\psi_\xi^{-1}}\longrightarrow\mathbb C
\]
of the quotients for opposite characters.
The image of each side is weak-$*$ dense in the continuous
dual of the other. If the model is finite dimensional, the pairing is perfect.
\end{mainthm}

For nondegenerate unitary characters of the unipotent radical
of a minimal parabolic, Casselman, Hecht and Mili\v ci\'c
\cite[\S1 and Theorem~8.2]{CHM} proved exactness and finite
dimensionality on smooth representations of moderate growth and
finite length for groups of \emph{Harish-Chandra class}. The
additional group condition is that each element act by an inner
automorphism on $E_{\mathbb C}$. Nondegeneracy means that the
differential is nonzero on each simple restricted root space.
For general linear groups, Gomez, Gourevitch and Sahi
\cite[Corollary~G(i)]{GGS} proved that the model functor is exact
and faithful on the Serre quotient obtained by restricting the
cone $\mathcal C(\pi)$ to the closure of one orbit and dividing
out representations supported on its boundary.
Gourevitch and Sahi \cite[\S1]{GS} conjectured exactness of the
quotient functor at least for admissible representations for which
every orbit in $W(\pi)$ lies in $\overline{\mathcal O}$.
Theorem~\ref{th:exact} imposes no condition on the support
and requires no admissibility for exactness.
Thus Whittaker functionals extend even at orbits in the proper
boundary of a maximal orbit, where the model is infinite
dimensional.

\subsection{From traces to ranks}
How can a trace count independent linear forms? We construct
finite-rank idempotents and compute their traces from the
character. Whittaker functionals then test the images of these
idempotents.
At frequency $t^2\xi$ we localize to a ball of radius $t^{-1}$
about the identity. The commutator in the local group
law survives at precisely this scale. It gives translations and
modulations on a Euclidean space of half the orbit dimension.
At a maximal orbit we choose a function whose integral against
these operators is a rank-one projection. Using this function as the amplitude in the
localized integral on the group gives an approximate idempotent
on a Hilbert realization of $\pi$. We correct it by a convergent power series.
The trace of the resulting idempotent tends to $m_{\mathcal O}(\pi)$.
Since the trace is its rank, equality holds for all large $t$.
No invariant Hilbert norm is required.

We first test translates of independent model functionals on
the images of these idempotents. This bounds the number of
functionals by the rank. For the reverse inequality we insert
the regularized period between two localized operators.
The resulting operator is injective on the image of the idempotent.

At a boundary point we keep the period fixed and localize the
two operators at a nearby point of a larger orbit.
A transverse slice lets us do this without changing the
character on $M$ (Section~\ref{sec:period}). The extra symplectic
directions now allow projections of arbitrarily large rank.
Thus the same argument gives both the exact coefficient at a
maximal orbit and infinite multiplicity on its proper boundary.

To extend functionals we smooth the period on just one side.
This gives operators from the quotient to the representation
whose composites with the quotient map tend to the identity.
To compare the quotient topologies of a subrepresentation
and its ambient representation we must bound the seminorms
of the lifts. The argument in Section~\ref{sec:exact} improves the
accuracy of the approximation without increasing the exponent
in the growth bound for the lift. Using two different scales
then gives the closed embedding required for exactness.

\subsection{Goldie rank in coherent families}
How does a finite multiplicity vary when we change the
\emph{infinitesimal character}, the character by which the center
of the enveloping algebra acts? Here we take $G$ to be a finite
central cover of an open subgroup of the real points of a
connected reductive algebraic group. The Harish-Chandra
isomorphism labels infinitesimal characters by orbits of the
complex Weyl group on the dual of a Cartan subalgebra, with the
half-sum of positive roots included in the parameter. A \emph{regular parameter}
is one with trivial Weyl stabilizer.
Take $\pi_{\lambda_0}$ irreducible at a regular parameter $\lambda_0$.

Consider the \emph{coherent family} through $\pi_{\lambda_0}$
in the sense of Barbasch, Ma, Sun and Zhu
\cite[Definition~3.2 and the beginning of \S4]{BMSZ}. Its members
are virtual classes, that is, formal integral sums of irreducible
classes, indexed by a translate of the chosen analytic weight
lattice. At $\lambda$ these classes belong to the category with
generalized infinitesimal character $[\lambda]$, in which some
power of the kernel of that character acts by zero.
Tensoring with a finite-dimensional representation used for
translation gives the sum of the classes shifted by its weights,
counted with multiplicity. The precise lattice and identity are
given in Section~\ref{sec:chamber}.

We use the \emph{closed integral chamber} $\mathscr D$ through $\lambda_0$.
On the parameter lattice we require
$\langle\lambda,\alpha^\vee\rangle\geqslant0$ whenever
$\langle\lambda_0,\alpha^\vee\rangle$ is a positive integer.
On $\mathscr D$ each member $\pi_\lambda$ is irreducible or zero
\cite[(4.4) and Lemma~4.7]{BMSZ}.

Let $X_\lambda$ be its \emph{Harish-Chandra module}, the vectors
finite under a maximal compact subgroup, and let $U$ be the
enveloping algebra of the complexified derived Lie algebra.
For a prime ring $R$ that is Noetherian on both sides, the
\emph{classical ring of fractions} is obtained by inverting all
elements for which left and right multiplication are injective.
It is a full matrix ring over a division ring. The matrix size
is the \emph{Goldie rank} of $R$ \cite[\S1.3]{Prem}.
We use the \emph{Goldie rank polynomial} in the normalization
of Mehdi, Pand\v zi\'c and Vogan \cite[(1.1e)]{MPV},
\[
 p(\lambda):=\operatorname{Grk}(U/\operatorname{Ann}_U X_\lambda)
        \qquad(\lambda\in\mathscr D,\ \pi_\lambda\ne0),
\]
with value zero at a vanishing member.

Problem~3 of the Kunming list \cite[\S5]{OP} asks whether a single constant multiple of $p$ gives the model
dimension at a fixed orbit throughout the chamber.
This can fail even for $\mathrm{SL}_3(\mathbb R)$ at a regular
integral parameter. The next theorem identifies the obstruction.

\begin{mainthm}\label{th:goldie}
The set $\mathcal C(\pi_\lambda)$ is constant on the nonzero
members in $\mathscr D$. For a fixed real nilpotent orbit
$\mathcal O$, a finite constant $c_{\mathcal O}$ satisfying
\begin{equation}\label{eq:question}
 \dim\operatorname{Wh}_{\mathcal O}(\pi_\lambda)
    =c_{\mathcal O}\,p(\lambda)\qquad(\lambda\in\mathscr D)
\end{equation}
exists if and only if the model is finite dimensional at
$\lambda_0$. In that case
\[
 c_{\mathcal O}=\frac{\dim\operatorname{Wh}_{\mathcal O}(\pi_{\lambda_0})}
 {p(\lambda_0)}\in\mathbb Z_{\geqslant0}.
\]
\end{mainthm}

In particular, dividing the wavefront cycle by the Goldie
rank gives a constant integral cycle, even on a wall where
the representation survives. For an orbit on the proper real
boundary every nonzero member has infinite-dimensional model.
A member killed by translation has all multiplicities zero.
For each orbit with finite model at the base point,
Section~\ref{sec:answer} also gives a signed polynomial on
the whole parameter lattice and computes the dimension after
translation to a face and back.

To see the obstruction for $\mathrm{SL}_3(\mathbb R)$, take an irreducible
representation $\pi$ and consider the condition
\[
 \ell\left(\pi\left(\begin{smallmatrix}1&x&y\\0&1&0\\0&0&1
                   \end{smallmatrix}\right)v\right)=e^{ix}\ell(v)
                    \qquad(x,y\in\mathbb R).
\]
This is the model for the orbit $(2,1)$. Gourevitch and Sahi
\cite[Example~2.10(ii), (9)]{GS} give this polarization for
$\mathrm{GL}_3$ with neutral element $\operatorname{diag}(1,-1,0)$.
The same subgroup lies in $\mathrm{SL}_3$.
The \emph{classical Whittaker condition}, for the regular orbit
$(3)$, prescribes equivariance on the full upper unitriangular
group for $n\mapsto e^{i(n_{12}+n_{23})}$. It determines a
functional up to scalar if one exists \cite[Introduction, following Theorem~A]{Mat92}.
Restricting to the smaller subgroup leaves the $n_{23}$-direction
free. Translating a nonzero classical functional by
$\operatorname{diag}(t,t,t^{-2})$, $t>0$, gives independent
solutions with distinct frequencies $t^3$ in that direction.
Even with the infinitesimal character of the trivial representation,
the dimension can be zero, one or infinity
(Section~\ref{sec:counter}).

Matumoto studied parabolic models of complex semisimple groups
with a birational moment map and an admissible character
\cite[Introduction, definition of admissibility]{Mat90}.
He characterized finite positive multiplicity for integral
infinitesimal character and obtained harmonic multiplicity
polynomials from regular integral parameters
\cite[Theorems~A and~B]{Mat90}.
Mehdi, Pand\v zi\'c and Vogan \cite[(1.1e)--(1.1g) and the
following paragraph]{MPV} explain why the multiplicities in the
associated cycle are scalar multiples of the Goldie rank polynomial.
Where the cycle comparison of Schmid and Vilonen applies,
Theorem~\ref{th:tri} identifies those multiplicities with model
dimensions.

Why is the ratio in Theorem~\ref{th:goldie} an integer for the
actual Goldie rank? We realize Whittaker functionals as constant
polynomials. In translating the parameter, we project onto a
generalized infinitesimal character. This projection has two ranks,
one on the constants and one over the classical ring of fractions. Lemma~\ref{lem:div} compares them
by a single change of scale. The comparison also works at a
singular parameter.

\subsection{First descent and maximal orbits}
Let $G$ be $\mathrm U(P,Q)$, $\mathrm{SO}(P,Q)$,
$\mathrm{Sp}_{2n}(\mathbb R)$ or its metaplectic double cover
$\mathrm{Mp}_{2n}(\mathbb R)$. Let $\pi$ be an irreducible
Casselman--Wallach representation, \emph{genuine} in the
metaplectic case, so that the nonidentity element of the covering
kernel acts by $-1$. We assume that the local $L$-parameter of
$\pi$ is \emph{generic} in the sense of Jiang, Liu and Zhang
\cite[\S3.1, (3.2) and the paragraph following it]{JLZ}.
Thus the \emph{Vogan packet}, the union of the local packets over
the pure inner forms, contains a member with a classical Whittaker
model on the quasisplit form. The conjugacy class of the Borel
subgroup and nondegenerate character defining this model is a
\emph{Whittaker datum} \cite[Introduction and \S1.2]{AA}. For the cover one uses
the corresponding parameter for the split odd special orthogonal
group.

Genericity of the parameter need not give a classical model
for $\pi$ itself. In a discrete series packet of a quasisplit
group, Adams and Afgoustidis
\cite[Theorem~2.1]{AA} identify the members admitting a classical
model with the Whittaker data and with the regular real nilpotent
orbits. The comparison below also applies to the other members
of the packet and to the pure inner forms.

Under a nilpotent triple the defining space decomposes into
irreducible $\mathfrak{sl}_2$-modules tensored with multiplicity
spaces carrying forms \cite[\S2.1 and Definition~2.4]{JLLMZ}.
A \emph{row} $a$ is one nondegenerate irreducible summand,
including the form on its multiplicity line. Its length is its
dimension over the field of scalars. A Jordan block by itself
need not be nondegenerate.

To remove $a$, let the nilpotent element act by this single
block and by zero on the orthogonal complement. Its
\emph{twisted Jacquet module} $J_a(\pi)$ is the quotient in
\eqref{eq:polar} with the action of the group of the complement
transported from the oscillator realization
\cite[(2.6) and \S2.3]{JLLMZ}. For a row of length one this is
restriction to that group.

Throughout the descent, irreducible quotients are continuous
Casselman--Wallach quotients. Choose a quotient of $J_a(\pi)$
whose parameter is generic and repeat the procedure on the
complement.
Require the lengths to be nonincreasing and the rows to exhaust
the space.
Write $D(\pi)$ for the resulting \emph{descent wavefront set},
the real orbits of these orthogonal sums
\cite[Definition~2.4]{JLLMZ}.
A row is at \emph{first occurrence} if its module admits an
irreducible quotient and no longer row has this property.
We impose no genericity condition on the quotient in this test.

We compare real orbits in two ways. Besides the real closure
order we use the \emph{stable order}
\cite[Definition~2.2]{JLLMZ}, which compares the Zariski
closures of the complexified orbits. This is a preorder on real
orbits. We retain every real orbit present over a maximal
complexification.

\begin{mainthm}\label{th:desc}
For these groups and parameters the maximal elements of $D(\pi)$
and $W(\pi)$ agree for both the real and the stable order.
All four sets consist precisely of the orbits obtained by taking
first occurrences at every step.

Fix a row $a$ at first occurrence and a maximal orbit in $W(\pi)$,
$\mathcal O=a\oplus\mathcal O'$. Every irreducible quotient of
$J_a(\pi)$ has a model for $\mathcal O'$. Let $H$ be the residual
group and $R_a$ the intersection of the kernels of all maps onto
irreducible Casselman--Wallach quotients. Then
\begin{equation}\label{eq:weighted}
 \begin{aligned}
   \sum_{\sigma}
   \dim\operatorname{Hom}^{\mathrm{cont}}_H(J_a(\pi),\sigma)
       \,\dim\operatorname{Wh}_{\mathcal O'}(\sigma)
     &= m_{\mathcal O}(\pi)-\dim\operatorname{Wh}_{\mathcal O'}(R_a)\\
     &\leqslant m_{\mathcal O}(\pi),
 \end{aligned}
\end{equation}
where $\sigma$ runs through the isomorphism classes of irreducible
Casselman--Wallach quotients of $J_a(\pi)$. This set is finite.
\end{mainthm}

Jiang, Liu and Zhang formulated the Wavefront Set Conjecture
\cite[Conjectures~1.2 and~5.14]{JLZ}. It predicts that the
maximal orbits read from the parameter, from the character and
from the Whittaker models agree in the order on complexified
orbits. Jiang, Liu, Luo, Ma and Zhang
\cite[Conjectures~1.1 and~1.3]{JLLMZ} added the real closure
order and proposed a comparison with successive descents.
Their comparison theorem \cite[Theorem~1.5]{JLLMZ} proves the
wavefront set identities when the
component group of the parameter is trivial. Otherwise the maximal orbits
for the real order agree on the parameter and character sides.
Each of these orbits is maximal for the stable order on the model side.

Theorem~\ref{th:desc} proves the descent conjecture over
$\mathbb R$. The reduction of Jiang, Liu, Luo, Ma and Zhang
\cite[Corollary~1.6]{JLLMZ} gives both wavefront set identities
for the groups and parameters above. Taking real closures of the
maximal descent orbits now recovers all model orbits by
Theorem~\ref{th:tri}.

At each step Chen, Jiang, Liu and Zhang
\cite[(1.4)--(1.5) and Theorems~1.4 and~1.5]{CJLZ} determine the largest
occurring length and the set of irreducible quotients over all
rows of that length from the parameter.
Jiang, Liu and Zhang describe the successive descents of the
parameter \cite[\S\S5.1--5.2 and (7.12)]{JLZ}. Their description fixes the
row lengths independently of the choices of quotients. The composition law in Appendix~\ref{sec:comp}
puts the orbit of each such chain in $W(\pi)$. Its dimension
now suffices to prove maximality (Section~\ref{sec:first}).

How much of a maximal model comes from the irreducible quotients
at first occurrence? For a fixed pair of representations Jiang,
Sun and Zhu \cite[\S2 and Theorem~A]{JSZ} prove uniqueness for their
Bessel models, and Liu and Sun \cite[\S1, Theorem~A]{LiuSun} do so
for Fourier--Jacobi models. In \eqref{eq:weighted} the contributions
of all quotients for a fixed first row embed as a direct sum
in one model. The residual model on the common kernel of the quotient maps
measures the deficit.
Here it matters that Theorem~\ref{th:exact} applies even when the
descent module is not admissible. In the setting of
Theorem~\ref{th:goldie} the bound is $c_{\mathcal O}p(\lambda)$.
For the holomorphic discrete series of $\mathrm U(P,Q)$, $P,Q>0$,
realized on square-integrable holomorphic sections,
Theorem~\ref{th:equal} gives equality, with $c_{\mathcal O}=1$.
For example, on $\mathrm U(2,2)$ we obtain three distinct
quotients contributing one line each to a three-dimensional
model. No single quotient accounts for the entire model.

\medskip
Section~\ref{sec:exact} proves Theorem~\ref{th:exact} independently
of the character expansion. Sections~\ref{sec:packets}--\ref{sec:primitive}
prove Theorem~\ref{th:tri} and identify the leading term.
Translation in Sections~\ref{sec:chamber}--\ref{sec:answer} and
descent in Sections~\ref{sec:desc}--\ref{sec:quotients} meet
in the unitary case in Section~\ref{sec:equality}.
\section{The regularized period and strict exactness}\label{sec:exact}

The same oscillatory integral over the polarized subgroup
serves two purposes. Applied to a matrix coefficient, it pairs
a Casselman--Wallach representation with its contragredient.
After smoothing in one variable, it gives approximate lifts
from the Whittaker quotient of any smooth Fr\'echet representation
of moderate growth. These lifts prove the exactness assertion
in Theorem~\ref{th:exact} without using the character.

Fix a maximal compact subgroup $K$ of $G$. Recall that a Harish-Chandra
module is a finitely generated $(E_{\mathbb C},K)$-module with
finite $K$-multiplicities. The moderate growth condition says
that for each continuous seminorm $p$ there is a bound
\[
 p(\pi(g)v)\leqslant q(v)
      \big(\|\iota(g)\|_{\mathrm{HS}}^2+\|\iota(g^{-1})\|_{\mathrm{HS}}^2\big)
\]
for some continuous seminorm $q$ and finite-dimensional continuous
representation $\iota$ \cite[\S1]{SZ}. The square of the
\emph{Hilbert--Schmidt norm} of an operator $T$ is
$\sum_j\|T u_j\|^2$ for any orthonormal basis $(u_j)$.
We use the Casselman--Wallach equivalence
given by passage to $K$-finite vectors \cite[\S1]{SZ}.
In particular the subquotients in a composition series have their
usual closed subspace and quotient topologies.

\subsection{The polarized model}
Identify $E$ and $E^*$ by a nondegenerate invariant symmetric form
$B_E$. On $[E,E]$ one may use the Killing form
$\operatorname{Tr}(\operatorname{ad}X\operatorname{ad}Y)$.
On the center one can average an inner product over the finite
group $G/G^\circ$.
For the nilpotent covector $\xi=B_E(f,\cdot)$ use the triple
$(e,h,f)$ of the introduction. Write $E_j$ for the $j$-eigenspace of
$\operatorname{ad}h$ and $E_{\geqslant j}$ for the sum in degrees
at least $j$. The covector $\xi$ vanishes off degree two. The form
$\omega_\xi(X,Y):=\xi([X,Y])$ is symplectic on $E_1$, since
$\operatorname{ad}f:E_1\to E_{-1}$ is an isomorphism.
Choose a Lagrangian subspace $\mathfrak l\subset E_1$ and put
\[
 \mathfrak n:=\mathfrak l\oplus E_{\geqslant2},\qquad
 M=\exp\mathfrak n,\qquad
 \lambda_M(\exp U):=\xi(U).
\]
The exponential map identifies $\mathfrak n$ with the closed
subgroup $M$. Indeed the Baker--Campbell--Hausdorff law on this
nilpotent algebra integrates the inclusion into $E$, and the
polynomial logarithm in the adjoint representation recovers $U$
since $\operatorname{ad}$ is injective on $\mathfrak n$.
Isotropy gives $\xi([\mathfrak n,\mathfrak n])=0$, so $\lambda_M$
is additive.

Our model \eqref{eq:polar} uses the positive character as in Gomez
and Zhu \cite[Definition~3.7 and Lemma~4.8]{GZ} for classical groups,
with grading element $-h$ in their convention. To translate to the
additive character $x\mapsto e^{2\pi ix}$, set $\varphi=-\xi/(2\pi)$.
Then $\chi_\varphi=\psi_\xi^{-1}$. Gomez, Gourevitch and Sahi
\cite[(7), Definition~2.5.1 and Lemma~2.5.2]{GGS} take
$\operatorname{Hom}_M(\pi,\chi_\varphi^{-1})$.
Gourevitch and Sahi \cite[(1), Notation~1.1, Definition~2.4 and
Lemma~2.8]{GS} take the Hausdorff quotient
$(\pi\otimes\chi_\varphi)_M=\pi_{M,\psi_\xi}$.
These comparisons apply in their respective group categories.
With this label $e^{-2\pi i\varphi(X)}=e^{i\xi(X)}$, and the
change of variables multiplies the absolute symplectic volume
on a $2d$-dimensional orbit by $(2\pi)^d$. This accounts for the
factor in \eqref{eq:localm}.

To compare polarizations put $\mathfrak u:=E_{\geqslant1}$ and
$\mathfrak c:=E_{\geqslant2}$. We use only that $\mathfrak c$ is
the radical of $\xi([\cdot,\cdot])$ on $\mathfrak u$ and contains
$[\mathfrak u,\mathfrak u]$. This formulation will also apply to the changes of polarization
in Appendix~\ref{sec:comp}. If $\mathfrak c=\mathfrak u$ there
is no choice to make. Otherwise $N_0:=\exp(\mathfrak c\cap\ker\xi)$
is normal, since $[\mathfrak u,\mathfrak c]\subseteq\mathfrak c\cap\ker\xi$.
The quotient $\exp\mathfrak u/N_0$ is a \emph{Heisenberg group}
\cite[Definition~2.9]{GGS20}. Use $-\xi/(2\pi)$ as central coordinate.
In exponential coordinates the group law adds half the bracket
on $\mathfrak u/\mathfrak c$ to the sum of the central coordinates.
The twisting character on the center is then $x\mapsto e^{2\pi ix}$,
as in Gomez, Gourevitch and Sahi \cite[(2.1)]{GGS20}.

All our functionals factor through the $N_0$-\emph{coinvariants}
of $\pi$, the Hausdorff quotient for the trivial character
\cite[Definition~2.7]{GGS20}. For Casselman--Wallach $\pi$
this quotient is a smooth \emph{nuclear} Fr\'echet representation
of moderate growth of the Heisenberg group. Recall that nuclearity
means that every continuous linear map to a Banach space has the
form $v\mapsto\sum_j\ell_j(v)b_j$ with $(\ell_j)$ equicontinuous
and $\sum_j\|b_j\|<\infty$. It holds for $\pi$ \cite[\S1]{SZ}
and passes to Hausdorff quotients \cite[Appendix~A, before Lemma~A.1]{CHM}.
To verify moderate growth, note that $\mathfrak u$ raises
$h$-weights in every finite-dimensional representation of $G$.
The action of $\exp\mathfrak u$ is therefore polynomial in
exponential coordinates, and in these coordinates the map to
the Heisenberg group has a linear section.

The smooth \emph{oscillator representation} consists of the smooth
vectors in the unitary representation induced from the inverse
character on a polarized subgroup. Schwartz induction from any
such subgroup gives this same representation
\cite[\S2.3, Definition~2.10 and Corollary~2.13]{GGS20}.
By Frobenius reciprocity \cite[Lemma~2.8]{GGS20}, the polarized
quotient of $\pi$ is the space of Heisenberg coinvariants of the
completed projective tensor product of this representation with
the $N_0$-coinvariants of $\pi$. The modular characters in that
lemma are trivial since the groups are unipotent. Taking continuous
duals identifies the spaces of functionals.

Thus the isomorphism class is independent of $\mathfrak l$.
Triples with the same $f$ are conjugate by its centralizer, so
the dimension depends only on the real orbit. For the exactness
assertion on general Fr\'echet representations we fix the choices.
Replacing the additive character by $s\mapsto e^{ics}$, $c\ne0$,
replaces the covector by $cB_E(f,\cdot)$.

For any $\eta\in E^*$ let $E^\eta$ denote its infinitesimal
stabilizer. The alternating form $\omega_\eta(X,Y):=\eta([X,Y])$
descends to $E/E^\eta\cong T_\eta(G\eta)$. Our measure in
\eqref{eq:localm} agrees with the canonical measure of Schmid
and Vilonen \cite[(7.10), (7.17)]{SV00} on replacing $\eta$ by
$i\eta$. In particular the measure of the zero orbit has mass one.

Write $2d=\dim G\xi$. Fix a Lagrangian
complement $\mathfrak l'$ in degree one and put
\[
 V:=\mathfrak l'\oplus E_{\leqslant0},\qquad
 E=\mathfrak n\oplus V,\qquad Z:=E^\xi\subset E_{\leqslant0}.
\]
The centralizer $E^\xi$ consists of lowest weight vectors, so
$\mathfrak n$ injects into $E/Z$.
Both $\mathfrak n$ and $V/Z$ are isotropic by the grading and our
choices in degree one. As they are complementary, both have
dimension $d$. Write $b_t:=\exp((\log t)h)$ and
$\delta_t:=\operatorname{Ad}(b_t)$, also used for group conjugation.

\subsection{Smooth vectors and connected components}
For now take $\pi$ in the Casselman--Wallach category.
Realize it as the smooth vectors $\mathcal H^\infty$ of a continuous
Hilbert representation $(\rho,\mathcal H)$ with the topology given by the Hilbert norms of
all Lie derivatives. The smooth vectors in the linear dual $\mathcal H'$,
with the contragredient action, realize $\pi^\vee$
\cite[\S\S1 and~3]{SZ}. Neither norm need be invariant.

We record the effect of passage to the identity component.
Restricting a simple Harish-Chandra module to
$(E_{\mathbb C},K^\circ)$ preserves admissibility by finite index
and finite generation because the enveloping algebra is unchanged.
A simple $(E_{\mathbb C},K^\circ)$-submodule exists by finite
length. Its $K$-translates span the original module, so the
restriction is a finite direct sum of conjugate simple modules. The same
holds for the corresponding smooth representations of $G^\circ$.

The group $G^\circ$ is the product of its connected center and its
connected derived group, with finite intersection. On a simple constituent the
center acts by a character. Restriction to the derived group is
therefore irreducible and admissible. These reductions apply to
the character near the identity by addition over the composition
series.
\subsection{The regularized period}

At zero the quotient is the identity and the period is evaluation.
Fix henceforth a nonzero nilpotent covector $\xi$, with $\dim G\xi=2d$.
Use Lebesgue measure on $\mathfrak n$ in exponential coordinates for
the Haar measure $dn$. Put
\[
         Q:=\dim\mathfrak l+\sum_{j\geqslant2} j\dim E_j .
\]
Conjugation $\delta_R$ scales $dn$ by $R^Q$ and $\lambda_M$ by $R^2$.
We decompose $M$ into a neighborhood of the identity and dyadic
shells. The shells have the form $\delta_R K_0$ for $R=2^j$,
$j\geqslant0$, with $K_0$ a fixed compact set disjoint from
the identity. We use smooth cutoffs, so these sets may overlap.

Let $v$ and $w$ be smooth vectors in $\pi$ and $\pi^\vee$, respectively. Fix
$\zeta\in C_c^\infty(M)$ equal to one near the identity. For $r\geqslant1$
define the regularized period at frequency $r$ by
\begin{equation}\label{eq:period}
 I_r(v,w):=\lim_{j\to\infty}\int_M \zeta(\delta_{2^{-j}}n)
                       e^{-ir\lambda_M(n)}w(\rho(n)v)\,dn .
\end{equation}

\begin{lemma}\label{lem:shell}
The limit in \eqref{eq:period} exists and is independent of
$\zeta$. It defines a continuous bilinear form on the smooth
vector spaces. It transforms by $e^{ir\lambda_M}$ in
the first variable and by $e^{-ir\lambda_M}$ in the second. For $R\geqslant1$ and $b$ in a bounded family of smooth
functions supported in a fixed compact subset of $M\setminus\{1\}$,
we have
\begin{align}
 &R^Q\left\lvert \int b(u)e^{-irR^2\lambda_M(u)}w(\rho(\delta_R u)v)\,du\right\rvert
 \notag\\
 &\qquad\leqslant C_k R^{Q+C-k}r^{-k}
                       \sum_{i+i'\leqslant k}\lVert v\rVert_i\lVert w\rVert_{i'}'
                 \qquad(k=0,1,\ldots).
 \label{eq:shell}
\end{align}
The exponent $C$ is independent of $k$. Each seminorm uses all
Lie derivatives through the indicated order.
\end{lemma}
\begin{proof}
The phase varies on the scale $rR^2$. We find a direction in
which differentiating the matrix coefficient introduces at most
one power of $R$.
If $u\ne1$ in $M$, some $X\in V$ has $\xi(\operatorname{Ad}(u)X)\ne0$.
Otherwise $\xi\circ\operatorname{Ad}(u)=\xi$, since the equality on $\mathfrak n$
is automatic. But $\mathfrak n\cap E^\xi=0$, and the polynomial
logarithm of the unipotent operator gives trivial stabilizer in $M$.
Keep $X$ fixed near this point and decompose
$\operatorname{Ad}(u)X=Y(u)+Z(u)$ in $\mathfrak n\oplus V$.
Let $\mathcal L$ differentiate along $\exp(sY(u))u$ at $s=0$.
Since $\xi(V)=0$, we have $\mathcal L\lambda_M=\xi(Y(u))\ne0$
throughout a neighborhood.
On a matrix coefficient at $\delta_R u$, this derivative is the
right multiplication derivative by $\delta_R X$ minus the left
multiplication derivative by $\delta_R Z(u)$. Both Lie algebra
vectors have size $O(R)$ on the compact set because $V$ has weights
at most one.

Use a finite partition and integrate by parts with this field.
At every step expand $X,Z(u)$ in a fixed homogeneous basis of $V$,
putting all smooth scalar coefficients into the amplitude. The
result is again a sum of terms with matrix coefficients of fixed
differentiated vectors. Each integration by parts thus introduces
at most one derivative and a factor $O(R/(rR^2))$.
The undifferentiated operator
norm is at most $C_0 R^C$ by conjugation. This proves
\eqref{eq:shell}. Sum the dyadic differences using
$b=\zeta\circ\delta_{1/2}-\zeta$ and take $k>Q+C$.
The difference of two cutoffs at the same scale is supported
on one such shell, so the limit is independent of the cutoff.
This argument also applies to the difference between a cutoff
and any fixed left or right translate. After rescaling, the translating element
tends to the identity. The differences have uniformly bounded
derivatives of every order and common compact support away from
the identity. Changing variables on the right
gives the stated transformation in $v$ and changing variables on
the left gives that in $w$.
\end{proof}

Write $\operatorname{rank} I_r$ for the dimension of the image of
$w\mapsto I_r(\cdot,w)$. In rank comparisons we write $\infty$
for any infinite dimension. Thus one can compute the rank in
either variable, by testing finite matrices of values.
For $b_t=\exp((\log t)h)$ the change
of variables $n\mapsto\delta_t n$ gives
\begin{equation}\label{eq:scaleperiod}
 I_{t^2}(v,w)=t^{-Q}I_1\big(\rho(b_t)v,\rho^\vee(b_t)w\big).
\end{equation}
For fixed $t$ the scaled cutoff still equals one near the identity. Thus the rank
is independent of $r\geqslant1$.

\subsection{Approximate lifts}
Now let $\pi$ be any smooth Fr\'echet representation of moderate
growth, and write $\rho$ for its action. We make no assumption
on admissibility in the construction of the lifts. Put
$q:\pi\to L(\pi):=\pi_{M,\psi_\xi}$.
Our aim is to lift vectors in $L(\pi)$ approximately.
The crucial point is to make the error decay as fast as we
wish while keeping the growth exponent of the lift fixed.

Let $(p_j)$ be an increasing defining sequence of continuous
seminorms on $\pi$.
Write $\bar p_j$ for the corresponding quotient seminorms, obtained
by taking the infimum over all lifts. For a closed subrepresentation
$\tau$ write $q_\tau:\tau\to L(\tau)$ for the quotient map.
We use the restricted seminorms and write $\bar p_j^\tau$
for their quotients on $L(\tau)$.

For fixed $j$, each integration by parts improves the bound
in the shell radius $R$ without increasing the power of $t$.
We can therefore choose $\epsilon$ small enough for the local
calculation on $R\leqslant t^\epsilon$ before choosing the number
$k$ of integrations by parts on the remaining shells.
In the proof of exactness we will likewise choose a second
scale $s=t^a$ before fixing the number $l$ of iterations.

\begin{lemma}\label{lem:lift}
There are continuous operators $A_t:\pi\to\pi$, $t\geqslant 2$,
which factor through $q$, preserve every closed subrepresentation
and satisfy
\begin{equation}\label{eq:lift}
 p_j(A_t v)\leqslant C_j t^{N_j}\bar p_{k_j}(qv),\qquad
 \bar p_j(q(1-A_t)v)\leqslant C_j t^{-1/2}\bar p_{k_j}(qv).
\end{equation}
The same estimates hold on $\tau$ with its own quotient seminorms.
\end{lemma}
\begin{proof}
Choose $a\in C_c^\infty(E)$ supported in a small ball and set
\[
 B_t:=\int_E a(X)\rho(\exp(X/t^2))\,dX,\qquad
 A_t v:=\rho(b_t) B_t
   \int_M e^{-it^2\lambda_M(u)}\rho(u)\rho(b_t^{-1})v\,du .
\]
For each cutoff in \eqref{eq:period}, apply $\rho(b_t)B_t$
before taking the limit in $\pi$. We will normalize $a$ so
that $qA_t$ tends to $q$.

On a shell $u=\delta_R z$ the contribution in $p_j$ is bounded by
\begin{equation}\label{eq:liftshell}
             C_{j,k}\,t^{N_j} R^{Q+D_j-k}p_{m(j,k)}(v)
             \qquad(R\geqslant1,\ k\geqslant0),
\end{equation}
where $N_j,D_j$ are independent of $k$. To see this, perform
the integrations by parts of Lemma~\ref{lem:shell} before taking
$p_j$. On the left of $\rho(u)$ a derivative in a fixed direction
in $V$ falls on the density defining $B_t$, multiplying its
$L^1$ bound by at most $O(t^2)$. On the right it acts on
$\rho(b_t^{-1})v$. Passing it across $\rho(b_t^{-1})$ replaces
its direction $X\in V$ by $\delta_t X$, of size $O(t)$.
Since the weights on $V$ are at most one, $\delta_R$ introduces
at most one factor of $R$ per step. Thus $k$ steps give a factor
$O_k((t^2R)^k)$.
The phase contributes $(tR)^{-2k}$, leaving $R^{-k}$
with no loss in the power of $t$.

After transferring all derivatives, the remaining group operators
have arguments of the form
\[
                b_t x\,\delta_R z\, b_t^{-1}
\]
with $x,z$ in fixed compact sets. Moderate growth bounds the
$p_j$-seminorm of the result by $C_j t^{N_j}R^{D_j}$ times
a fixed continuous seminorm of the vector acted upon. Indeed in a finite-dimensional representation
$b_s^{\pm1}$ has polynomial growth for $s\geqslant1$, and
$\delta_R z=b_Rzb_R^{-1}$. The derivatives now on $v$ change
only this seminorm of $v$. This proves \eqref{eq:liftshell}.
On the compact part the same polynomial bound in $t$ holds
without integration by parts.

For each $j$ choose $k>Q+D_j$. The dyadic sum then converges
in $p_j$. Completeness gives a limit in $\pi$ and hence in
any closed subrepresentation containing $v$. Right translation of the
cutoff as in Lemma~\ref{lem:shell} gives
$A_t\rho(n)=\psi_\xi(n)A_t$ for $n\in M$. Indeed the change of
variable on $M$ is by $\delta_{1/t}n$, on which $t^2\lambda_M$
has value $\lambda_M(n)$. Thus $A_t$ factors through $q$, and
taking the infimum over lifts gives the first estimate.

To prove the error bound, pass to the quotient and move $u$ to
the left of $\exp(X/t^2)$. Since $\lambda_M(\delta_t u)=t^2\lambda_M(u)$, the action
of $\delta_t u$ cancels the phase. The integrand becomes
\[
          a(X)\,q\rho(\delta_t\exp(Y/t^2))v,\qquad
          Y=\operatorname{Ad}(u^{-1})X.
\]
On a shell of scale $R$ we have $|Y|\leqslant C R^b$ for some
$b\geqslant1$, by polynomiality. Take $\epsilon>0$ with
$\epsilon(Q+2b)<1/2$ and retain only shells $R\leqslant t^\epsilon$
and the compact part. By \eqref{eq:liftshell} the error is
$O(t^{-1/2})$ in $\bar p_j$, times a fixed seminorm of $v$, as soon as
$\epsilon(k-Q-D_j)>N_j+1/2$.

On the retained region $|Y|/t^2$ tends to zero uniformly.
For large $t$ we can therefore write
$\exp(Y/t^2)=\exp U\exp Z$ with $U\in\mathfrak n$, $Z\in V$.
Taylor expansion of this local factorization gives
\[
 t^2\xi(U)=\xi(Y)+O(t^{-2}|Y|^2),\qquad
 |\delta_t Z|=O(t^{-1}|Y|).
\]
Here we used $\xi(V)=0$ and the weight bound on $V$.
Thus we can replace $q\rho(\delta_t\exp(Y/t^2))v$ by
$e^{i\xi(Y)}qv$ with error at most
$Ct^{-1}(1+|Y|)^2p_m(v)$ in $\bar p_j$ for some $m$.
This follows by differentiating along $\exp(s\delta_t Z)$,
$0\leqslant s\leqslant1$, in a fixed compact set. The volume
factor $O(t^{\epsilon Q})$ leaves an integrated error
$O(t^{-1/2})p_m(v)$.

After integration in $X$ we extend the integral in $u$ to
all of $M$. The coefficient of $qv$ becomes
\[
 c(a)=\int_M\left(\int_E a(X)e^{i\xi(\operatorname{Ad}(u^{-1})X)}
                                                \,dX\right)du .
\]
Here the order of integration matters. The inner integral is a
Fourier transform and decreases rapidly on the shells. In fact
$|\xi\circ\operatorname{Ad}(u^{-1})|\geqslant cR$ there.
For $u=\delta_R z$ the restriction to each weight $i\leqslant1$
in $V$ is $R^{2-i}$ times that for $z$. The restrictions for $z$
have no common zero on $K_0$ by the stabilizer
argument of Lemma~\ref{lem:shell}. This proves the bound and
justifies the extension with a rapidly decreasing error. Taking
$a$ to be the additive convolution of a small smooth bump with
its conjugate reflection makes the inner integral nonnegative
and positive near the identity, provided the bump has nonzero
Fourier transform at $\xi$. Rescale $a$ to make $c(a)=1$. This proves the error bound
for large $t$. On any remaining bounded interval of $t$ the
first estimate suffices, after increasing the constant.
Since $q(1-A_t)v$ depends only on $qv$, we may take the
infimum over lifts. The same argument inside $\tau$ uses
only representatives in $\tau$, giving its intrinsic quotient
seminorms.
\end{proof}

\subsection{Nondegeneracy and strict exactness}
\begin{proof}[Proof of Theorem~\ref{th:exact}]
For a Casselman--Wallach representation the change of variable
$n=\delta_t u$ gives, for $w\in\pi^\vee$,
\begin{equation}\label{eq:liftperiod}
    w(A_t v)=t^{-Q} I_1\big(v,w\circ\rho(b_t)B_t\rho(b_t^{-1})\big).
\end{equation}
The second argument is smooth since $B_t$ integrates against a
smooth compactly supported density.
Suppose $I_1(v,w)=0$ for every $w\in\pi^\vee$.
By \eqref{eq:liftperiod} the smooth dual annihilates $A_t v$,
so $A_t v=0$ for every $t$. Since $qA_t v\to qv$, we have
$qv=0$. Thus the period separates points of $L(\pi)$.
Apply the same argument to the contragredient with $-\xi$.
Inversion in $M$ interchanges the two periods, since the cutoff
is immaterial. The pairing is therefore nondegenerate. This gives
weak-$*$ density in each continuous dual by Hahn--Banach. If either
dual is finite dimensional, so is the underlying Hausdorff space,
again by Hahn--Banach. Nondegeneracy now gives a perfect pairing.

Return to arbitrary smooth Fr\'echet representations of moderate
growth. We show that the natural map $L(\tau)\to L(\pi)$ is a
topological embedding. The estimates in Lemma~\ref{lem:lift}
involve only a fixed power of $t$, but the two quotient seminorms
need not yet be comparable. To compare them we first improve the
error in the lemma. Put
\[
       C_t=1-(1-A_t)^l=\sum_{i=0}^{l-1}A_t(1-A_t)^i ,
                      \qquad l\geqslant1 .
\]
Iteration of \eqref{eq:lift} gives
\begin{equation}\label{eq:iterate}
 p_j(C_t v)\leqslant C_{j,l}t^{N_j}\bar p_k(qv),\qquad
 \bar p_j(q(1-C_t)v)\leqslant C_{j,l}t^{-l/2}\bar p_k(qv).
\end{equation}
Indeed, only the leftmost $A_t$ in each summand acts as a lift.
We estimate every factor to its right on the quotient.
Consequently the index $k$ may increase with $j,l$, but $N_j$
stays fixed. The error estimate holds also for $q_\tau$ with
its own quotient seminorms.

For $v\in\tau$, \eqref{eq:iterate} applied in $\tau$ gives
$q_\tau C_t v\to q_\tau v$ in $L(\tau)$. To bound this limit in
terms of $qv$, take $t$ through the powers of two and put
$z_t=(C_{2t}-C_t)v\in\tau$.
A second scale lets us use the intrinsic error bound for the
part of $z_t$ left over after lifting and the ambient bound for
the lift itself. With $s=t^a$ we obtain
\begin{align*}
 \bar p_j^\tau(q_\tau z_t)
 &\leqslant \bar p_j^\tau(q_\tau(1-A_s)z_t)+p_j(A_s z_t)\\
 &\leqslant C_j\big(s^{-1/2}p_{k_j}(z_t)
                  +s^{N_j}\bar p_{k_j}(qz_t)\big)\\
 &\leqslant C_{j,l}\big(t^{-a/2+N_{k_j}}+
                     t^{aN_j-l/2}\big)\bar p_k(qv).
\end{align*}
In the second line we used the error estimate in $\tau$ and the
lift estimate in $\pi$. Both bounds in the last line are in $\pi$.
First choose $a>2N_{k_j}+1$, then $l>2aN_j$. Both exponents are
negative, so the differences are summable over dyadic $t$.
Bounding the initial term by $p_j(C_2v)$ gives
$\bar p_j^\tau(q_\tau v)\leqslant C\bar p_k(qv)$.
This proves the asserted embedding. Its image is closed by
completeness.

The natural map $L(\pi)\to L(\pi/\tau)$ is a continuous
surjection. Its kernel is the closure of the image of $L(\tau)$.
Indeed, if $N$ is the closed subspace of relations in $\pi$, then
the inverse image of the closed subspace of relations in $\pi/\tau$
is $\overline{N+\tau}$, since $\pi\to\pi/\tau$ is open.
The image of $L(\tau)$ is already closed, and the surjection is
open by the Fr\'echet open mapping theorem. This proves strict
exactness. Every continuous functional on $L(\tau)$ now extends
to $L(\pi)$ by Hahn--Banach. Dualizing gives exactness of the
model spaces. In particular,
finiteness of their dimensions is preserved under subobjects,
quotients and extensions.
\end{proof}
\section{Localizing the character at a nilpotent orbit}\label{sec:packets}

Return to a nonzero Casselman--Wallach representation $\pi$ and
its Hilbert realization $(\rho,\mathcal H)$. To compute a trace
at one nilpotent covector $\eta$, we need only a local condition.
Near $\eta$ the Fourier transforms of the homogeneous terms of
the character must be supported on $G\eta$. Larger orbits may
occur elsewhere. We prove that this condition holds at every
maximal orbit in $\mathcal C(\pi)$.

\subsection{The homogeneous expansion}
The group $G$ is unimodular since $E$ is reductive and the
component group $G/G^\circ$ is finite. For $F\in C_c^\infty(G)$ and Haar
measure $dg$ write
\[
 \rho(F):=\int_G F(g)\rho(g)\,dg,\qquad
 \Theta(F)=\operatorname{Tr}\rho(F),\qquad \Theta:=\Theta_\pi.
\]
Differentiating left translates of $F$ shows that $\rho(F)$ maps
$\mathcal H$ continuously into $\mathcal H^\infty$. By nuclearity
of the latter space, the composite with the inclusion into $\mathcal H$
is of \emph{trace class}. Indeed, it is a sum of rank-one operators
with summable norms. For rank one the operator norm equals the
\emph{trace norm}, the sum of the singular values.
On a fixed compact support, convergence of test functions implies
operator norm convergence. The closed graph theorem therefore
gives continuity in trace norm. The trace adds over a finite
filtration by closed invariant subspaces. Taking closures in
$\mathcal H$ preserves the prescribed filtration on $K$-finite
vectors. Indeed, the projection onto the sum of all copies of a
fixed irreducible $K$-type is continuous and has finite-dimensional image.

Write $\theta(X):=\Theta(\exp X)$ for the scalar pullback of the
distribution character near zero. The Jacobian enters the test
density separately. We will see that $\theta$ is locally integrable.
Let $N$ be the number of positive complex roots. For $\lvert X\rvert\leqslant\epsilon t$,
$t\geqslant1$, and any integer $L\geqslant0$, use the expansion
\begin{equation}\label{eq:hcexp}
 \theta(X/t)=\sum_{b=-L}^N t^b\theta_b(X)
    +O_L\big(t^{-L-1}\lvert X\rvert^{N+L+1}\lvert \mathcal D(X)\rvert^{-1/2}\big)
\end{equation}
on the regular semisimple set. Here $\theta_b$ is homogeneous
of degree $-b$, and the \emph{Weyl discriminant} $\mathcal D(X)$
is the coefficient of $z^{\operatorname{rank}E_{\mathbb C}}$
in $\det(z-\operatorname{ad}X)$. It is nonzero precisely on this set.

We derive \eqref{eq:hcexp} in a form that includes nonlinear covers.
It suffices to consider an irreducible constituent on the connected
derived group, since central characters give analytic factors and
traces add. By Rossmann \cite[\S2.2, (4), \S3.1 and Theorem~3.2]{Ross},
multiplying $\theta$ by the analytic square root of the exponential
Jacobian gives the germ of an invariant eigendistribution on the
whole Lie algebra of the derived group. This holds for any
connected semisimple group with finite center and does not
require unitarity. The kernel of the eigencharacter is an ideal
of codimension one in the algebra of invariant constant-coefficient
operators and annihilates this distribution.
Harish-Chandra's regularity theorem \cite[Theorem~1]{HC}
therefore gives local integrability and analyticity on the
regular semisimple set.

Let $\Delta$ be the product of the positive roots on a Cartan
subalgebra. Multiplication by $\Delta$ turns the restriction of
the eigendistribution to the regular set of the Cartan into
an exponential polynomial on each connected component, even for
singular infinitesimal characters. Indeed, Harish-Chandra
\cite[Lemma~2 and its application in \S2]{HC} gives this
description locally about every regular point. The exponential
polynomials extend to the complexified Cartan, so two that agree
on an open overlap agree everywhere.

Divide by the nonvanishing analytic factor from the Jacobian
and expand the numerator through order $N+L$.
To see why the remainder is uniform, choose representatives of
the Cartan subalgebras up to conjugacy. Each regular semisimple
$X$ is conjugate to an element of one of these Cartans of norm
at most $C|X|$. Indeed the root values are
eigenvalues of $\operatorname{ad}X$, the roots span the dual
on the derived part and the central coordinate is unchanged.
There are only finitely many Cartans up to conjugacy and finitely
many regular components on each. Since $|\Delta|=|\mathcal D|^{1/2}$,
this gives the uniform remainder in \eqref{eq:hcexp}.
The function $\lvert \mathcal D\rvert^{-1/2}$ is locally
integrable \cite[proof of Lemma~3]{HC}.
Write $\mathcal S(E)$ for the \emph{Schwartz space} of smooth functions
decreasing rapidly with all derivatives. By homogeneity,
$\lvert\mathcal D\rvert^{-1/2}$ remains integrable against such
functions after multiplication by any fixed nonnegative power of
$\lvert X\rvert$. Thus the coefficients define locally integrable
tempered distributions.
On $\lvert X\rvert\leqslant\epsilon t$ the integrated remainder in
\eqref{eq:hcexp} is $O_L(t^{-L-1})$ uniformly for amplitudes in
a bounded subset of Schwartz space, even after multiplication by
an arbitrary phase of modulus one.

For $a\in\mathcal S(E)$ let
$\widehat a(\zeta):=\int_E a(X)e^{-i\zeta(X)}\,dX$. Define the
tempered distribution $\nu_b$ by
\[
       \langle\theta_b,a\rangle
         =\langle\nu_b,\widehat a(-\cdot)\rangle .
\]
For $s>0$ the pushforward by
$\eta\mapsto s\eta$ is $s^{-b}\nu_b$. All these distributions are
invariant under the coadjoint action. Put
\[
                 S(\pi):=\bigcup_{b\leqslant N}\operatorname{supp}\nu_b .
\]
In the \emph{Poincar\'e--Birkhoff--Witt (PBW) filtration} of the
enveloping algebra, the $r$-th piece is spanned by products of
at most $r$ Lie algebra elements. The \emph{principal symbol}
of an element of degree $r$ is its class modulo the piece
of index $r-1$, viewed as a homogeneous polynomial on $E_{\mathbb C}^*$.

\begin{lemma}\label{lem:normal}
The set $S(\pi)$ is a closed union of real nilpotent orbits.
It lies in the union of the \emph{annihilator varieties} of the simple
constituents on $G^\circ$, that is, the zero sets of the principal
symbols of their annihilators in $U(E_{\mathbb C})$. On an open set where
$\nu_b$ is supported on a single orbit of dimension $2D$, its
\emph{transverse order}, the greatest order of normal derivatives
needed to represent it there, is at most $D-b$ if it is nonzero. In particular,
if the annihilator varieties have dimension at most $2D$, then
$\nu_b=0$ for $b>D$.
\end{lemma}

\begin{proof}
For support it suffices to treat one simple constituent on $G^\circ$.
Its annihilator variety lies in the nilpotent cone, since the symbols
of central elements of positive degree vanish there and generate
the ideal of invariants with zero constant term
by the Harish-Chandra isomorphism. Let $u$ have PBW degree $r$
and belong to the annihilator. Since $u$ kills the $K$-finite vectors, it kills all smooth
vectors by continuity. Differentiating translations of test
functions and taking traces gives the corresponding invariant
differential equation for the character. In exponential coordinates its principal
symbol at $0$ is the PBW symbol of $u$, up to the factor $(-1)^r$
if the opposite convention for differentiation is used. Replace
$X$ by $X/t$ and divide the equation by $t^r$. The leading operator
has constant coefficients and the indicated symbol. Taylor
expansion gives differential operators with polynomial coefficients
at the remaining powers of $t^{-1}$. Comparing powers through
$t^{-L}$ is legitimate in distributions on every fixed compact set by
\eqref{eq:hcexp}. In Fourier coordinates the equation for $\nu_b$ is
therefore multiplication by the symbol evaluated at $\pm i\eta$,
plus derivatives of $\nu_{b'}$ multiplied by polynomials, with $b'>b$.
Descending induction for all $u$ and arbitrary $L$ proves the
inclusion. Scalar central action adds only zero central frequency.
To see finiteness of the real nilpotent orbits, apply Schmid and
Vilonen \cite[opening paragraphs of \S\S5 and~6]{SV00} to the
adjoint group of the derived algebra, identifying $\eta$ with
$i\eta$. The identity component of its real points has finite index
and acts with the same orbits as $G^\circ$. Each support is invariant, so only finitely many distinct
closed supports occur in the union defining $S(\pi)$.

Each $G^\circ$-orbit is open in the real locus of its complex
orbit, since the tangent space complexifies to the full tangent
space there. It is also closed in that locus, since the other
orbits are open. Its boundary therefore lies in the boundary of
the complex orbit, of strictly smaller dimension. The same
dimension drop holds for $G$ since each $G$-orbit is a finite
union of $G^\circ$-orbits of the same dimension.

For the order assertion recall the local description of a distribution
supported on a submanifold as a finite sum of normal derivatives of
distributions along it. At maximal order $l$ the coefficient is intrinsic,
a distributional section of $\operatorname{Sym}^l$ of the normal bundle
times orbit density. In fact all the coefficients in local normal coordinates are
smooth. To see this, average the distribution against a smooth
group density of mass one supported near the identity. Invariance
leaves the distribution unchanged. For each normal derivative
the averaging smooths the coefficient along the orbit, since
the orbit map is a submersion. Derivatives of the coordinate
change introduce only smooth factors.

Identify $\eta$ with the lowering element $f$ of a real triple
$(e,h,f)$. The maps
\[
       c_s=s\,\operatorname{Ad}^*(\exp((\log s)h/2))
\]
fix $\eta$. The normal space identifies, using the invariant form,
with $E/[E,f]\cong E^e$, including the center. Its weights under $c_s$
are $1+j/2\geqslant1$, since the $h$-weights on $E^e$ are nonnegative.
Pushforward scales orbit measure by $s^{-D}$ and the distribution
by $s^{-b}$. Hence a nonzero coefficient at order $l$ must have
weight $D-b$ in the symmetric power. Every weight there is at
least $l$, giving the bound. At zero one uses ordinary dilations.

If $\nu_b\ne0$, apply the bound on an orbit open in its support.
This proves the last assertion.
\end{proof}

Fix a real nilpotent orbit $\mathcal P=G\eta$ of dimension $2D$.
For now assume that
\begin{equation}\label{eq:local}
    S(\pi)\cap U_\eta\subset\mathcal P
             \quad\text{for some open neighborhood }U_\eta\text{ of }\eta .
\end{equation}
This holds at a maximal orbit in $S(\pi)$. It also holds if the
annihilator varieties all have dimension at most $2D$, since
a real orbit has the same real dimension as the complex dimension
of its complexification and a proper boundary has smaller dimension.
We also allow $\eta\notin S(\pi)$. By Lemma~\ref{lem:normal}, near
$\eta$ we can write
\[
             \nu_D=m_{\mathcal P}(\pi)\,\mu_{\mathcal P} .
\]
Indeed, the transverse order is zero and the measure is invariant.
This is the orbital coefficient in \eqref{eq:localm}.
For a disconnected group invariance gives the same coefficient
on all connected components of the orbit. Multiplying the
character by a smooth invariant Jacobian factor with value one
at zero leaves this coefficient unchanged. Indeed, positive
Taylor degrees can contribute to $\nu_D$ only through derivatives
of $\nu_b$ with $b>D$, and these distributions vanish near $\eta$.

\subsection{A trace formula at a single orbit}
Keep $\eta$ and $D$ as in \eqref{eq:local}.
Write $Z:=E^\eta$ and $W_\eta:=E/Z$. Choose symplectic coordinates
$(q,p)$ on $W_\eta$ such that
$\omega_\eta(X,Y)=q\cdot p'-p\cdot q'$, and lift them linearly to
$E$. Complete the coordinates by $z\in Z$ and use $dX=dq\,dp\,dz$.
For $a\in\mathcal S(E)$ use the \emph{Weyl operators} on
$L^2(\mathbb R^D)$ and their integrals
\[
 [\mathcal U_\eta(q,p)u](x):=e^{ip\cdot(x+q/2)}u(x+q),\qquad
 \operatorname{Op}_\eta(a):=\int_E a(X)\mathcal U_\eta(q,p)\,dX .
\]
Write $\mathcal U_\eta(X)$ for $\mathcal U_\eta(q,p)$,
independently of $z$. Direct multiplication gives
\[
 \mathcal U_\eta(X)\mathcal U_\eta(Y)
       = e^{i\omega_\eta(X,Y)/2}\mathcal U_\eta(X+Y).
\]
The integral operator has kernel
$\int a(y-x,p,z)e^{ip\cdot(x+y)/2}\,dp\,dz$.
Fourier inversion thus gives a bijection between the functions
$\int_Z a\,dz$ in $\mathcal S(W_\eta)$ and the kernels in
$\mathcal S(\mathbb R^D\times\mathbb R^D)$. The operator with such a kernel
$k(x,y)$ is trace class, with trace $\int k(x,x)\,dx$. Indeed,
put $w(x)=(1+|x|^2)^{-D-1}$. Fourier inversion in $x$ applied
to $k(x,y)/w(x)$ writes $k$ as the product of the kernel
$w(x)e^{ix\cdot\zeta}w(\zeta)$ and a Schwartz kernel in $(\zeta,y)$.
Both factors are Hilbert--Schmidt, so their product is trace class
and the trace formula follows by the Hilbert--Schmidt inner product.
We obtain
\begin{equation}\label{eq:weyltrace}
 \operatorname{Tr}\operatorname{Op}_\eta(a)=(2\pi)^D\int_Z a(0,0,z)\,dz .
\end{equation}

To test the coefficient at $\eta$, we localize in a ball of scale
$t^{-1}$ around the identity and modulate at frequency $t^2\eta$.
Fix an even real smooth cutoff $\kappa$ equal to one near zero and
supported in a sufficiently small exponential chart. For
$a\in\mathcal S(E)$ use the operator
\begin{equation}\label{eq:packet}
 T_t(a):=\int_E a(X)\kappa(X/t)e^{-it\eta(X)}
                         \rho(\exp(X/t))\,dX ,\qquad t\geqslant1 .
\end{equation}
Write $F_t(a)$ for the test density defining $T_t(a)$, or for
its density function relative to Haar measure. For fixed $\eta$,
our estimates are uniform as $a$ ranges over bounded subsets of
Schwartz space. In particular $\lVert T_t(a)\rVert_{\mathrm{op}}=O(1)$.
We write $O(t^{-\infty})$ for a bound $O_A(t^{-A})$ for every $A>0$.

\begin{proposition}\label{prop:trace}
If $\eta$ satisfies \eqref{eq:local}, with $m=m_{G\eta}(\pi)$,
\[
                \operatorname{Tr} T_t(a)=m\operatorname{Tr}\operatorname{Op}_\eta(a)+O(t^{-1}).
\]
\end{proposition}
\begin{proof}
Use \eqref{eq:hcexp} with $L=0$. In the finite sum the cutoff
can be removed with error $O(t^{-\infty})$ by rapid decay, the local
integrability bound and homogeneity. Term $b$ is
\[
 t^b\langle\nu_b,\widehat a(t\eta-\cdot)\rangle
      =t^{2b}\langle\nu_b,\widehat a(t(\eta-\cdot))\rangle .
\]
The contribution from outside a fixed small neighborhood of
$\eta$ decreases rapidly by temperedness. Inside this neighborhood
only $G\eta$ can meet the support, by \eqref{eq:local}.
Terms with $b>D$ vanish there. A derivative of order $l$
introduces at most a factor $t^l$,
and integrating a rapidly decreasing function in $2D$ tangential
variables gives $O(t^{-2D})$. Thus for $b<D$ the contribution is
$O(t^{2b+D-b-2D})=O(t^{b-D})$ by Lemma~\ref{lem:normal}.

For $b=D$ the leading integral is the integral of $\widehat a$ on
$T_\eta(G\eta)=Z^\perp$ with the linearized measure, multiplied by
$m$. Write the orbit locally as a graph over its tangent space.
At a tangent coordinate $Y$ the normal displacement is
$O(\lvert Y\rvert^2)$ and the density differs from its value
at zero by $O(\lvert Y\rvert)$. After rescaling $Y$ by $t$,
the Schwartz bounds give an error of $O(t^{-1})$. Indeed the
tangential projection stays fixed as we interpolate between
the graph and the tangent space.
In the dual coordinates on $Z^\perp$ the measure is
$(2\pi)^{-D}\,dq^*\,dp^*$. Fourier inversion gives precisely
\eqref{eq:weyltrace}.
\end{proof}

\subsection{Products and adjoints of the localized operators}
Write $a^*(X):=\overline{a(-X)}$ and
\[
 (a\star b)(S):=\int a(X)b(S-X)e^{i\omega_\eta(X,S-X)/2}\,dX .
\]
Then $\operatorname{Op}_\eta$ intertwines $\star$ and composition. For test
densities the involution is exact,
$F_t(a)^*=F_t(a^*)$, and
\begin{equation}\label{eq:star}
 F_t(a)*F_t(b)=F_t(a\star b+t^{-1}r_t)+O(t^{-\infty}),
\end{equation}
where $r_t$ is bounded in Schwartz space and the last error is in
every smooth seminorm on a fixed compact set. The same expansion holds
for any fixed finite product. One may insert a point mass at
$\exp(U/t)$ multiplied by $e^{-it\eta(U)}$, with $U$ in a compact
set, using the point mass at $U$ in the leading twisted product.

To prove \eqref{eq:star}, set $h=1/t$ and $S=h^{-1}\log(\exp(hX)\exp(hY))$. In the product chart
$S=X+Y+h[X,Y]/2+O(h^2)$ for fixed $X,Y$. Factoring out
$e^{-i\eta(S)/h}$ leaves $\exp(i\eta(S-X-Y)/h)$.
Its value at $h=0$ gives the twist in $a\star b$. Use $(X,S)$ as integration coordinates, with $Y$ obtained by
the inverse product. On the support of the cutoffs the scaled coordinates, the
Jacobians and the phase extended to $h=0$ are polynomially
bounded in $1+\lvert X\rvert+\lvert Y\rvert$. The same holds for
any fixed number of derivatives in $X,S,h$. To see this, apply
Taylor's formula with integral remainder on the fixed compact
chart. The difference between the product in logarithmic
coordinates and the sum vanishes to second order, accounting
for both powers of $h$ in the denominator of the phase. Also
$\lvert S\rvert\leqslant C(\lvert X\rvert+\lvert Y\rvert)$ and the inverse Jacobians are bounded there.
Consequently the integral and its first $h$-derivative are uniformly
Schwartz in $S$. The fundamental theorem of calculus gives
\eqref{eq:star}. Restoring the cutoff $\kappa(S/t)$ changes only a
rapidly decreasing term supported where $\lvert S\rvert\geqslant ct$.
Conversion back to group densities and any fixed number of
differentiations introduce at most a polynomial factor in $t$.
For a point mass the same change of variables is simply
inverse translation.
These estimates apply to a fixed number of factors by iteration.

\begin{lemma}\label{lem:hs}
There is an equivalent Hilbert norm, independent of $\eta$,
with the following property. If \eqref{eq:local} holds and
$m=m_{G\eta}(\pi)$, then
\[
 \lVert T_t(a)^*-T_t(a^*)\rVert_{\mathrm{HS}}=O(t^{-1}),\qquad
 \lVert T_t(a)\rVert_{\mathrm{HS}}^2=m\lVert \operatorname{Op}_\eta(a)\rVert_{\mathrm{HS}}^2+O(t^{-1}).
\]
\end{lemma}
\begin{proof}
To control the adjoint without assuming unitarity, average the
Hilbert inner product against a nonnegative nonzero smooth
compactly supported density on $G$,
\[
       (v,w)_1=\int \zeta(x)(\rho(x)v,\rho(x)w)_0\,dx .
\]
The norms are equivalent by compactness. With adjoints in the new
norm the map $g\mapsto B(g)=\rho(g^{-1})^*\rho(g^{-1})$ is
smooth in operator norm and $B(1)=1$. Indeed in the preceding integral the corresponding
form replaces $\zeta(x)$ by $\zeta(xg)$, so all derivatives fall on
the scalar cutoff. Define
$\rho^\sharp(g)=\rho(g^{-1})^*=B(g)\rho(g)$ and
$T_t^\sharp(a)=\rho^\sharp(F_t(a))$. Then
\[
 \operatorname{Tr}(T_t^\sharp(a)^*T_t(a))=\Theta\big(F_t(a)^* * F_t(a)\big)
                       =m\lVert \operatorname{Op}_\eta(a)\rVert_{\mathrm{HS}}^2+O(t^{-1})
\]
by the trace formula of Proposition~\ref{prop:trace} and \eqref{eq:star}.

Initially $\lVert T_t(a)\rVert_{\mathrm{HS}}=O(t^b)$ for some integer $b\geqslant0$ by
the fixed test-function bound, with a Schwartz seminorm on the right.
Any such estimate gives
$\lVert T_t^\sharp(a)-T_t(a)\rVert_{\mathrm{HS}}=O(t^{b-1})$. To see this, write
$B(\exp x)-1=\sum_j x_j B_j(x)$ in the chart. Cut off the
operator-valued functions $B_j$ beyond the support of $\kappa$ and
expand on a box in Fourier series. Their coefficients are rapidly
decreasing in operator norm. The resulting operators are $t^{-1}$
times norm-convergent sums of coefficients times
$T_t(X_j a(X)e^{i\lambda\cdot X/t})$, whose Schwartz seminorms grow
only polynomially in the Fourier frequency $\lambda$.
Cauchy--Schwarz gives
\[
 \lVert T_t(a)\rVert_{\mathrm{HS}}
 \leqslant \lvert \operatorname{Tr}(T_t^\sharp(a)^*T_t(a))\rvert^{1/2}+\lVert T_t^\sharp(a)-T_t(a)\rVert_{\mathrm{HS}}.
\]
The trace term is bounded uniformly on bounded Schwartz sets.
Thus each step improves the exponent $b$ to $\max(0,b-1)$.
At $b=0$ the error is $O(t^{-1})$. Using the trace identity again
and $T_t^\sharp(a)^*=T_t(a^*)$ proves both estimates.
\end{proof}

\subsection{Fourier supports and the wavefront cone}
We now relate $S(\pi)$ to the wavefront fiber of the character
at the identity. We use the
negative phase for the Fourier test \cite[Section~2.4(d)]{Ross}.
A nonzero covector is outside this fiber if the character in
exponential coordinates, cut off near zero, has rapidly decreasing
Fourier transform in an open cone about that covector.

\begin{lemma}\label{lem:detect}
On each orbit $\mathcal P$ open in $S(\pi)$ one has
$m_{\mathcal P}(\pi)\ne0$. For $\eta\notin S(\pi)$ the operators
in \eqref{eq:packet} satisfy
\begin{equation}\label{eq:rapid}
           \lVert T_t(a)\rVert_{\mathrm{HS}}=O(t^{-\infty})
\end{equation}
even after applying any fixed number of Lie derivatives on the
left of $T_t(a)$.
The nonzero points of $S(\pi)$ form the wavefront fiber of $\Theta$
at the identity.
\end{lemma}

\begin{proof}
Let $\eta$ lie on an open orbit of dimension $2D$. For each $\nu_b$
nonzero there, denote its transverse order by $l_b$. In the proof of
Proposition~\ref{prop:trace} the leading contribution of this term is
\[
      t^{2b+l_b-2D}\big(A_b(a)+O(t^{-1})\big).
\]
Indeed in normal coordinates write the distribution as a sum of
normal derivatives with smooth densities. Scale the tangential
coordinates by $1/t$. Each derivative of the test function gives
a factor $t$, and the leading functional on $\widehat a$ is the
integral over the tangent plane of the normal derivatives of
order $l_b$, with their coefficients evaluated at $\eta$. These
coefficients do not all vanish, by transitivity. Taylor's formula
on the graph gives the same error as for $l_b=0$.

The exponents satisfy $2b+l_b-2D\leqslant b-D\leqslant0$
by Lemma~\ref{lem:normal}. Their maximum, say $-j$, is
attained only finitely often, since $b-D\to-\infty$ as
$b\to-\infty$. The corresponding functionals cannot cancel.
Equal exponents at distinct $b$ require distinct transverse
orders. Indeed, take $\widehat a$
to be a test function in the tangential variables times a
monomial in the normal variables, with a cutoff equal to one
near their origin. This tests one prescribed derivative order.
Taking $L>j$ in \eqref{eq:hcexp}
therefore gives, uniformly on bounded Schwartz sets,
\[
       \operatorname{Tr}T_t(a)=t^{-j}\big(A(a)+O(t^{-1})\big),
                              \qquad A\ne0 .
\]
If $j>0$, then $m_{\mathcal P}(\pi)=0$, so Lemma~\ref{lem:hs} gives
$\lVert T_t(a)\rVert_{\mathrm{HS}}=O(t^{-1/2})$.
The trace of a product of $k>2j$ such operators is $O(t^{-k/2})$,
using two Hilbert--Schmidt norms and $k-2$ operator norms.
By \eqref{eq:star} its coefficient of $t^{-j}$ is
$A(a_1\star\cdots\star a_k)$. Thus $A$ vanishes on every such product.
Taking the last $k-1$ factors to be smooth approximate identities
gives $A=0$. Indeed twisted convolution by a compactly supported
approximate identity converges in Schwartz space by continuity of
translations and modulations. This contradiction proves $j=0$,
which is possible only for $b=D$ and $l_b=0$.

Off $S(\pi)$ all terms in the trace calculation decrease rapidly,
by \eqref{eq:hcexp} with arbitrary $L$. The same holds for the
convolution square by \eqref{eq:star}. In particular the trace
term in the Hilbert--Schmidt estimate is $O(t^{-A})$ for every
$A$. The iteration in the proof
of Lemma~\ref{lem:hs} now improves the exponent by one indefinitely.
This gives \eqref{eq:rapid}, uniformly for frequencies on compact
subsets of the complement, since such a compact set has positive
distance from the closed set $S(\pi)$. Each Lie derivative on the test density
introduces at most a factor $t^2$ and leaves bounded Schwartz amplitudes after
division by that factor.

A nonzero frequency outside the wavefront fiber gives rapid decay
of the same traces. In fact the Fourier test pairs the localized
Fourier transform with a Schwartz function of $(t^2\eta-\zeta)/t$,
up to a power of $t$. Split at $\lvert\zeta-t^2\eta\rvert=\epsilon t^2$
and use polynomial growth outside the cone. Thus every nonzero open
orbit in $S(\pi)$ belongs to the fiber, and so do the nonzero
points of its closure.

Conversely let $\eta\ne0$ lie outside $S(\pi)$ and set
$f_t(g)=b(g)e^{-it^2\eta'(\log g)}$ with $b$ supported sufficiently
near $1$ and $\eta'$ near $\eta$. We claim that
$\lVert\rho(f_t)\rVert_{\mathrm{HS}}=O(t^{-\infty})$ uniformly.
For each $X$ make the substitution $g=\exp(X/t)y$ in the
integral for $\rho(f_t)$. Average the result against a fixed
smooth compactly supported probability density in $X$. For fixed $y$ remove
the scalar phase at $X=0$. Taylor expansion in $X/t$ leaves
an operator of the form \eqref{eq:packet} times $\rho(y)$, with frequency
\[
   d_0\big(X\mapsto\eta'(\log(\exp X\,y))\big).
\]
It stays in a compact subset of the complement of $S(\pi)$ for small
supports. The quadratic remainder in the phase has uniformly bounded
derivatives on the fixed $X$-support after multiplication by $t^2$.
The claim follows by \eqref{eq:rapid} and compact integration in $y$.

To pass from the Hilbert--Schmidt estimate to the trace, let
$u_t$ be a smooth approximate identity of radius $t^{-B}$
obtained by dilation in a chart. Its operator has trace norm of
polynomial growth for fixed $B$. Hence $\Theta(f_t*u_t)$ decreases
rapidly by the trace ideal inequality. For any prescribed decay
order the same estimate holds for $\Theta(f_t-f_t*u_t)$ on choosing
$B$ sufficiently large. Indeed a fixed $C^s$ norm controls the trace,
and the error in that norm is $O(t^{-B+2(s+1)})$ by the mean value
theorem. This proves the Fourier test.
\end{proof}

\subsection{Nonlinear phases}
The decay estimate is independent of the exponential chart.
Replacing $\exp$ in \eqref{eq:packet} by a chart with derivative the
identity preserves \eqref{eq:rapid}. Indeed the scaled coordinate
change is $X\mapsto X+O(|X|^2/t)$. After extracting the linear
oscillation, derivatives of the remaining factor grow at most
polynomially in $X$ on the chart. This gives bounded Schwartz
amplitudes as before, including a Jacobian and cutoff. For tests on a
fixed compact set the bound for any prescribed order of decay and
any fixed differential operator uses only finitely many sup norms
of derivatives of the test. More precisely, for each $A>0$
and $D\in U(E_{\mathbb C})$ the Hilbert--Schmidt norm of
$d\rho(D)T_t(a)$ is at most $C t^{-A}\|a\|_{C^m}$ for some $C,m$
on that compact set, by uniform boundedness.

One can also recognize the wavefront fiber by testing a family
of phases instead of a family of linear functions. This is useful
when the coordinates depend on the direction of localization.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:inversion}
Let $u$ be a distribution near $0\in\mathbb R^n$ and $\Phi(x,\theta)$
a smooth real phase with $\theta$ near $\theta_0\in\mathbb R^n$.
Suppose $d_x\Phi(0,\theta_0)=\xi\ne0$ and the mixed derivative
$\partial_\theta d_x\Phi(0,\theta_0)$ is invertible.
Let $A(x,\theta)$ be smooth, nonzero at $(0,\theta_0)$, with
sufficiently small compact $x$-support. Then
\[
 P_r(\theta):=\langle u,A(x,\theta)e^{-ir\Phi(x,\theta)}\rangle
             =O(r^{-\infty})
\]
uniformly for $\theta$ near $\theta_0$ if and only if
$\xi\notin\operatorname{WF}_0(u)$.
\end{lemma}
\begin{proof}
If $\xi$ is outside the fiber, localize $u$ near zero.
In the Fourier integral for the pairing, all stationary frequencies
$r d_x\Phi(x,\theta)$ lie inside a cone of rapid decay and have norm
comparable to $r$. Outside a slightly larger region the phase
gradient dominates $r$ plus the frequency norm, so repeated
integration by parts absorbs the polynomial growth of $\widehat u$.

Conversely, suppose the displayed estimate holds.
Write $\Phi(y,\theta)-\Phi(x,\theta)=Z(x,y,\theta)(y-x)$
by averaging $d_x\Phi$ along the segment. For $x,y$ near zero,
$\theta\mapsto Z(x,y,\theta)$ is a diffeomorphism on a fixed
small neighborhood of $\theta_0$. Multiply $P_r(\theta)$ by
\[
 (r/2\pi)^n\gamma(\theta)\int e^{ir(\Phi(y,\theta)-\eta(y))}
                   a(y,\eta)\,dy
\]
and integrate in $\theta$. Take a cutoff $\gamma$ equal to one
near $\theta_0$ and supported nearby, $\eta$ near $\xi$ and $a$
smooth with small support near $y=0$. Setting
$\zeta=Z(x,y,\theta)$ gives the test
\[
 e^{-ir\eta(x)}(r/2\pi)^n\iint e^{ir(\zeta-\eta)(y-x)}
                      K(x,y,\zeta)a(y,\eta)\,dy\,d\zeta ,
\]
where $K$ is $A\gamma$ times the absolute inverse Jacobian.
Thus $K(0,0,\xi)\ne0$. With $z=r(y-x)$ the inverse Fourier
transform of $K$ in $\zeta$ decreases rapidly in $z$ with all
derivatives. Taylor expansion at $y=x$ now gives, before the outer
exponential, an expansion in $r^{-1}$ in every fixed $C^k$ norm.
The first coefficient is $K(x,x,\eta)a(x,\eta)$ by inversion and
the others are differential operators on $a$.

Choose a cutoff $\kappa$ equal to one near zero and supported
where $K(x,x,\eta)$ is uniformly bounded away from zero.
Start with $a=\kappa/K(x,x,\eta)$. If $b_j$ is the coefficient
of $r^{-j}$ in the remaining error, subtract $r^{-j}b_j/K(x,x,\eta)$ from
the amplitude. Each correction is supported in $\operatorname{supp}\kappa$.
For every finite number of corrections the integral of
$P_r(\theta)$ against the multiplier still decreases rapidly
by hypothesis. Let $m$ be the order of $u$ on the chosen compact
set. A remainder of order $O(r^{-L})$ in $C^m$ contributes
$O(r^{m-L})$ after multiplication by the outer exponential and
pairing with $u$. Since $L$ is arbitrary, this proves the Fourier
test in a cone about $\xi$.
\end{proof}

Thus in testing the character we can use local coordinates
$\chi_\theta$ depending smoothly on $\theta/|\theta|$, with
$\chi_\theta(1)=0$ and $d_1\chi_\theta=1$. For the phase
$\Phi(X,\theta)=\theta(\chi_\theta(\exp X))$ the mixed derivative
in Lemma~\ref{lem:inversion} is the identity.
\section{The local multiplicity formula}\label{sec:real}

The local trace formula gives the rank of an idempotent.
We first show that independent Whittaker functionals force this
rank to be large. We then insert the period between two localized
operators to produce at least as many independent functionals
as the rank predicts.

\subsection{Finite-rank projections}

Assume \eqref{eq:local} at $\eta$ with $\dim G\eta=2D$. We allow
$\operatorname{Op}_\eta(a)$ to be a projection of any finite rank.
This flexibility will be essential at a boundary orbit.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:spectral}
Suppose $\operatorname{Op}_\eta(a)$ is an orthogonal projection of finite rank $r$.
For all sufficiently large $t$ there are finite-rank idempotents $P_t$
commuting with $T=T_t(a)$ such that
\begin{equation}\label{eq:approxid}
 \operatorname{rank} P_t=r\,m_{G\eta}(\pi),\qquad
 \lVert T-P_t\rVert_{\mathrm{HS}}=O(t^{-1/2}),\qquad
 \lVert T^j(1-P_t)\rVert_{\mathrm{op}}=O_j(t^{-j/2})\quad(j\geqslant1).
\end{equation}
In particular the coefficient $m_{G\eta}(\pi)$ is a nonnegative integer.
\end{lemma}
\begin{proof}
Since $\operatorname{Op}_\eta(a)$ is idempotent,
$\operatorname{Op}_\eta(a\star a-a)=0$. Apply Lemma~\ref{lem:hs}
to the leading amplitude $a\star a-a$ and the bounded remainder
in \eqref{eq:star}. This gives
$\lVert T^2-T\rVert_{\mathrm{HS}}=O(t^{-1/2})$.

For large $t$ the norm-convergent binomial series gives
\[
       P_t=\tfrac12\big(1+(2T-1)(1+4(T^2-T))^{-1/2}\big).
\]
Since $(2T-1)^2=1+4(T^2-T)$, the operator $2P_t-1$ squares to
one, which proves idempotence. The series and the uniform bound on
$T$ give the second estimate. In particular $P_t$ is compact, hence
of finite rank. Both $P_t$ and $T$ have bounded Hilbert--Schmidt
norm. The trace ideal inequality and Proposition~\ref{prop:trace} give
\[
  \operatorname{rank} P_t=\operatorname{Tr} P_t^2=\operatorname{Tr} T^2+O(t^{-1/2})
                  =r\,m_{G\eta}(\pi)+O(t^{-1/2}).
\]
Since the ranks are integers, they eventually equal their limit.
In particular, choosing $a$ to give the projection onto one
normalized Schwartz function shows that $m_{G\eta}(\pi)$ is a
nonnegative integer. Finally, $T$ commutes with $P_t$, so
$T^j(1-P_t)=((T-P_t)(1-P_t))^j$.
\end{proof}

\subsection{The upper bound from model functionals}
Take $\eta=\xi=B_E(f,\cdot)$ and put $d:=\tfrac12\dim G\xi$.
Use the decomposition $E=\mathfrak n\oplus V$ of
Section~\ref{sec:exact}, with $Z=E^\xi$. Take $q$ in
$\mathfrak n$, $p$ in a graded complement to $Z$ in $V$, with
$\xi([q,p])=q\cdot p$. Denote by $p_1$ the degree-one part of
the chosen lift of $p$.

For $\ell\in\operatorname{Wh}_{G\xi}(\pi)$ and $v\in\pi$ we claim
\begin{align}
 &\lim_{t\to\infty}
 \ell\big(\rho(b_t) T_t(a)\rho(b_t^{-1})v\big) \notag\\
 &\qquad=\int a(q,p,z)e^{-iq\cdot p/2}
                \ell\big(\rho(\exp p_1)v\big)\,dq\,dp\,dz .
 \label{eq:moving}
\end{align}
To prove \eqref{eq:moving}, use local product coordinates
$\exp(X/t)=\exp(U/t)\exp(V'/t)$ with
$U=q\in\mathfrak n$ and $V'=p+z\in V$. For fixed $U,V'$ the
variable $X$ equals $U+V'+[U,V']/(2t)+O(t^{-2})$ and the Jacobian
tends to one. Under conjugation the character on the first factor gives
$e^{it\xi(U)}$. Since $\xi(V)=0$, the remaining phase tends to that
in \eqref{eq:moving}. Also $\delta_t V'/t\to p_1$.

To justify passage to the limit, work on a fixed small chart.
There $\lvert X\rvert$ is comparable to
$\lvert U\rvert+\lvert V'\rvert$ and the scaled Jacobian is
bounded. The norms $\lVert \rho(b_s^{\pm1})\rVert$ grow at most
polynomially in $s\geqslant1$, by the group law and boundedness on compact
sets. The same holds for each fixed smooth-vector seminorm, by
conjugating the finitely many Lie algebra derivatives. For
$s=1+\lvert V'\rvert$, the vectors $\delta_{t/s}V'/t$ stay in a compact set.
The degree-one part contributes at most $\lvert V'\rvert/s$ and the nonpositive degrees
are bounded since $s/t$ is bounded. Conjugating by $b_s$ gives a
polynomial bound in $1+\lvert V'\rvert$ for the factor seen by $\ell$.
The rapid decay of $a$ now gives dominated convergence and a
uniform bound as $a$ ranges over bounded subsets of Schwartz space.

\begin{proposition}\label{prop:upper}
At $\xi$ satisfying \eqref{eq:local},
$\dim\operatorname{Wh}_{G\xi}(\pi)\leqslant m_{G\xi}(\pi)$. If $\xi$ is a nonzero nilpotent covector outside the wavefront
fiber of the character, even a continuous functional transforming
by $\psi_\xi$ on $\exp E_{\geqslant2}$ must vanish.
\end{proposition}
\begin{proof}
Take any $k$ linearly independent model functionals $\ell_i$ and
choose $v_j\in\pi$ with $\ell_i(v_j)=\delta_{ij}$. Choose
$b\in\mathcal S(Z)$ of integral one and use
\[
 a_\epsilon(q,p,z)=(2\pi)^{-d}b(z)
            \exp(-\epsilon^2\lvert q\rvert^2/4-\lvert p\rvert^2/(4\epsilon^2)).
\]
The operator $\operatorname{Op}_\xi(a_\epsilon)$ is the orthogonal projection onto the normalized
Gaussian proportional to $\exp(-\epsilon^2\lvert x\rvert^2/2)$. On integrating
in $q,z$ the weight on the right of \eqref{eq:moving} becomes
\[
      (\epsilon\sqrt\pi)^{-d}\exp(-\lvert p\rvert^2/(2\epsilon^2))\,dp .
\]
The mass is $2^{d/2}$. By the polynomial bounds above, the
limiting matrix in \eqref{eq:moving} tends to $2^{d/2}I_k$ as
$\epsilon\downarrow0$. Fix $\epsilon$ small enough that this
limiting matrix is invertible.

For every fixed positive integer $L$ the limit is unchanged on
replacing $T=T_t(a_\epsilon)$ by $T^L$. Indeed the leading amplitude is
$a_\epsilon^{\star L}$ by \eqref{eq:star}. Its integral in $z$ is
unchanged, by idempotence and the bijection between integrated
amplitudes and kernels in Section~\ref{sec:packets}. The remainder
$t^{-1}r_t$ in \eqref{eq:star} contributes $O(t^{-1})$ by
the uniform bound in \eqref{eq:moving}. The error in the test
density decreases faster than any fixed power of $t$.

The norms of $\ell_i\rho(b_t)T$ on $\mathcal H$ and of
$\rho(b_t^{-1})v_j$ in $\mathcal H$ are bounded by fixed powers
of $t$, independent of $L$. For the former bound use continuity of
$\ell_i$ with respect to a seminorm involving finitely many Lie
derivatives, each of which introduces at most a factor $O(t^2)$
on $F_t$. Keep one factor $T$ on the left for smoothing.
By \eqref{eq:approxid} the norm of $T^{L-1}(1-P_t)$ is
$O_L(t^{-(L-1)/2})$. We can therefore fix $L$ large enough
that the contribution of $T^L(1-P_t)$ tends to zero. The remaining matrices factor through
$\operatorname{im}P_t$ and converge to an invertible $k$-by-$k$
matrix. Since the rank of $P_t$ is $m_{G\xi}(\pi)$ for all large $t$,
we obtain $k\leqslant m_{G\xi}(\pi)$.

For the second assertion, suppose $\ell\ne0$ transforms by
$\psi_\xi$ on $\exp E_{\geqslant2}$. Use the same product coordinates, now with
$U\in E_{\geqslant2}$ and $V'\in E_{\leqslant1}$. For a compactly
supported amplitude the proof of \eqref{eq:moving} gives the integral
of
\[
 a(U+V')e^{-i\xi([U,V'])/2}\ell(\rho(\exp V'_1)v)
\]
against product measure. Choose $v$ with $\ell(v)\ne0$ and take
a smooth approximate identity for $a$. The integral is nonzero
for some fixed $a$. This contradicts \eqref{eq:rapid} with
derivatives, since conjugation and evaluation lose at most fixed
powers of $t$.
\end{proof}
\subsection{Localizing the period in both variables}\label{sec:period}

We keep the subgroup $M$ and the character attached to the
nonzero covector $\xi$, with $\dim G\xi=2d$. In both arguments of the period of Section~\ref{sec:exact}
we insert the localized operators \eqref{eq:packet} at a common
frequency $\eta$. For a maximal orbit we take $\eta=\xi$.
At a boundary point we take $\eta$ on a nearby orbit of larger
dimension, subject to $\eta|_{\mathfrak n}=\xi|_{\mathfrak n}$.

We first record the relation between the regularized periods
of the character and of individual matrix coefficients.
The shell estimate \eqref{eq:shell} applies to
$C_F(n):=\operatorname{Tr}(\rho(n)\rho(F))$ in place of
$w(\rho(n)v)$ for $F\in C_c^\infty(G)$. The seminorm sum is then
replaced by a fixed compact-support seminorm of order $s+k$ on
$F$. Indeed, cyclicity of the trace moves left and right translations
of $n$ to opposite sides of $F$ before differentiation. A fixed
order $s$ controls the trace norm. Consequently the regularized
character period depends continuously on $F$.

If $\operatorname{Wh}_{G\xi}(\pi)=0$, then $I_1=0$ and
\eqref{eq:scaleperiod} gives $I_r=0$ for every $r\geqslant1$.
To deduce vanishing of the character period, first let $F=F_1*F_2$.
In an orthonormal basis $(e_j)$,
cyclicity expresses $C_F$ as a sum of matrix coefficients of
$\rho(F_1)e_j$ and $e_j^*\rho(F_2)$. After any fixed Lie derivatives, both sequences
are square summable in Hilbert norm because the differentiated
operators are Hilbert--Schmidt. Cauchy--Schwarz therefore gives
summability of the products of seminorms in \eqref{eq:shell}. Lemma~\ref{lem:shell} permits termwise integration.
Taking $F_2$ to be an approximate identity proves the assertion
for general $F$.

Fix Euclidean norms on $E$ and its dual. We need a direction
of differentiation in which the two oscillatory factors cannot
cancel. The difficulty is to obtain a bound uniform in $n$ outside
a neighborhood of the identity.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:graph}
There exist a neighborhood $\mathcal U$ of $\xi$ and a constant $c>0$ such that
for every $\eta\in\mathcal U$ and $n\ne1$ in $M$ one can choose
$X,Y\in E$ with
\[
 Y=\operatorname{Ad}(n^{-1})X,\quad \lvert X\rvert^2+\lvert Y\rvert^2\leqslant1,\qquad
 \lvert \eta(X-Y)\rvert\geqslant c\min(1,\lvert \log n\rvert).
\]
Also $\mathfrak n\cap E^\eta=0$ on this neighborhood.
\end{lemma}
\begin{proof}
Near the identity use the injectivity of
$U\mapsto \xi([U,\cdot])$ on $\mathfrak n$, its persistence nearby
and Taylor's formula with uniform quadratic error. Away from the
identity first work at $\xi$. Failure gives $n_j$ bounded away
from $1$ such that the restriction of $(\xi,-\xi)$ to the graph of
$\operatorname{Ad}(n_j^{-1})$ tends to zero in norm. The annihilator of the graph consists of the pairs
$(\operatorname{Ad}^*(n_j)\alpha,-\alpha)$. The norm of the
restriction is the distance from $(\xi,-\xi)$ to this
annihilator. We thus obtain covectors
$\xi_j\to\xi$ with $\operatorname{Ad}^*(n_j)\xi_j\to\xi$. A bounded subsequence of $\log n_j$ would
give a nonidentity stabilizer, already excluded.

Identify the two covectors with $f_j,f_j'\to f$ by the invariant form.
The operators $A_j=\operatorname{Ad}(n_j)$ are unbounded, since logarithm on
unipotent matrices is polynomial in the matrix and $\operatorname{ad}$ is injective
on $\mathfrak n$. Pass to a subsequence with norms tending to infinity
and $A_j/\lVert A_j\rVert\to A\ne0$. Each $A_j-1$ strictly raises $h$-weights,
so $A$ strictly raises weights. But
$A_j\operatorname{ad}(f_j)=\operatorname{ad}(f_j')A_j$ implies $[A,\operatorname{ad} f]=0$.
In the triple action on $\operatorname{End} E$ the kernel of the lowering operator
has only nonpositive weights. This is a contradiction. The bound
away from the identity persists nearby since
$\lvert(\eta-\xi)(X-Y)\rvert\leqslant\sqrt2\,\lvert\eta-\xi\rvert$
for the chosen pairs.
\end{proof}

\subsection{The lower bound by compression}
Suppose $\eta\in\mathcal U$ is nilpotent of orbit dimension $2D$,
satisfies \eqref{eq:local} and has
$\eta\rvert_{\mathfrak n}=\xi\rvert_{\mathfrak n}$. The image of $\mathfrak n$
in $E/E^\eta$ is isotropic of dimension $d$. Choose symplectic
coordinates in which it is the first $d$ translation coordinates
$q_1,\ldots,q_d$. Use the corresponding Euclidean measure in $\mathfrak n$ to fix
the normalization of $dn$. Let $P_0$ be the orthogonal projection onto
\[
      \mathbb{C} u_0\otimes L_0\ \subset\
             L^2(\mathbb{R}^d)\otimes L^2(\mathbb{R}^{D-d}),
 \qquad u_0(x):=\pi^{-d/4}e^{-\lvert x\rvert^2/2},
\]
where $L_0$ is spanned by $r_0$ orthonormal Schwartz functions.
If $D=d$ take $r_0=1$. Choose $a\in\mathcal S(E)$ with
$\operatorname{Op}_\eta(a)=P_0$ and write $T=T_t(a)$. Then for $U\in\mathfrak n$
\begin{equation}\label{eq:compression}
           P_0 \mathcal U_\eta(U)P_0=e^{-\lvert U\rvert^2/4}P_0 .
\end{equation}
Here the norm in the Gaussian is the coordinate norm.

Define the bounded operator $S_t$ by its pairing with $w\in\mathcal H'$,
$v\in\mathcal H$,
\begin{equation}\label{eq:sandwich}
 w(S_t v):=t^d I_{t^2}(Tv,wT).
\end{equation}
Both entries are smooth by left and right differentiation of
$F_t(a)$. Estimate \eqref{eq:shell} gives operator norm convergence
of the cutoff integrals for each $t$. Every functional $wS_t$
is obtained by composing $t^d I_{t^2}(\cdot,wT)$ with $T$.
Hence, by \eqref{eq:scaleperiod},
\begin{equation}\label{eq:rankbound}
                    \operatorname{rank} S_t\leqslant\operatorname{rank} I_1
                     \leqslant\dim\operatorname{Wh}_{G\xi}(\pi).
\end{equation}

\Needspace{10\baselineskip}
\begin{proposition}\label{prop:comp}
In operator norm,
\[
             S_t-c_0 T\longrightarrow0,\qquad
       c_0:=\int_{\mathbb{R}^d}e^{-\lvert U\rvert^2/4}\,dU>0 .
\]
In particular $\operatorname{rank}I_1\geqslant r_0\,m_{G\eta}(\pi)$
for every allowed $r_0$.
\end{proposition}
\begin{proof}
For $a_1,a_2$ in bounded subsets of Schwartz space and any $j$,
we first prove
\begin{equation}\label{eq:farbound}
 \lVert T_t(a_1)\rho(n)T_t(a_2)\rVert_{\mathrm{op}}
 \leqslant C_j\lVert \rho(n)\rVert\big(1+t\min(1,\lvert \log n\rvert)\big)^{-j}.
\end{equation}
Take $X,Y$ from Lemma~\ref{lem:graph}. In the double integral for the
product the substitution
$(g,g')\mapsto(g\exp(sX),\exp(-sY)g')$ leaves $gng'$ unchanged
and preserves the two Haar measures. Differentiate only the test
functions. Acting on their phases at the two chart origins produces
the scalar $-it^2\eta(X-Y)$. The remaining terms are $t$ times
finite sums of products of densities $F_t$ with amplitudes bounded
in Schwartz space, up to rapidly decreasing errors of fixed compact support.
Indeed, at $\exp(A/t)$ the differential of the phase differs
from its value at the identity by $O(\lvert A\rvert/t)$ before
multiplication by $t^2$. Differentiating the scaled amplitude
introduces a factor $t$. After division by $t$, the new amplitudes
are bounded in every Schwartz seminorm. Derivatives of the cutoff
are supported where $|A|\geqslant ct$, so their contribution
decreases rapidly. Repeating the argument with the new amplitudes gives
\eqref{eq:farbound} when $t\min(1,\lvert \log n\rvert)\geqslant1$. For smaller values the uniform operator bounds suffice.

Split \eqref{eq:sandwich} with a cutoff equal to one near $1$ and
dyadic shells as in Lemma~\ref{lem:shell}. For $1\leqslant R\leqslant t$ the shells
are bounded away from $1$. Their total after multiplication by $t^d$
is $O_j(t^{d+Q+C-j})$ by \eqref{eq:farbound}. For $R>t$ apply
\eqref{eq:shell} with $r=t^2$. Each integration by parts differentiates at most
one of the two vectors. This is the reason for the joint bound
$i+i'\leqslant k$ in \eqref{eq:shell}.
Each derivative of $T_t(a)$ or its transpose introduces at most
a factor $O(t^2)$ in operator norm, canceling $r^{-1}$.
The bound on each such shell becomes $O_k(t^d R^{Q+C-k})$. For $k>Q+C$ the dyadic sum over $R>t$ is
$O_k(t^{d+Q+C-k})$, which gives arbitrary decay.

In the remaining compact neighborhood put $n=\exp(U/t)$, so
$t^d\,dn=dU$. Equation~\eqref{eq:farbound} provides an integrable
majorant there. For fixed $U$ we have
\[
 \left\lVert e^{-it\xi(U)}T\rho(\exp(U/t))T-e^{-\lvert U\rvert^2/4}T\right\rVert_{\mathrm{op}}
                          \longrightarrow0 .
\]
Indeed $\xi(U)=\eta(U)$ for $U\in\mathfrak n$. Apply the
point-mass version of \eqref{eq:star} between the two factors
$T$. By \eqref{eq:compression} the leading amplitude of the difference
has image
$P_0\mathcal U_\eta(U)P_0-e^{-|U|^2/4}P_0=0$
under $\operatorname{Op}_\eta$. Lemma~\ref{lem:hs} gives the
limit. Dominated convergence now gives the claimed approximation.

By Lemma~\ref{lem:spectral}, $S_t$ is therefore within $o(1)$ in
operator norm of $c_0 P_t$. For large $t$ its restriction to the range
of $P_t$ is injective. Now use \eqref{eq:rankbound} and the rank formula in
Lemma~\ref{lem:spectral}.
\end{proof}
\subsection{Maximal orbits and their boundaries}

\begin{proof}[Proof of Theorem~\ref{th:tri}]
We first verify the convention at zero. In \eqref{eq:packet}
take $\eta=0$ and $\int a=1$. Then $T_t(a)$ converges strongly to
the identity by continuity and dominated convergence. In particular
$0\in S(\pi)$ by \eqref{eq:rapid}. Thus Lemma~\ref{lem:detect} gives
\[
                  S(\pi)=\mathcal C(\pi).
\]
If $S(\pi)=\{0\}$, Lemma~\ref{lem:hs} bounds the Hilbert--Schmidt
norms of these operators uniformly. Testing on arbitrary finite
orthonormal sets shows that $\pi$ is finite dimensional. Conversely
a finite-dimensional character is smooth and its term at exponent
zero is the constant $\dim\pi$. At $\xi=0$ the model is the
continuous dual and the period with mass one is evaluation.
Since the continuous dual of an infinite-dimensional Fr\'echet
space is infinite dimensional by Hahn--Banach, this settles
all cases at zero.

An orbit $\mathcal O=G\xi$ maximal in $\mathcal C(\pi)$ is open
in that set, by finiteness of the orbit set. Conversely every open
orbit is maximal. At a nonzero such $\xi$ we can take $\eta=\xi$
and $r_0=1$ in Proposition~\ref{prop:comp}. Together with
\eqref{eq:rankbound} and Proposition~\ref{prop:upper} this gives
\[
 m_{\mathcal O}(\pi)\leqslant\operatorname{rank}I_1
 \leqslant\dim\operatorname{Wh}_{\mathcal O}(\pi)
 \leqslant m_{\mathcal O}(\pi).
\]
By Lemma~\ref{lem:detect} the common value is nonzero. Outside
$\mathcal C(\pi)$ the model vanishes by Proposition~\ref{prop:upper}.

The pairing of Theorem~\ref{th:exact} now realizes every
functional at a maximal orbit as $I_1(\cdot,w)$ for some
$w\in\pi^\vee$. Transposing integrated operators gives
$\Theta_{\pi^\vee}(g)=\Theta_\pi(g^{-1})$. In exponential coordinates
inversion sends $X$ to $-X$, so the coefficients at $\xi$ for $\pi$
and at $-\xi$ for $\pi^\vee$ agree.

Now suppose $0\ne\xi$ belongs to the proper real boundary of a
maximal orbit $\mathcal P$ of dimension $2D$. Write
$2d=\dim G\xi$, so $d<D$. We need a point $\eta\in\mathcal P$
arbitrarily close to $\xi$ with
$\eta|_{\mathfrak n}=\xi|_{\mathfrak n}$. The real slice
$f+E^e$ is transverse at $f$ because $E=[E,f]\oplus E^e$.
The action map from $G\times(f+E^e)$ to $E$ is therefore a
submersion at $(1,f)$. A local section through $(1,f)$ therefore moves points of
$\mathcal P$ approaching $\xi$ into the slice by group elements
tending to the identity. The weights on $E^e$ are nonnegative, so $E^e$
annihilates $\mathfrak n$ under the invariant pairing. This gives
the required equality of restrictions.

Fix such an $\eta$ in the neighborhood of Lemma~\ref{lem:graph}.
The space $L^2(\mathbb R^{D-d})$ admits orthonormal families of
Schwartz functions of every finite size $r_0$. Consequently
Proposition~\ref{prop:comp} gives
$\operatorname{rank}I_1\geqslant r_0m_{\mathcal P}(\pi)$ for
every $r_0$. Since $m_{\mathcal P}(\pi)>0$, the period alone produces
infinitely many independent functionals.
\end{proof}

\subsection{Exact sequences and tensor products}
Put $\mathcal C(0):=\varnothing$. For a short exact sequence with
subobject $\pi_1$ and quotient $\pi_2$, Theorems~\ref{th:tri}
and~\ref{th:exact} give
\[
         \mathcal C(\pi)=\mathcal C(\pi_1)\cup\mathcal C(\pi_2).
\]
Indeed, at a fixed orbit the model of $\pi$ is nonzero exactly
when at least one of the models of $\pi_1$ and $\pi_2$ is nonzero. At a maximal orbit of the union
the two local coefficients add, with zero contribution from
a representation whose support misses the orbit. In particular
there is no cancellation.

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:tensor}
If $F$ is a nonzero finite-dimensional representation, then
$\mathcal C(F\otimes\pi)=\mathcal C(\pi)$. For every orbit on
which the model of $\pi$ is finite dimensional,
\[
 \dim\operatorname{Wh}_{\mathcal O}(F\otimes\pi)
       =(\dim F)\dim\operatorname{Wh}_{\mathcal O}(\pi).
\]
\end{corollary}
\begin{proof}
The character of $F\otimes\pi$ is $\Theta_F\Theta_\pi$.
The smooth factor $\Theta_F$ is nonzero near the identity.
Multiplication by it and by its local reciprocal therefore
preserves the wavefront fiber. At a point of
$\mathcal O$ of dimension $2d$ satisfying \eqref{eq:local}, all
terms $\nu_b$ with $b>d$ vanish locally by Lemma~\ref{lem:normal}.
The higher Taylor terms of the multiplier act on these distributions
by constant-coefficient derivatives. Thus only its value at the
identity contributes to $\nu_d$ there.
\end{proof}

\begin{corollary}\label{th:top}
Let $\mathscr C_{\leqslant D}$ consist of the representations whose
simple constituents on $G^\circ$ have annihilator varieties of complex
dimension at most $2D$. For any real orbit of dimension $2D$ the
model is finite dimensional and exact on this category and
\[
     \dim\operatorname{Wh}_{\mathcal O}(\pi)=m_{\mathcal O}(\pi).
\]
The category is stable under finite-dimensional tensor products.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:normal} implies \eqref{eq:local}, so
Theorems~\ref{th:tri} and~\ref{th:exact} apply.
For tensor stability take a simple
constituent with annihilator $I$ in $U(E_{\mathbb C})$ and write
$A_0=U(E_{\mathbb C})/I$. The left annihilator of $F\otimes A_0$
with diagonal action kills the tensor product in question.
The quotient by this annihilator embeds as a left module into
finitely many copies of $F\otimes A_0$ by evaluation on right
generators. Its growth dimension is at most $2D$, since the
filtration from $A_0$ is good also for the diagonal action.
\end{proof}

\begin{example}\label{ex:mixed}
Let $D^+$ be a discrete series with positive compact weights of
$\mathrm{SL}_2(\mathbb R)$, with nonzero model orbit $\mathcal P$
as in Section~\ref{sec:signs}. For the product of three copies of
this group consider
\[
 (D^+\boxtimes D^+\boxtimes\mathbf 1)
       \ \oplus\  (\mathbf 1\boxtimes\mathbf 1\boxtimes D^+).
\]
By the expansion of the product character the maximal orbits are
$\mathcal P\times\mathcal P\times\{0\}$ and
$\{0\}\times\{0\}\times\mathcal P$. Their dimensions are four and
two, and each coefficient is one. By \eqref{eq:trich} each gives
a one-dimensional model. Only the first orbit is visible in the
most singular homogeneous term.
\end{example}
\section{The wavefront cycle of an irreducible representation}\label{sec:primitive}

To read all maximal multiplicities from a single term of the
character, we must show that the maximal real orbits have the
same dimension. We first work with an inner adjoint action.
In this case the annihilator determines the complexification
of each maximal real orbit.

Put $\mathfrak g:=[E_{\mathbb C},E_{\mathbb C}]$ and write $U=U(\mathfrak g)$.
For the moment suppose that $G$ acts on $\mathfrak g$ by inner
automorphisms and $\pi$ is irreducible. Let $X$ be its Harish-Chandra
module. We use the continuous dual $D_\pi:=\pi'$ with the contragredient
action. Let $\sigma$ be the antipode of $U$, given on $\mathfrak g$
by $x\mapsto-x$ and reversing products. Put
\[
 I:=\operatorname{Ann}_U X,\qquad
 J:=\sigma I=\operatorname{Ann}_U D_\pi,\qquad A:=U/J .
\]
The equality $J=\operatorname{Ann}_U D_\pi$ follows from the
density of $X$ in $\pi$ and the definition of the contragredient action.
Both ideals are \emph{primitive}, that is, annihilators of simple
modules. Indeed, the summands on $G^\circ$ in
Section~\ref{sec:exact} give simple $U$-modules. In each summand
a $U$-submodule is stable under the connected center, which acts
by scalars, and under $K^\circ$ by local finiteness and
connectedness. Their annihilators agree
because all adjoint actions are inner. The same argument applies
to the Harish-Chandra contragredient, which separates $X$.
The two primitive quotients are opposite and have equal Goldie rank.

The annihilator variety is the zero set of the associated
graded ideal in $\mathfrak g^*$ for the PBW filtration.
The antipode acts by a sign on each homogeneous component, so
$I$ and $J$ have the same annihilator variety, denoted by $Z_X$.

\subsection{Whittaker vectors in the continuous dual}
Extend the covector $\xi$ complex linearly and put
$\chi:=-i\xi\rvert_{\mathfrak g}$ and $\mathfrak m:=\mathfrak n_{\mathbb C}$.
Then
\[
 V_\pi:=\operatorname{Wh}_{G\xi}(\pi)
       =\{v\in D_\pi:xv=\chi(x)v\text{ for every }x\in\mathfrak m\}.
\]
We call these simultaneous eigenvectors \emph{Whittaker vectors}
in $D_\pi$. The sign follows from $(x\ell)(v)=-\ell(xv)$. Conversely the
infinitesimal equations integrate along each one-parameter subgroup
of $M$.

\begin{lemma}\label{lem:faithful}
Every nonzero $U$-submodule of $D_\pi$ is faithful over $A$.
\end{lemma}
\begin{proof}
Let $J_0$ annihilate such a submodule $D_0$. The two-sided ideal
$\sigma J_0$ is $G$-stable because the complex adjoint actions are
inner and locally finite on $U$. The closure of $(\sigma J_0)\pi$
is $G$-stable and killed by $D_0$. It is therefore zero by
irreducibility. Thus $J_0\subseteq J$. The opposite inclusion holds because
$J$ annihilates all of $D_\pi$.
\end{proof}

Write $\mathfrak m_\chi:=\{x-\chi(x):x\in\mathfrak m\}$.
For a $U$-module $Y$ put
\[
 \Gamma_\chi Y:=\{y:\mathfrak m_\chi^k y=0\text{ for some }k\},
 \qquad \mathrm w_\chi(Y):=\{y:\mathfrak m_\chi y=0\}.
\]
The condition $\mathfrak m_\chi^k y=0$ means that every ordered
product of $k$ elements of $\mathfrak m_\chi$ kills $y$. Since the
adjoint action of $\mathfrak m$ is nilpotent on each PBW piece,
$\Gamma_\chi Y$ is a $U$-submodule. It is nonzero exactly when
$\mathrm w_\chi(Y)$ is nonzero, as one sees by taking a nonvanishing
product of maximal length on a fixed vector.

For any finite-dimensional $F$ one has
\[
       \Gamma_\chi(F\otimes Y)=F\otimes\Gamma_\chi Y .
\]
Indeed $\mathfrak m$ acts by strictly upper triangular matrices
on $F$ in a suitable basis. The product rule gives the inclusion
from right to left. For the converse, apply this inclusion with $F^*$ in place
of $F$ and $F\otimes Y$ in place of $Y$. Contraction of
$F^*\otimes F$ then sends every element of
$F^*\otimes\Gamma_\chi(F\otimes Y)$ into $\Gamma_\chi Y$.
Thus each component in a basis of $F$ lies in $\Gamma_\chi Y$.

\subsection{The dense complex orbit}
Let $H$ be the simply connected complex group with Lie algebra
$\mathfrak g$. Put $\Omega:=H\chi$. This is the
complexification of $G\xi$. Multiplying a nilpotent covector by
a nonzero complex scalar preserves its complex orbit. We will show that
\begin{equation}\label{eq:dense}
        0<\dim V_\pi<\infty \quad\Longrightarrow\quad
                            Z_X=\overline\Omega .
\end{equation}
Here the bar denotes Zariski closure. We will apply Premet's
theorem to the cyclic module generated by a single Whittaker
functional.

Write $\mathfrak g=\bigoplus_i\mathfrak g_i$ as a sum of simple
ideals and put $U_i=U(\mathfrak g_i)$. We may choose $\mathfrak l$
so that $\mathfrak m$ is the direct sum of its intersections
$\mathfrak m_i$ with these ideals. Indeed, on a factor defined
over $\mathbb R$ choose a real Lagrangian, and on a pair of
factors interchanged by conjugation choose a complex Lagrangian
and its conjugate. Section~\ref{sec:exact} shows that this
does not change the dimension of the model.

Suppose $0<\dim V_\pi<\infty$ and choose $0\ne v\in V_\pi$.
For each $i$ consider the $U_i$-module $M_i=U_i v$ and put
$\chi_i=\chi|_{\mathfrak g_i}$. The operators $x-\chi_i(x)$,
$x\in\mathfrak m_i$, act locally nilpotently on $M_i$ by the
PBW argument above. Moreover
\[
             0\ne\mathrm w_{\chi_i}(M_i)\subseteq V_\pi ,
\]
since the other factors commute with $U_i$ and $v$ satisfies
their eigenvector equations. The annihilator of $M_i$ in $U_i$
is $J\cap U_i$. Indeed it kills $Uv$ by the same commutation
and $Uv$ is faithful over $A$ by Lemma~\ref{lem:faithful}.

For $\chi_i\ne0$ Premet's theorem
\cite[Theorem~3.1(ii)]{Prem07} now identifies the variety of
$J\cap U_i$ with the closure of the orbit of $\chi_i$.
Here the grading element is $-h$ on the factor. The raising
element is a scalar multiple of the component of $f$, with
the opposite element rescaled inversely. Thus $\mathfrak m_i$
uses degrees at most $-2$ and a Lagrangian in degree $-1$
\cite[\S2.1]{Prem}. For $\chi_i=0$ we have $\mathfrak m_i=0$ and
$M_i\subseteq V_\pi$. Hence $M_i$ is finite dimensional and
the variety of its annihilator is $\{0\}$.
Since $\operatorname{gr}(J\cap U_i)\subseteq\operatorname{gr}J$,
$Z_X$ lies in the product of these orbit closures, namely
$\overline\Omega$. Conversely $\xi\in\mathcal C(\pi)$
by Theorem~\ref{th:tri}, so $\chi\in Z_X$ by Lemma~\ref{lem:normal}
and the equality of the constituent annihilators. This proves
\eqref{eq:dense} by $H$-invariance.

A maximal real orbit exists since $\mathcal C(\pi)$ is a nonempty
finite union of orbits. By Theorem~\ref{th:tri} its model has
positive finite dimension. Thus $Z_X$ has a unique dense
complex orbit, which we denote by $\Omega_X$.

\begin{corollary}\label{cor:all}
For an irreducible $\pi$ on any of the groups in Theorem~\ref{th:tri},
the maximal real orbits in $\mathcal C(\pi)$ all have the same
dimension. They are precisely the orbits in the leading homogeneous
term of the character. Their real closures exhaust $\mathcal C(\pi)$.
If the adjoint action on $\mathfrak g$ is inner, they all complexify
to $\Omega_X$.
\end{corollary}
\begin{proof}
First assume inner action. By Theorem~\ref{th:tri} each maximal orbit
has positive finite multiplicity. Thus \eqref{eq:dense} identifies its
complexification. In general restrict to $G^\circ$. The constituents
are conjugate, and the support of their sum is the union of their
supports by Section~\ref{sec:real}. All maximal connected
orbits therefore have the same dimension $2D$, and the same is
true after grouping them into $G$-orbits.

By Lemma~\ref{lem:normal} the terms $\nu_b$ vanish for $b>D$.
It remains to exclude distributions supported on the boundary
from the leading term. We first show that $\nu_D$ is a positive
measure, using the operators \eqref{eq:packet} at frequency zero. By \eqref{eq:hcexp} and
\eqref{eq:star} the trace of the convolution square divided by
$t^D$ tends to $\langle\nu_D,|\widehat a(-\cdot)|^2\rangle$.
The argument of Lemma~\ref{lem:hs} now improves any initial
Hilbert--Schmidt exponent $b$ to $\max(D/2,b-1)$. At $D/2$ the
error from replacing the adjoint in the trace is $O(t^{D-1})$.
The limit is therefore nonnegative. This tests every Schwartz
square, hence $\nu_D$ is a positive measure. Indeed a nonnegative
smooth compactly supported test is a limit of smooth squares by
adding a positive constant before taking its square root and
multiplying by a cutoff.

The restrictions to the open orbits are therefore locally
finite even at the boundary. Extend them by zero and subtract
their sum from $\nu_D$. The difference is an invariant
homogeneous distribution supported on orbits of dimension $<2D$. The transverse order bound
on an orbit open in its support forces it to vanish.
\end{proof}

This proves $\mathrm{WF}(\pi)=\mathrm{WS}(\pi)$ for irreducible
$\pi$. For a finite-length representation add the characters of its
constituents. Their leading measures are positive, so the leading
term records exactly the orbits of largest dimension in
$\mathcal C(\pi)$. Theorem~\ref{th:tri} also detects any maximal
orbit of smaller dimension.

For irreducible $\pi$ with inner adjoint action one can instead
take maximal complexifications among the orbits with a model
and retain all real labels present over them. Every orbit on the
proper real boundary has strictly smaller dimension. For connected
semisimple groups the description of the wavefront fiber agrees
with Rossmann's theorem \cite[Theorems~3.5 and~4.2.2]{Ross}.
For example, Barbasch, Ma, Sun and Zhu
\cite[Theorem~2.5, the following remark and (A.1)]{BMSZu}
compute associated cycles of special unipotent representations
and explain the passage to wavefront cycles. In their setting,
with the labeling $\xi\mapsto i\xi$, the coefficient of each
maximal orbit gives the dimension of its model. Every orbit
in its proper real boundary has an infinite-dimensional model.

\subsection{Support under a central projection}
Return to the inner case and assume also that the center of $E$
is fixed by $G$. On $D_\pi$ the center acts by scalars.
For a finite-dimensional representation $F$, work one generalized
weight of the Lie algebra center at a time.

Let $e$ be the projection onto any one generalized central
character summand of $F\otimes A$ for the diagonal left action.
It acts as the identity on that summand and as zero on the others. Put $B:=e(F\otimes A)$ and
$D':=e(F\otimes D_\pi)$. These are on the dual side, so $D'$ is the
continuous dual of the corresponding projection of $F^*\otimes\pi$.
The identity $\Gamma_\chi(F\otimes D_\pi)=F\otimes\Gamma_\chi D_\pi$
is compatible with $e$, since its entries lie in $A$ and
$\Gamma_\chi D_\pi$ is a submodule. Taking the image of $e$ gives
\begin{equation}\label{eq:gammaB}
       \Gamma_\chi D'=B\otimes_A\Gamma_\chi D_\pi .
\end{equation}
The central operator defining $e$ may be chosen polynomial on
$F\otimes A$ since only finitely many generalized characters occur.
Indeed $A$ is a quotient of the central quotient of $U$, and
tensoring that quotient with $F$ has finite central support with
bounded exponents \cite[Corollaries~18.9--18.11]{Et}.

\begin{corollary}\label{cor:nonzero}
Every nonzero generalized infinitesimal character summand of a
finite-dimensional tensor product with $\pi$ has the same set of
nonzero generalized Whittaker models as $\pi$.
\end{corollary}
\begin{proof}
Since $D_\pi$ is faithful over $A$, the matrix $e$ is
nonzero exactly when $D'\ne0$. If $\Gamma_\chi D_\pi$ is
nonzero it too is faithful by
Lemma~\ref{lem:faithful}. A nonzero entry of $e$ then acts
nontrivially on some vector in that module. Equation~\eqref{eq:gammaB}
gives both implications on each central weight summand. Taking
their sum proves the assertion.
\end{proof}
\section{Whittaker multiplicities and Goldie rank}\label{sec:chamber}

In this section and Section~\ref{sec:answer} take $G$ as in
Theorem~\ref{th:goldie}. The adjoint action is inner on the
complexified derived algebra and fixes the center. Starting at a regular parameter $\lambda_0$, we attach a
projective right module to each translate. Its length over the classical ring
of fractions is the Goldie rank of the translate. We express
this length in terms of Hilbert polynomials. We then realize
Whittaker vectors as constant polynomials to show that the
multiplicity at a maximal orbit changes in the same ratio.

\subsection{Coherent families and the closed chamber}
Fix a Cartan subalgebra of $E_{\mathbb C}$. Choose the positive
roots by a regular real functional on the coroot space sufficiently
close to $\operatorname{Re}\lambda_0$. In particular, a root with
positive integral pairing at $\lambda_0$ is positive.
Use Harish-Chandra parameters with the $\rho$-shift included.
Thus a highest weight $\lambda-\rho$ has infinitesimal character
$[\lambda]:=W\lambda$, where $W$ is the complex Weyl group and $\rho$
is the half-sum of the positive roots. We use the translation data
of Barbasch, Ma, Sun and Zhu \cite[Section~4]{BMSZ}. Fix a
homomorphism from $G$ to a connected complex reductive group whose
differential has central kernel and image a real form. Let $\Lambda$
be the pullback of the \emph{analytic weight lattice}, the weights
of finite-dimensional holomorphic representations of the chosen
complex group. We use their pullbacks for translation.
The lattice $\Lambda$ contains the integral span of the roots,
called the \emph{root lattice}. For the adjoint homomorphism
$\Lambda$ is precisely the root lattice.

Write $[\pi]$ for the class of $\pi$ in the \emph{Grothendieck group},
where short exact sequences give addition. We use integer
coefficients. Barbasch, Ma, Sun and Zhu work over $\mathbb C$
\cite[\S3.1]{BMSZ}. For a family through an irreducible representation at a
regular parameter, the projection argument below gives integral
classes on the whole lattice. Fix an irreducible
$\pi_{\lambda_0}$ at a regular parameter $\lambda_0$, so that
$\lambda_0$ has trivial Weyl stabilizer. A
coherent family through it assigns to each
$\nu\in\lambda_0+\Lambda$ a virtual class $[\pi_\nu]$ of generalized
infinitesimal character $[\nu]$ such that
\begin{equation}\label{eq:coh}
    [F][\pi_\nu]=\sum_\gamma \dim F[\gamma]\,[\pi_{\nu+\gamma}]
                    \qquad(\nu\in\lambda_0+\Lambda)
\end{equation}
for every such pullback $F$, with weight spaces $F[\gamma]$.
Existence and uniqueness follow from the theorem of Schmid and Zuckerman
\cite[Definition~3.2 and Theorem~4.1]{BMSZ}.
The \emph{integral roots} are those $\alpha$ for which
$\langle\lambda_0,\alpha^\vee\rangle$ is an integer. Take as positive
the integral roots with positive pairing at $\lambda_0$. The
closed integral chamber through $\lambda_0$ is
\[
  \mathscr D=\{\lambda\in\lambda_0+\Lambda:
     \langle\lambda,\alpha^\vee\rangle\geqslant0
                 \text{ for every positive integral root }\alpha\}.
\]
Every shift pairs integrally with all coroots. Thus on this
coset the displayed condition says exactly that no positive coroot
has negative integral pairing with $\lambda$. This is the dominance convention of Barbasch, Ma,
Sun and Zhu \cite[\S3.2]{BMSZ}, valid also for nonreal parameters.
At $\lambda_0$ the irreducible class picks out one member of the
basis of coherent families. Its values on $\mathscr D$ are
irreducible or zero, with zero possible only at a singular parameter
\cite[(4.4) and Lemma~4.7]{BMSZ}.

For a nonzero member write $X_\lambda$ for its Harish-Chandra
module. In the normalization of Mehdi, Pand\v zi\'c and Vogan
\cite[(1.1c)--(1.1e)]{MPV}, the polynomial $p$
satisfies
\[
 p(\lambda)=\operatorname{Grk}\big(U/\operatorname{Ann}_U X_\lambda\big)
       \quad(\lambda\in\mathscr D,\ \pi_\lambda\ne0),
 \qquad p(\lambda)=0\ \text{if }\pi_\lambda=0 .
\]
We will prove polynomiality in the derived parameter, including
on the walls. Omitting the Lie algebra center leaves the quotient
unchanged, since the center acts by scalars on irreducibles.

\subsection{Translation to a face and back}
For a shift $\delta$, let $F_\delta$ be the irreducible
finite-dimensional pullback with extremal
weight $\delta$, meaning that $\delta$ lies in the Weyl orbit
of its highest weight. For $\lambda,\mu\in\mathscr D$ put
\[
 T_\lambda^\mu Y
   :=\operatorname{pr}_{[\mu]}(F_{\mu-\lambda}\otimes Y),
\]
where the projection takes the generalized infinitesimal character
summand. When a purely central shift is allowed,
\eqref{eq:coh} identifies it with a one-dimensional twist. Such a
twist has no effect on the model or on the primitive quotient.
Thus we can suppress central coordinates in all numerical formulas.
The projected lattice on the derived Cartan lies between the root
and weight lattices and has full rank. For the full weight lattice
one may pass to the finite central cover obtained by pulling back
the simply connected complex group along the adjoint homomorphism.
Inflation leaves irreducibility, the Lie algebra quotient and
\eqref{eq:polar} unchanged.

Suppose $\lambda$ is regular. For any weight $\gamma$ of
$F_{\mu-\lambda}$ we have
\begin{equation}\label{eq:unique}
       \lambda+\gamma\in W\mu \quad\Longrightarrow\quad
       \gamma=\mu-\lambda .
\end{equation}
Indeed, if $\lambda+\gamma=w\mu$, then
$w\mu-\mu=\gamma-(\mu-\lambda)$ is a difference of weights of
$F_{\mu-\lambda}$. It belongs to the root lattice. By Etingof
\cite[Proposition~15.12 and its proof]{Et}, the stabilizer of
$\mu$ modulo this lattice is generated by the reflections $s_\alpha$
with $\langle\mu,\alpha^\vee\rangle\in\mathbb Z$. Thus $w$ belongs
to the Weyl group of the integral roots, even for complex parameters.

Choose a $W$-invariant Euclidean form on the derived real weight
space and extend it to a Hermitian form.
The projections of $\lambda$ and $\mu$ onto the complex span
of the integral roots are real, since their pairings with all
integral coroots are real. There $\lambda$ is strictly dominant
and $\mu$ is weakly dominant. The orthogonal complement is
fixed by $w$. Thus if $w\mu\ne\mu$, then
\[
 \lVert w\mu-\lambda\rVert^2-\lVert\mu-\lambda\rVert^2
       =2(\lambda,\mu-w\mu)>0 .
\]
Indeed $\mu-w\mu$ is a nonzero nonnegative combination of
positive integral roots. The strict inequality contradicts the
convex hull bound for the weights of $F_{\mu-\lambda}$.
The extremal weight has multiplicity one.
Projecting \eqref{eq:coh} therefore gives
$[\pi_\mu]=[T_\lambda^\mu\pi_\lambda]$. Since the left side is the
class of an irreducible or zero, this identifies the actual
representation. The reverse translation may have several contributing weights.
They are exactly
\begin{equation}\label{eq:back}
              w\lambda-\mu\qquad(w\in W_\mu),
       \qquad W_\mu:=\{w\in W:w\mu=\mu\}.
\end{equation}
Indeed, $\lVert w\lambda-\mu\rVert=\lVert\lambda-w^{-1}\mu\rVert$,
so equality in the bound forces $w^{-1}\mu=\mu$. Conversely these
weights are distinct Weyl translates of the extremal weight.

\subsection{The endomorphism ring at a wall}
Write $H_\alpha$ for $U$ modulo the ideal generated by the kernel of
the central character $[\alpha]$. Here and below a central character
of $U$ includes the $\rho$-shift. Let $\alpha$ be regular and
$\beta$ in its closed integral chamber, with $\beta-\alpha$ an
integral weight. We will use $\alpha=-\lambda$ and $\beta=-\mu$
on taking duals. Set
\[
 P_{\alpha,\beta}:=\operatorname{pr}_{[\beta]}
            (F_{\beta-\alpha}\otimes H_\alpha)=eH_\alpha^n,
 \qquad n:=\dim F_{\beta-\alpha}.
\]
The left action is diagonal and commutes with right multiplication.
The projection $e$ is a polynomial in the left central operators.
Indeed $F_{\beta-\alpha}\otimes H_\alpha$ has only finitely many
generalized left central characters, by Etingof
\cite[Corollaries~18.9--18.11]{Et}. We use the identification
$\operatorname{End}_{H_\alpha}(eH_\alpha^n)
 =e\operatorname{Mat}_n(H_\alpha)e$ for right modules.
The identity of this subalgebra is $e$.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:corner}
The left action induces an isomorphism
\[
 H_\beta\ \longrightarrow\ \operatorname{End}_{H_\alpha}(P_{\alpha,\beta}).
\]
For every quotient $A$ of $H_\alpha$ it induces a surjection
$U\to e\operatorname{Mat}_n(A)e$. If $D$ is a faithful left
$A$-module, then $e\operatorname{Mat}_n(A)e$ acts faithfully
on $eD^n$ and its image equals that of $U$.
\end{lemma}

\begin{proof}
Use a positive root system extending the positive integral system
for $\alpha$ and let $\rho$ be its half-sum. Write $M_\gamma$
for the \emph{Verma module} of highest weight $\gamma-\rho$,
generated by one vector of that weight killed by the positive
root spaces, with no further relations \cite[Definition~8.4]{Et}. The Duflo--Joseph theorem
\cite[Proposition~18.7 and Corollary~18.8]{Et} identifies
$H_\gamma$ with the endomorphisms of $M_\gamma$ that are locally
finite under the adjoint action, for every $\gamma$.
In particular $M_\alpha$ is faithful over $H_\alpha$.

The tensor product $F_{\beta-\alpha}\otimes M_\alpha$ has a
filtration by Verma modules with parameters shifted by the weights
of $F_{\beta-\alpha}$, counted with multiplicity. This follows by
inducing a Borel-stable flag in the finite-dimensional factor.
By \eqref{eq:unique} exactly one subquotient survives projection.
Consequently
\[
 P_{\alpha,\beta}\otimes_{H_\alpha}M_\alpha\cong M_\beta.
\]
The action of $e\operatorname{Mat}_n(H_\alpha)e$ on $eM_\alpha^n$
is faithful. Indeed a matrix in this subalgebra vanishing on
$eM_\alpha^n$ vanishes on $M_\alpha^n$, and $M_\alpha$ is faithful.
This embeds the endomorphism ring of $P_{\alpha,\beta}$ in
$\operatorname{End}_{\mathbb C}M_\beta$. The image is locally
finite under the adjoint action, since this holds on the ambient
matrix algebra $\operatorname{End}_{\mathbb C}(F_{\beta-\alpha})
\otimes H_\alpha$. It contains the image of $U$, so the
Duflo--Joseph theorem at $\beta$ gives equality with $H_\beta$.
In fact the multiplicity of any finite-dimensional simple $L$ in
the locally finite endomorphisms is $\dim L[0]$
\cite[Proposition~18.5]{Et}. Neither assertion requires $\beta$
to be regular.

Reducing matrix entries modulo the kernel of $H_\alpha\to A$
maps $e\operatorname{Mat}_n(H_\alpha)e$ onto $e\operatorname{Mat}_n(A)e$. An element
$a$ of the latter algebra that kills $eD^n$ also kills $D^n$,
since $a=ae$. Faithfulness proves the last assertion.
\end{proof}

The same matrix description proves simplicity of a nonzero
translate. On the original side, a $(\mathfrak g,K)$-submodule
$Y\subset eX^n$ is stable under $e\operatorname{Mat}_n(U)e$.
Its span under all matrices is $K$-stable, as $K$ normalizes the
matrix action. This span has the form $X_0^n$ for a
$(\mathfrak g,K)$-submodule $X_0$ of $X$. If $Y\ne0$, then
$X_0=X$, so applying $e$ gives $Y=eX^n$.
Between regular parameters in the same chamber the two translations
are inverse equivalences
\cite[Corollary~16.1 and Theorem~24.1]{Et}. The adjunction maps are $K$-equivariant,
so the equivalence restricts to Harish-Chandra modules. For singular $\beta$
we use only Lemma~\ref{lem:corner}.

\subsection{Goldie rank and Hilbert polynomials}
Use the notation of Section~\ref{sec:primitive} for
$\pi=\pi_{\lambda_0}$. In particular $X=X_{\lambda_0}$,
$D_\pi=\pi'$, $A=U/J$ and $J=\operatorname{Ann}_U D_\pi$.
Put $2D:=\dim_{\mathbb C}
\Omega_X$. For a finitely generated module of Gelfand--Kirillov dimension
at most $k$ write $\deg_k$ for $k!$ times the coefficient of $n^k$
in its Hilbert polynomial. We use the polynomial giving the
dimension of the entire $n$-th filtered piece for large $n$, with
a good PBW filtration, so the graded module is finitely
generated over the symmetric algebra. The function $\deg_k$ is additive and
independent of the filtration, by
passing to induced filtrations and comparing any two good
filtrations up to bounded shifts.

Write $\mathcal Q(A)$ for the classical ring of fractions of $A$.
Choose an isomorphism $\mathcal Q(A)\cong\operatorname{Mat}_r(\mathbb D)$
as in Goldie's theorem, so $r=\operatorname{Grk} A$. For a right summand $B=eA^n$
write $s$ for the length of $B\otimes_A\mathcal Q(A)$ over
$\mathcal Q(A)$. We have
\begin{equation}\label{eq:rank}
 \frac{\deg_{2D}B}{\deg_{2D}A}=\frac{s}{r},
 \qquad \operatorname{Grk}\operatorname{End}_A(B)=s .
\end{equation}
For $B=0$ both formulas hold with $s=0$ and rank zero.
For the first formula suppose $B\ne0$. After localization $B^r$
and $A^s$ are both sums of $rs$ copies of the simple right
$\mathcal Q(A)$-module, so they are isomorphic. Both embed
into their localizations. To embed $B^r$ into $A^s$, clear a common
\emph{left} denominator on the images of finitely many generators.
For the reverse injection, multiply the images of the free basis
by a common \emph{right} denominator. They then lie in $B^r$, since
they still belong to the idempotent summand. Extend this assignment
right linearly. After localization it is the original isomorphism
precomposed with an invertible diagonal matrix. The two injections and additivity
of $\deg_{2D}$ give the ratio.

For the second formula set $L=\operatorname{Mat}_n(A)$ and
assume $e\ne0$. For a prime Noetherian ring $R$, the largest number
of nonzero right ideals in a direct sum inside $R$ is its Goldie
rank. Indeed, localization preserves direct sums, and each
simple summand of the classical ring of fractions meets $R$
nontrivially by clearing a right denominator. The same argument
for a summand of a finite free module gives the length of its
localization.

Now $\operatorname{End}_A(B)=eLe$ is prime Noetherian.
Primeness follows from $xLy=x(eLe)y$ for $x,y\in eLe$.
The ascending chain condition passes from $L$ to $eLe$ since
$(JL)e=J$ for right ideals $J$ of $eLe$, and similarly on the left.
Every nonzero submodule $N$ of $eL$ has $Ne\ne0$ by primeness.
Thus a direct sum in $eL$ gives one of the same size in $eLe$.
Conversely, if right ideals $J_i$ of $eLe$ form a direct sum,
so do the $J_iL$. Any nonzero intersection with the sum of the
others would remain nonzero after multiplication by $e$.
Under the matrix equivalence from $L$ to $A$, the module $eL$
corresponds to $B$. Hence the largest size on either side is $s$.

On the dual side of translation put
\[
       B_\mu:=P_{-\lambda_0,-\mu}\otimes_{H_{-\lambda_0}}A .
\]
The dual of the translating representation has opposite extremal
weight. The same central projector acts on $F_{\lambda_0-\mu}
\otimes D_\pi$ by extension of scalars. As $D_\pi$ is faithful,
this action is zero exactly when $B_\mu=0$. Lemma~\ref{lem:corner}
and \eqref{eq:rank} give
\begin{equation}\label{eq:rankcham}
   \frac{\operatorname{Grk}(U/\operatorname{Ann}_U X_\mu)}{r}
          =\frac{\deg_{2D}B_\mu}{\deg_{2D}A} .
\end{equation}
Here we used that the opposite of a prime Noetherian ring has the
same Goldie rank.

For a nonzero translate $\deg_{2D} B_\mu>0$, so the support of
$\operatorname{gr}B_\mu$ equals $\overline{\Omega_X}$, since it is
contained in this irreducible variety. The left and right symbol
actions agree for the filtration inherited from $F_{\lambda_0-\mu}
\otimes A$. The support equals the variety of the left annihilator.
One inclusion follows by filtering the left action. For the other,
evaluate the left quotient on right generators of $B_\mu$.
This embeds it as a left module in a finite sum of copies of
$B_\mu$. The filtration induced on the image is good, so its
graded support lies in that of $\operatorname{gr} B_\mu$. The left annihilator is that of the translated dual by
Lemma~\ref{lem:corner}. Thus the annihilator variety is unchanged.

\subsection{Polynomiality on the full lattice}
The rank calculation so far concerns actual representations on
the closed chamber. To pass to the whole lattice we use a finite
difference argument that applies both to $\deg_{2D}$ and
to signed multiplicities.
\begin{lemma}\label{lem:newton}
Let $u$ be a complex-valued additive function on a subgroup of
the Grothendieck group stable under tensoring by the
finite-dimensional representations in \eqref{eq:coh}. Suppose $u([F]x)=(\dim F)u(x)$ for every such
representation $F$ and every class $x$ in the subgroup. Then
$u([\pi_\nu])$ is a polynomial in $\nu$ for any coherent family
taking values in the subgroup.
\end{lemma}
\begin{proof}
Write $f$ for the resulting function and $S_\gamma$ for shift by
$\gamma$. For $\delta\in\Lambda$ put $C=W\delta$,
without repetitions. The $j$-th elementary symmetric sum of the
formal exponentials $e^\gamma$, $\gamma\in C$, is a virtual
character, by Weyl invariance and triangularity of highest weight
characters. By \eqref{eq:coh} the corresponding symmetric sum of shifts
acts on $f$ by the dimension $\binom{\lvert C\rvert}{j}$.
Now expand $\prod_{\gamma\in C}(S_\delta-S_\gamma)$, which
vanishes because $\delta\in C$. Since the shifts
commute, this gives $(S_\delta-1)^{\lvert C\rvert}f=0$. Successive Newton
interpolation along a lattice basis gives the polynomial, including
negative indices by the same recurrence. Here we use a basis of
the projected lattice on the derived Cartan. The value is constant
on its fibers since a pure central shift gives a one-dimensional
character.
\end{proof}

We still need to know that the classes on the whole lattice
belong to the subgroup on which we want to apply the lemma.
We show how to propagate a support bound from a regular base
point. Fix $\nu$ and put $\lambda'=\lambda_0+k\delta$, with
$\delta$ in the root lattice, regular for all roots and strictly
dominant for the integral ones. Such a $\delta$ exists in a full Weyl chamber
extending the integral chamber. For large $k$,
\[
 \lambda'+w(\nu-\lambda')\notin W\nu\qquad(w\ne1),
\]
since $(1-w)\delta\ne0$ and $W\nu$ is finite. Thus tensoring
at $\lambda'$ with the virtual character $\sum_{\gamma\in W(\nu-\lambda')}e^\gamma$ and
projecting to $[\nu]$ isolates $[\pi_\nu]$. The member at $\lambda'$
itself comes from the base point by translation. The orbit sum
has integral coefficients in the irreducible character basis.
Indeed the irreducible character with a given highest weight
contains its Weyl orbit once. All other orbits have lower dominant
weights, so induction gives integral coefficients. This proves
the asserted integrality. Moreover any
support bound preserved by finite-dimensional tensor products and
subquotients holds throughout the family, in the subgroup generated
by the allowed constituents.

View $A$ as a \emph{Harish-Chandra bimodule}, that is, a
finitely generated $U$-bimodule in which every element belongs to
a finite-dimensional subspace stable under the adjoint action.
The adjoint multiplicities of $A$ are finite because it is a
quotient of $H_{-\lambda_0}$ \cite[Proposition~18.5 and
Corollary~18.8]{Et}. Recall the group $H$ of Section~\ref{sec:primitive}. Converting the right action by $\sigma$
makes $A$ a Harish-Chandra module for $H$ viewed as a real group.
The complexified maximal compact subgroup acts diagonally.
The homomorphism $g\mapsto(g,\overline g)$ to $H\times H$, with
compact conjugation in the second factor, allows shifts in the
left coordinate alone. Take the coherent family of $A$ through the
regular pair $(-\lambda_0,\lambda_0)$, fixing the right coordinate
and varying the left one as $-\nu$. Denote the resulting class by
$\mathcal B_\nu$. For this single coordinate the coherence identity
uses representations of the first copy of $H$, and projection need
only be made on the left. On $\mathscr D$ the class is $[B_\nu]$ by
\eqref{eq:unique}. Applying the preceding argument on the left
shows that every constituent of $\mathcal B_\nu$ has support
in $\overline{\Omega_X}$. Indeed tensoring with a finite-dimensional module in
filtration degree zero preserves the graded support and multiplies
$\deg_{2D}$ by its dimension. A finite adjoint-stable generating
space gives the same filtration from either side, by moving right
factors to the left.

Lemma~\ref{lem:newton} therefore gives the polynomial
\begin{equation}\label{eq:Joseph}
         p(\nu)=r\,\frac{\deg_{2D}\mathcal B_\nu}{\deg_{2D}A}.
\end{equation}
Equation~\eqref{eq:rankcham} identifies it with the Goldie rank on
the whole closed chamber. Its values at regular dominant parameters
already determine it, since their projections to the derived Cartan
dual are Zariski dense.
\subsection{The rank of a projection on Whittaker vectors}

Return to $\pi=\pi_{\lambda_0}$ and let $B=e(F\otimes A)$ and
$D'=e(F\otimes D_\pi)$ be as in \eqref{eq:gammaB}.
Write $s$ for the length of $B$ after localization, as in
\eqref{eq:rank}. Assume that the complex orbit of $\chi$ is
$\Omega_X$. Then $V_\pi$ is finite dimensional by
Theorem~\ref{th:tri} and Corollary~\ref{cor:all}.
Indeed the real orbit is either maximal in $\mathcal C(\pi)$
or disjoint from it.

\begin{lemma}\label{lem:div}
The Goldie rank $r$ divides $\dim V_\pi$, and
\begin{equation}\label{eq:bimratio}
 \dim\mathrm w_\chi(D')=\frac{s}{r}\dim V_\pi
             =\frac{\deg_{2D} B}{\deg_{2D} A}\dim V_\pi .
\end{equation}
\end{lemma}

\begin{proof}
We compare the rank of $e$ over the classical ring of fractions
with its rank on Whittaker vectors. First we realize these
vectors as constant polynomials. A change of scale then puts
the two rank computations over the same division ring.

Set $Y=\Gamma_\chi D_\pi$ and $V=\mathrm w_\chi(Y)=V_\pi$.
By \eqref{eq:gammaB} the space to be counted is
$\mathrm w_\chi(e(F\otimes Y))$. We may suppose that $m=\dim V>0$,
since otherwise $Y=0$. We use only that $Y$ is an $A$-module
with $Y=\Gamma_\chi Y$ and $0<m<\infty$.

\smallskip
\noindent\emph{Polynomial realization.}
Put $N=\exp\mathfrak m\subset H$. For $X\in\mathfrak m$ set
$\tau(\exp X)=\exp(X-\chi(X))$ on $Y$.
This defines an action of $N$ since each vector generates a
finite-dimensional $\mathfrak m$-module on which all sufficiently
long products of the shifted operators vanish.
Choose a linear map $P:Y\to V$ restricting to the identity on $V$. Then
\begin{equation}\label{eq:polynomial}
  \Phi:Y\longrightarrow\mathbb C[N]\otimes V,\qquad
  \Phi(y)(u)=P(\tau(u)y)
\end{equation}
intertwines $\tau$ with right translations and sends $V$ to
the constant functions. The kernel of $\Phi$ is an $\mathfrak m$-submodule. If it
were nonzero it would meet $V$ nontrivially, whereas $\Phi$
is injective on $V$.

To prove surjectivity, give the exponential coordinates of $N$
the positive weights of $h$. Write $\mathfrak g_j$ for the
weight-$j$ space in $\mathfrak g$. Choose a homogeneous basis
$X_i\in\mathfrak m$ of weights $j_i$, and choose
$Z_i\in\mathfrak g_{2-j_i}$ with
$\chi([X_i,Z_k])=\delta_{ik}$. These exist because
$\mathfrak m\cap\mathfrak g^\chi=0$.
In exponential coordinates relative to the $X_i$, the polynomials
$c_i(u)=\chi(\operatorname{Ad}(u)Z_i)$ have weights $j_i$.
Their linear parts are the coordinate functions by the bracket
identity above.
Hence they are polynomial coordinates, since each nonlinear
term uses only variables of smaller weight.

For $v\in V$ we have
\[
 \Phi(Z^\alpha v)=c^\alpha v+
                    \text{terms of weight less than }\sum_i j_i\alpha_i ,
\]
where the factors of $Z^\alpha$ are taken in a fixed order.
Indeed $\tau(u)Z_i\tau(u)^{-1}=\operatorname{Ad}(u)Z_i$ and
$\tau(u)v=v$. Thus we apply $P$ to the product of the
$\operatorname{Ad}(u)Z_i$ acting on $v$.
In the factor indexed by $i$ a component of Lie weight $q$
has coefficient of weight $q-2+j_i$. A product of $l$ components
can act nontrivially on $v$ only if the sum of their Lie weights
is at most $2l$. To see this, commute any component of weight
greater than two to the right, where it kills $v$. Each commutator
shortens the product and preserves the weight sum. Equality thus
requires weight two in every factor, and these factors act on $v$
by $\chi$. This proves the assertion. Induction on weight now gives
surjectivity in \eqref{eq:polynomial}.

\smallskip
\noindent\emph{The leading coefficient.}
Suppose an operator $T$ on $\mathbb C[N]\otimes V$ increases
weight by a bounded amount. For $p$ of weight $b$, let $T_k p$
be the component of $Tp$ of weight $b+k$. Extend $T_k$ by
linearity. The assignment
\[
             T\longmapsto \Delta(T):=\sum_k t^{-k}T_k
\]
is multiplicative. Indeed, to obtain a given shift in a product,
one sums over the pairs of shifts with that sum. Each factor
has shifts bounded above, so there are only finitely many pairs.
For $X\in\mathfrak g_j$ write $T_X=\Phi X\Phi^{-1}$.
We claim that $T_X$ raises weight by at most $2-j$, that
its components are matrices of polynomial differential
operators and that
\begin{equation}\label{eq:leadingop}
 t^{-j}\Delta(T_X)=
     t^{-2}\chi(\operatorname{Ad}(u)X)\,1_V+O(t^{-1}).
\end{equation}
Here the polynomial acts by multiplication, and the remaining
powers of the formal variable $t$ are at least $-1$.

Indeed, write $\operatorname{Ad}(u)X=\sum_a f_a(u)Y_a$
in a homogeneous basis with $Y_a\in\mathfrak g_{q_a}$.
For $p=\Phi(y)$ we have
\[
 (T_X p)(u)=\sum_a f_a(u)\ell_a\big(p(\,\cdot\,u)\big),
       \qquad \ell_a(p)=P(Y_a\Phi^{-1}p).
\]
We need no continuity or finite-order assumption on $P$.
The key is to consider one weight at a time. The restriction
of $\ell_a$ to polynomials of weight $b$, extended by zero on
other weights, is a finite combination of derivatives at the
identity with matrix coefficients. Indeed there are only
finitely many monomials of weight $b$, and these derivatives
extract their coefficients.
Applied to $p(\,\cdot\,u)$ it gives
a polynomial differential operator lowering weight by $b$,
since multiplication in $N$ is polynomial and respects dilations.
As $f_a$ has weight $q_a-j$, the terms with $q_a\leqslant1$
raise weight by at most $1-j$. For $q_a\geqslant2$ we have
\[
             \ell_a(p)=\chi(Y_a)p(1)+
             \left.\frac{d}{dz}\right|_{z=0}p(\exp(zY_a)).
\]
The derivative lowers weight by $q_a$, and the first term
vanishes unless $q_a=2$. This proves \eqref{eq:leadingop}.

\smallskip
\noindent\emph{Localization.}
Put $K_0=\mathbb C(H)$ and let $g$ be the generic point of $H$,
the $K_0$-valued point given by $\mathbb C[H]\hookrightarrow K_0$.
In exponential coordinates on $N$, multiplication by the coordinates
and differentiation in them generate the \emph{Weyl algebra}
of polynomial differential operators over $K_0$. Take its division
ring of fractions and form the division ring $\mathbb L$ of
formal Laurent series over it in a central variable $t$.
For $X\in\mathfrak g_j$ the assignment
$X\mapsto t^{-j}\Delta(T_X)$ defines a representation of $A$.
Indeed the powers $t^{-j}$ respect brackets, and the ideal $J$
is homogeneous for this grading since it is stable under
$\operatorname{ad}h$.
Extend scalars to $K_0$ and precompose with
$\operatorname{Ad}(g)$. We claim that the resulting map on $A$ extends to
\begin{equation}\label{eq:embedding}
       \mathcal Q(A)=\operatorname{Mat}_r(\mathbb D)
                  \longrightarrow\operatorname{Mat}_m(\mathbb L).
\end{equation}

To prove this, let $a\in A$ have PBW degree $b$ and principal
symbol nonzero on a dense open subset of $\Omega_X$.
By multiplicativity and \eqref{eq:leadingop} there are no
powers below $t^{-2b}$ in its image. The coefficient at that
power acts on each component by multiplication by
\[
                \sigma_b(a)(\chi\circ\operatorname{Ad}(u)
                                      \circ\operatorname{Ad}(g)).
\]
At $u=1$ the argument is a generic point of $\Omega_X$, since
the orbit map $H\to\Omega_X$ is dominant.
Thus the leading matrix is a nonzero polynomial times the
identity and is invertible over the Weyl division ring.
After factoring out $t^{-2b}$ times this matrix, we can
invert the remaining power series recursively.

Recall that a \emph{regular element} of $A$ acts injectively by
both left and right multiplication. For any regular $x\in A$, the right ideal $xA$
contains such an $a$. Indeed $xA\cong A$ as right modules, so
$\deg_{2D}(A/xA)=0$. Thus $A/xA$ is zero or has
Gelfand--Kirillov dimension less than $2D$.
Consequently $\operatorname{gr}(A/xA)$ vanishes upon localization
at the generic point of $\overline{\Omega_X}$. For the induced
filtration the ideal $\operatorname{gr}(xA)$ therefore contains
a homogeneous element outside the prime of that point. Lifting
it gives the required $a$. This argument does not require
$\operatorname{gr}A$ to be reduced.
Writing $a=xy$ shows that the image of $x$ has a right inverse.
A surjective endomorphism of the finite-dimensional right
$\mathbb L$-space $\mathbb L^m$ is invertible.
Thus every regular element maps to a unit, proving
\eqref{eq:embedding}.

The $r$ diagonal matrix units now split $\mathbb L^m$
into right subspaces. The off-diagonal units identify any two
of them, so each has dimension $m/r$. Thus $r\mid m$.
Over $\mathcal Q(A)$ the idempotent $e$ is conjugate, in matrix
coordinates over $\mathbb D$, to a diagonal projection with
$s$ ones. Its rank over $\mathbb L$ is therefore $sm/r$.

\smallskip
\noindent\emph{Restriction to constants.}
Write $T_e$ for the action of $e$ on
$F\otimes\mathbb C[N]\otimes V$ through \eqref{eq:polynomial}. The image of $e$ under \eqref{eq:embedding} has
the same rank as $\Delta(T_e)$. Indeed $e$ is invariant under
the diagonal action of $H$ on $\operatorname{End}(F)\otimes A$.
Both $\operatorname{Ad}(g)$ and the grading twist on $A$
can therefore be undone by conjugation on $F$. Explicitly,
for $b\in H$ we have
\[
 (1\otimes\operatorname{Ad}(b))e
     =(F(b)^{-1}\otimes1)e(F(b)\otimes1).
\]
Here the $\mathfrak g$-action on $F$ integrates to $H$.
Take $b=h_0(t^{-1})g$, where $h_0$ is the cocharacter of
the triple, the homomorphism $\mathbb C^\times\to H$ with
differential $h$. The factor $h_0(t^{-1})$ accounts for
$t^{-j}$ on $\mathfrak g_j$. The change of scale $\Delta$
acts on the polynomial variable alone, so the conjugating
matrices on $F$ pass through it.

Multiplication by the polynomial matrix $F(u)$, denoted by $S$,
takes the action $F(n)\otimes\tau(n)$ on $F\otimes Y$
to right translation by $n$ on functions, since
$F(u)F(n)=F(un)$.
Since $e$ commutes with the diagonal action, $S T_e S^{-1}$
commutes with right translations. Let $\ell$ be this operator
followed by evaluation at the identity. For every polynomial $p$ we then have
$(S T_e S^{-1}p)(u)=\ell(p(\,\cdot\,u))$.
As above, each weight component is a differential operator
and none raises weight. Hence
\[
           \mathsf e(t)=\Delta(S T_e S^{-1})
\]
is an idempotent over power series in $t$, conjugate to
$\Delta(T_e)$ by $\Delta(S)$. Its value at $t=0$ is the
matrix $e_0$ acting on constant functions, since only evaluation
at the identity contributes in weight zero. The constant functions are exactly the Whittaker vectors
after conjugation by $S$. To see why specialization preserves the rank of the
idempotent, observe that
$\mathsf e(t)e_0+(1-\mathsf e(t))(1-e_0)$ intertwines $e_0$
with $\mathsf e(t)$ and is invertible since it is the identity
modulo $t$.
Thus $\dim\mathrm w_\chi(e(F\otimes Y))=sm/r$.
Equation~\eqref{eq:rank} gives the last equality in
\eqref{eq:bimratio}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:goldie}]
Corollary~\ref{cor:nonzero} and Theorem~\ref{th:tri} give the same
$\mathcal C$ for all nonzero members in $\mathscr D$. The base
value $p(\lambda_0)=r>0$ forces both finiteness and the stated
constant if \eqref{eq:question} holds. Conversely, a zero base
model stays zero by Corollary~\ref{cor:nonzero}. For a finite
positive base multiplicity, \eqref{eq:dense} gives
$\Omega=\Omega_X$. Apply Lemma~\ref{lem:div} to $B_\mu$.
Equations \eqref{eq:bimratio} and \eqref{eq:rankcham} give
\[
 \dim\operatorname{Wh}_{\mathcal O}(\pi_\mu)
      =p(\mu)\frac{\dim V_\pi}{r}.
\]
The formula includes a zero translate, and the lemma makes
the last factor an integer.
\end{proof}

On each maximal real orbit the constant is
$m_{\mathcal O}(\pi_{\lambda_0})/p(\lambda_0)$ by
Theorem~\ref{th:tri}. On every other real form of the same
complex orbit it is zero. Rescaling $p$ rescales the constant
inversely. For $p/p(\lambda_0)$ the coefficient is simply the
base multiplicity.

\subsection{The formula for each simple summand}

Keep $\Omega=\Omega_X$. We show that the ratio in
\eqref{eq:bimratio} is the same on every simple summand of
$V_\pi$, regardless of how often it occurs.
Using the polarization on each simple factor from
Section~\ref{sec:primitive}, write
\[
 Q_\chi:=U/U\mathfrak m_\chi,\qquad
 \mathcal W:=\operatorname{End}_U(Q_\chi)^{\mathrm{op}}
\]
for the \emph{generalized Gelfand--Graev module} and the
corresponding \emph{finite $W$-algebra}. Skryabin's equivalence gives
\begin{equation}\label{eq:sk}
       \Gamma_\chi D_\pi\cong Q_\chi\otimes_{\mathcal W} V_\pi .
\end{equation}
On a simple factor with $\chi_i\ne0$, the functor
$\mathrm w_{\chi_i}$ identifies the category of $U_i$-modules
on which each $x-\chi_i(x)$, $x\in\mathfrak m_i$, acts locally
nilpotently with the category of all left $\mathcal W_i$-modules.
Its inverse is $Q_{\chi_i}\otimes_{\mathcal W_i}(-)$
\cite[(3.1.1)--(3.1.2)]{Prem07}. At a zero factor both functors
are the identity. The $Q_{\chi_i}$ have tensor product $Q_\chi$.
Taking simultaneous eigenvectors gives
$\mathcal W=\bigotimes_i\mathcal W_i$, and we may apply the
equivalences successively since the factors commute.

For a Harish-Chandra bimodule $C$ supported in
$\overline\Omega$, Losev's reduction
\cite[Theorem~1.3.1, Proposition~3.4.1 and Section~3.5]{Lo} gives
\[
 C_\dagger:=\mathrm w_\chi(C/C\mathfrak m_\chi),\qquad
 \dim C_\dagger=\operatorname{mult}_\Omega C ,
\]
where the multiplicity is the length of $\operatorname{gr}C$
localized at the prime defining $\overline\Omega$.
Here the eigenvector equations express adjoint invariance,
since right multiplication by $x\in\mathfrak m$ on the quotient
is the scalar $\chi(x)$. In particular
\begin{equation}\label{eq:wblocks}
 R:=A_\dagger\cong\mathcal W/J_\dagger
       \cong\bigoplus_{i=1}^b\operatorname{End}_{\mathbb C}(L_i),
                  \qquad \dim L_i=a .
\end{equation}
Indeed $J_\dagger$ is the intersection of a single orbit of
maximal ideals of finite codimension under the component group
of the triple centralizer \cite[Theorem~1.2.2 and the proof of
Conjecture~1.2.1 in \S4.2]{Lo}.
Modulo any one of these ideals, the product of the others is the
whole ring. The quotient by their intersection is therefore
the direct sum of the simple quotients, each a full matrix
algebra over $\mathbb C$. Transitivity gives the common dimension
$a$ in \eqref{eq:wblocks}.

Put $Q_J:=A/A\mathfrak m_\chi$. Each map $Q_\chi\to D_\pi$
factors through $Q_J$. Applying $\mathrm w_\chi$ shows that the
action of $\mathcal W$ on $V_\pi$ factors through $R$.
Since $\mathrm w_\chi(Q_J)=R$, the equivalence gives
$Q_J\cong Q_\chi\otimes_{\mathcal W}R$. Substitution in
\eqref{eq:sk} gives $\Gamma_\chi D_\pi\cong Q_J\otimes_R V_\pi$.
For any left $R$-module $L$ we have
\[
 \mathrm w_\chi(Q_J\otimes_R L)=L,\qquad
 \mathrm w_\chi\big(e(F\otimes Q_J\otimes_R L)\big)
                   =B_\dagger\otimes_R L .
\]
Indeed $B\otimes_A Q_J=B/B\mathfrak m_\chi$, with right action
on invariants by multiplication of representatives. Tensoring
over $R$ preserves the kernel of the finite system of eigenvector
equations by \eqref{eq:wblocks}.

Apply the calculation in Lemma~\ref{lem:div} to
$Y=Q_J\otimes_R L_i$. This module satisfies $Y=\Gamma_\chi Y$
because $Q_J$ is generated by a Whittaker vector. We obtain
\[
     r\mid a,\qquad
     B_\dagger\cong\bigoplus_{i=1}^b(L_i^*)^{\oplus k}
          \quad\text{as a right $R$-module},\qquad k=sa/r .
\]
In particular $\dim B_\dagger/\dim R=k/a=s/r$.
For simple $\mathfrak g$ and a nonzero orbit the divisibility
is Premet's theorem \cite[Theorem~A]{Prem}. For comparison,
Losev and Panin \cite[Definition~1.1 and Theorem~1.2 in the
author version]{LP} use the index of an equivariant Azumaya
algebra to prove the bound $r\leqslant a/d_{L_i}$.
Here $d_{L_i}$ is the greatest common divisor of the dimensions
of projective representations of the stabilizer of $[L_i]$ with
the same Schur multiplier as $L_i$, that is, the same
cohomology class of the scalar factors in the multiplication law. The stabilizer is taken in
the triple centralizer in the simply connected group.
For the zero orbit reduction is the identity.

Thus if $V_\pi=\bigoplus_i L_i^{\oplus n_i}$ then
$\dim V_\pi=a\sum_i n_i$ and
$\dim\mathrm w_\chi(D')=k\sum_i n_i$.
No equality among the $n_i$ is required. The integral constant
in Theorem~\ref{th:goldie} is $(a/r)\sum_i n_i$.
The same two dimension formulas hold for any $R$-module $L$
and $B_\dagger\otimes_R L$. If $B\ne0$, then $s>0$, so the
two dimensions are finite simultaneously.
\section{Wall crossing and low-rank examples}\label{sec:answer}

Translation to a wall and back produces an actual representation,
although the individual terms in its multiplicity formula can
have either sign. We derive this formula for every orbit with
finite model at the base point.

\subsection{Signed values and ordinary dimensions}
Fix any orbit $\mathcal O$ whose model at $\lambda_0$ is finite
dimensional. Let $\mathscr C_{\mathcal O}$ be the Serre subcategory
of Theorem~\ref{th:exact}. Its Grothendieck group carries the additive
functional
\[
      w_{\mathcal O}([Y]):=\dim\operatorname{Wh}_{\mathcal O}(Y)
                                  \qquad(Y\in\mathscr C_{\mathcal O}).
\]
Corollary~\ref{cor:tensor} gives stability under finite-dimensional
tensor products. By the projection argument in
Section~\ref{sec:chamber}, every class in the coherent family
belongs to this subgroup. The same corollary
and Lemma~\ref{lem:newton} show that $w_{\mathcal O}([\pi_\nu])$
is polynomial in $\nu$. On $\mathscr D$ it equals
$c_{\mathcal O}p(\nu)$ by Theorem~\ref{th:goldie} and
\eqref{eq:Joseph}. Zariski density now gives
\begin{equation}\label{eq:virtual}
      w_{\mathcal O}([\pi_\nu])=c_{\mathcal O}p(\nu)
                           \quad(\nu\in\lambda_0+\Lambda).
\end{equation}
This is a signed value on a virtual class.
To recover an ordinary dimension, take $\lambda\in\mathscr D$
and a finite-dimensional representation $F$ as in \eqref{eq:coh}.
The actual projection satisfies
\begin{equation}\label{eq:projection}
 \dim\operatorname{Wh}_{\mathcal O}\big(\operatorname{pr}_{[\nu]}(F\otimes\pi_\lambda)\big)
  = c_{\mathcal O}
     \sum_{\gamma:\ \lambda+\gamma\in W\nu}
                              \dim F[\gamma]\,p(\lambda+\gamma).
\end{equation}
Indeed, project \eqref{eq:coh} to the generalized infinitesimal
character $[\nu]$ and apply \eqref{eq:virtual}.

\subsection{The wall-crossing formula}
Take a regular $\lambda\in\mathscr D$ and a point $\mu\in\mathscr D$
on a face of the chamber. Let
$W_\mu$ denote the point stabilizer. Translate to the face and then
back using the dual of $F_{\mu-\lambda}$. With
$\Theta_\mu:=T_\mu^\lambda T_\lambda^\mu$ one has
\begin{equation}\label{eq:wall}
   \dim\operatorname{Wh}_{\mathcal O}(\Theta_\mu\pi_\lambda)
                     = c_{\mathcal O}\sum_{w\in W_\mu}p(w\lambda).
\end{equation}
Apply \eqref{eq:projection} at $\mu$ and use the return weights
in \eqref{eq:back}, each of multiplicity one. On a simple wall with
$W_\mu=\{1,s\}$, the value of the difference of classes
$[\Theta_\mu\pi_\lambda]-[\pi_\lambda]$ is $c_{\mathcal O}p(s\lambda)$.
In particular if translation to that wall vanishes, then
$c_{\mathcal O}(p(\lambda)+p(s\lambda))=0$. No ordinary dimension
is assigned to a negative virtual representation.

A singular member alone need not determine a coherent family.
The formulas above apply once we fix a regular irreducible lift
and its chamber.
More generally any coherent family in $K_0(\mathscr C_{\mathcal O})$
gives a polynomial for this orbit, even when no single primitive
quotient is attached to the family. By Corollary~\ref{th:top}
this includes every family in $K_0(\mathscr C_{\leqslant D})$
when $\dim\mathcal O=2D$.

\subsection{A vanishing wall for \texorpdfstring{$\mathrm{SL}_2(\mathbb R)$}{SL(2,R)}}
For $\mathrm{SL}_2(\mathbb{R})$ write the Harish-Chandra parameter
as $n$ in fundamental weight units. On the finite-dimensional family
$L_n:=\operatorname{Sym}^{n-1}(\mathbb{C}^2)$ for $n\geqslant1$,
the only nonzero model is at zero. The primitive quotient is
$\operatorname{Mat}_n(\mathbb C)$, so $p(n)=n$ and $c_0=1$.
The Weyl character formula gives $L_0=0$ at the wall and
$[L_{-n}]=-[L_n]$ under continuation. Thus \eqref{eq:wall} gives
$n+(-n)=0$. The irreducible finite-dimensional module with
infinitesimal character $[-n]=[n]$ still has dimension $n$.

\subsection{The two regular nilpotent orbits of \texorpdfstring{$\mathrm{SL}_2(\mathbb R)$}{SL(2,R)}}\label{sec:signs}
For $\mathrm{SL}_2(\mathbb{R})$ use the trace pairing, and put
\[
 k:=\begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \qquad h:=\operatorname{diag}(1,-1),\qquad
 f=\begin{pmatrix}a&b\\c&-a\end{pmatrix}.
\]
On the two components of the punctured nilpotent cone put
$s:=\operatorname{tr}(fk)=c-b=\pm r$, $r>0$.
The nilpotence relation $a^2+bc=0$ gives
$(c+b)^2+4a^2=r^2$, so we may write
$(c+b,2a)=r(\cos\theta,\sin\theta)$.
The Hamiltonian flow of $s$ is
conjugation by $\exp(uk)$ up to reversal of time, hence rotates
the angular coordinate at speed two. It follows that the measure \eqref{eq:localm} is $dr\,d\theta/(4\pi)$. Its Fourier
transform on $uk$ and $uh$, $u\ne0$, respectively, is
\[
              \frac{\pm i}{2u},\qquad \frac{1}{2\lvert u\rvert}.
\]
Indeed insert $e^{-\epsilon r}$ before integration. The first integral
is $1/(2(\epsilon\mp iu))$. The second is
$1/(2\sqrt{\epsilon^2+u^2})$ by the elementary circle integral.
More generally write the linear phase as
$r(A+B\cos\theta+C\sin\theta)$. The same circle integral gives
$1/(2\sqrt{(\epsilon-iA)^2+B^2+C^2})$, with the square root
of positive real part for $\epsilon>0$. Since $B^2+C^2-A^2$
is nonzero at the two points in question, the limit is smooth
near each of them.
For the two discrete series with extremal compact weights $\pm(n+1)$,
$n\geqslant1$, the characters near $1$ are
\[
 \Theta^\pm(\exp(uk))=\frac{e^{\pm i(n+1)u}}{1-e^{\pm2iu}},
 \qquad
 \Theta^\pm(\exp(uh))=\frac{e^{-n\lvert u\rvert}}{e^{\lvert u\rvert}-e^{-\lvert u\rvert}}.
\]
Here the signs refer to the characters $u\mapsto e^{imu}$ of
$\exp(uk)$. The weights are $\pm(n+1+2j)$, $j\geqslant0$,
each of multiplicity one \cite[Section~9.1]{Et}. Multiplying
the $j$-th term by $z^j$ for $0<z<1$, summing and taking
$z\uparrow1$ gives the displayed elliptic formula away from
$u=0$. To justify the restriction, take a smooth test density on the
regular compact elements and average its conjugates by a smooth
probability density of compact support on the group. The result is
a smooth density on the group, since conjugation from $G\times K$
is a submersion there. The trace is unchanged by the averaging,
as the compact test already acts by a trace-class operator.
Thus the compact distributional sum agrees with the restriction
of the character.

For the split formula take the principal series on smooth functions
on $\mathbb R^2\setminus\{0\}$ homogeneous of degree $n-1$ under
real nonzero scalars, acted on by inverse substitution.
The homogeneous polynomials give $L_n$, and the quotient is the
sum of the two discrete series \cite[Sections~9.1--9.2]{Et}.
On the projective line the two fixed points of $\exp(uh)$ give,
for $u>0$, the sum
\[
   \frac{e^{-(n-1)u}}{e^{2u}-1}+\frac{e^{(n-1)u}}{1-e^{-2u}}
                 =\frac{e^{nu}+e^{-nu}}{e^u-e^{-u}} .
\]
Indeed the integral kernel of inverse substitution is the fiber
multiplier times the delta distribution on its graph. Taking its
trace near a regular split element divides each fixed-point
multiplier by the absolute value of one minus the derivative.
This follows by integrating against a test function of the group
element first and restricting the resulting smooth kernel to the
diagonal. Subtract the character of $L_n$ and divide by two, since
conjugation by $\operatorname{diag}(1,-1)$ interchanges the two
series and fixes the diagonal. The Weyl reflection gives $u<0$.

Comparison of the two leading terms gives
$m_++m_-=1$ and $m_+-m_-=\pm1$, hence the ordered pairs $(1,0)$
and $(0,1)$. Both Goldie ranks are one. Indeed these discrete series have
simple highest or lowest weight Verma modules as their
Harish-Chandra modules. By the annihilator theorem
for Verma modules \cite[Proposition~18.7]{Et}, their annihilators
are generated by the kernels of their central characters. The graded central quotient
is the coordinate ring of the nilpotent cone, a domain, since
the symbol of the Casimir is a nondegenerate quadratic in three
variables. Thus the same real orbit gives different constants for the two
families, even though their rank polynomials agree.

For a nonconstant example at a nonzero orbit take
$\mathrm{SL}_2(\mathbb{R})\times\mathrm{SL}_2(\mathbb{R})$, the positive discrete
series just used in the first factor and $L_j$ in the second.
At the product orbit $(\mathcal O_+,0)$ the model dimension is $j$
by the first factor calculation and the free choice of a linear
functional on the second. The primitive quotient is a $j$-by-$j$
matrix algebra over the first primitive quotient. Hence $p=j$.
The face $j=0$ kills this family.
\subsection{An infinite multiplicity for \texorpdfstring{$\mathrm{SL}_3(\mathbb R)$}{SL(3,R)}}\label{sec:counter}

At the orbit $(2,1)$ the trivial representation has no model,
since the prescribed character is nontrivial. We construct two
irreducible representations with the same infinitesimal character.
One has infinite multiplicity at this orbit, the other
multiplicity one.

Take $G=\mathrm{SL}_3(\mathbb{R})$, $B_0$ the upper triangular minimal
parabolic and $N$ its unipotent radical. Use the trace pairing. Let $I$
be the space of smooth complex densities on the compact full real flag manifold
$G/B_0$, with the natural pushforward action. This is a finite-length
smooth principal series. Its infinitesimal character is $W\rho$,
since it is the smooth contragredient of unnormalized induction of the
trivial representation, and $\rho$ is regular integral.

We recall why the spaces of smooth sections used in this
example and the next are Casselman--Wallach. The compact group
$\mathrm{SO}(3)$ acts transitively on each base. Evaluation at
one point embeds the space of equivariant maps from any compact
type into the space of linear maps to one finite-dimensional
fiber. For moderate growth use orthonormal frames adapted to
the flag or plane. Applying $g^{-1}$ and orthonormalizing again
uses only matrix entries and lengths of exterior products of
frame vectors, with powers of these lengths in the denominators.
For an exterior product of order $j$ the length is bounded below
by $\|g\|^{-j}$. Thus derivatives of any fixed order in the frame variables are
bounded by a polynomial in $\|g\|+\|g^{-1}\|$. The same bound
holds for the action on fibers and on densities. The scalar action of
the center of the enveloping algebra for the bundles below is
verified in \eqref{eq:bundle}.

Let $w_0$ represent the longest Weyl group element. In the open cell
$Nw_0B_0/B_0\cong N$ define
\[
       \ell(v)=\int_{Nw_0B_0/B_0}
                        e^{i(n_{12}+n_{23})}\,v .
\]
The absolute value of the integral is bounded by the $L^1$ norm
on the compact manifold. Densities supported inside the cell show that
$\ell\ne0$. A change of variables gives
$\ell(nv)=e^{i(n_{12}+n_{23})}\ell(v)$. Choose a composition series by
closed subrepresentations. At the first step on which $\ell$ is
nonzero, it descends continuously to a nonzero functional
$\ell_0$ on the corresponding irreducible subquotient $\pi$. We keep $\pi$ fixed.

Now take $f=E_{21}$, $h=\operatorname{diag}(1,-1,0)$, $e=E_{12}$. Degree two is
$\mathbb{R} E_{12}$, degree one is $\mathbb{R} E_{13}\oplus\mathbb{R} E_{32}$, and
$[E_{13},E_{32}]=E_{12}$. Choose $\mathfrak l=\mathbb{R} E_{13}$. Thus the
model of the orbit of partition $(2,1)$ uses
\[
              \mathfrak n=\mathbb{R} E_{12}\oplus\mathbb{R} E_{13},
       \qquad \psi_\xi(\exp(xE_{12}+yE_{13}))=e^{ix}.
\]
For $t>0$ put $a_t=\operatorname{diag}(t,t,t^{-2})$ and
$\ell_t(v)=\ell_0(\pi(a_t)v)$. Each $\ell_t$ belongs to this same
space, while
\[
          \ell_t(\pi(\exp(s E_{23}))v)=e^{it^3s}\ell_t(v).
\]
Differentiating in $s$ gives the distinct eigenvalues $it^3$.
Thus the functionals indexed by any finite set of distinct
positive $t$ are linearly independent. The model is infinite
dimensional. At the regular dominant parameter
$\rho$ the Goldie rank of the primitive quotient is a positive
finite integer. Placing $\pi$ in its coherent family rules out
\eqref{eq:question} already at this point.

The original functional $\ell_0$ belongs to the model for the
regular nilpotent $E_{21}+E_{32}$. Its orbit contains $E_{21}$ in
its closure, as one sees by conjugation with $a_t$ as $t\to\infty$.
Thus the failure occurs on a proper real boundary. We next compute
a finite, nonconstant multiplicity on the same orbit.

\subsection{The projective plane}
Let $\bar P$ stabilize the plane spanned by the last two coordinate
vectors, and set
\[
              Y:=C^\infty(G/\bar P).
\]
Write the integral weights in simple coroot coordinates $(a,b)$,
so that $\rho=(1,1)$.
For the orbit $\mathcal O$ of partition $(2,1)$ the subgroup of
\eqref{eq:polar} is $M=\{1+xE_{12}+yE_{13}\}$ and the character is
$e^{ix}$.

For the computation we also need homogeneous vector bundles.
For an algebraic irreducible Levi module $L_\tau$ of highest weight
$\tau$ relative to the upper triangular Levi, extend trivially over
the unipotent radical of $\bar P$ and take smooth sections
$Y_\tau$ of the associated bundle. Here the Levi subgroup is
block diagonal of sizes $1,2$. We claim
\begin{equation}\label{eq:bundle}
       Y_\tau\text{ has parameter }[\rho+\tau],
       \qquad \dim\operatorname{Wh}_{\mathcal O}(Y_\tau)=\dim L_\tau .
\end{equation}
Indeed evaluations in the dual fiber at the base point transform by
the dual Levi action, with trivial nilradical. For the lower triangular
Borel this dual fiber has highest weight $-\tau$, so its highest
vector has parameter $-\tau-\rho$ and generates the fiber under the Levi. Translates of the fiber evaluations
separate sections. Passing to the original action gives the claimed
parameter.

The open orbit of $M$ is an affine plane on which $M$ acts by
translation. The projective line at infinity is fixed pointwise.
Indeed a plane is the kernel of a row vector, and the affine chart
consists of the rows $(1,-x,-y)$. Use translation by $M$ to
identify each fiber with the fiber at the origin. A section is
then a vector function $s(x,y)$. To extend the Fourier integral
from the open cell we first control its derivatives at infinity. There is an exponent
$A$, depending only on the bundle, such that for every $N\geqslant0$
\[
       \lVert\partial_x^N s(x,y)\rVert\leqslant C_N(s)(1+\lvert (x,y)\rvert)^{A-N}
\]
where $C_N$ is a continuous seminorm. For $\lvert x\rvert\geqslant \lvert y\rvert$ near
infinity use $u=1/x,v=y/x$. The algebraic transition matrix has
entries in $\mathbb{C}[u,u^{-1},v]$, using the sections of the standard
affine charts obtained by permutations and unipotent matrices.
The vector field $\partial_x=-u^2\partial_u-uv\partial_v$
maps $u^k$ times a smooth function to $u^{k+1}$ times a smooth
function for every integer $k$. In the other chart $u=1/y,v=x/y$
one has $\partial_x=u\partial_v$, giving the same conclusion.
Consequently for $N>A+2$ the vector-valued integral
\[
                 i^N\int_{\mathbb{R}^2}e^{ix}\partial_x^N s(x,y)\,dx\,dy
\]
is continuous and transforms by the required character. On compactly
supported sections of the open cell it agrees with the ordinary
Fourier integral. This produces $\dim L_\tau$ independent functionals.
Conversely the restriction of any model functional to the open cell
is such a Fourier integral composed with a linear form on the fiber,
by translation invariance after untwisting. A distribution supported
on the projective line has some finite order $j$. The unipotent
one-parameter group generated by $E_{12}$ fixes that line pointwise
and acts algebraically, hence unipotently, on the space of
Taylor coefficients through order $j$ at each point of the line.
The dimension of this space bounds the nilpotence index uniformly.
Consequently a fixed power of the infinitesimal action gives
sections vanishing through order $j$ along the line. The
distribution kills all such sections. The required eigenvalue
is nonzero. This excludes any additional boundary functional and
proves \eqref{eq:bundle}.

\subsection{Every positive multiplicity on the same orbit}
The spaces $Y_\tau$ are induced representations of finite length.
In the translation chart each Lie algebra generator acts by
a differential operator with polynomial matrix coefficients.
This follows by differentiating the algebraic action in the
trivialization over the open cell. Since we use a fixed finite
set of generators, their coefficient degrees are bounded. Thus words of length at most $n$ have order at most
$n$ and coefficient degree $O(n)$. In two variables there are $O((n+1)^2)$ derivative monomials
of order at most $n$ and $O((n+1)^2)$ coefficient monomials
of degree $O(n)$. The matrix size is fixed, so the resulting
operators span a space of dimension $O((n+1)^4)$.
The annihilator variety thus has dimension at most four, and
Corollary~\ref{th:top} applies. By \eqref{eq:bundle} for
$Y=Y_0$, there is exactly one composition factor $X$, counted with
multiplicity, whose model is nonzero. Its model has dimension one.

In fact $U/\operatorname{Ann} Y$ is a domain, being a subalgebra of the scalar
polynomial differential operators on the open cell. Restriction to
the dense cell is faithful, since all compactly supported test
functions there extend by zero. By \eqref{eq:dense},
$U/\operatorname{Ann} X$ has Gelfand--Kirillov dimension four.
This forces the same dimension for $U/\operatorname{Ann} Y$.
Every nonzero ideal in this domain contains a copy of the ring
as a right module, by multiplication on the left by a nonzero element. By additivity of $\deg_4$, the quotient by such an ideal has
smaller dimension. Since the primitive quotient attached to
$X$ still has dimension four in this sense, we obtain
$\operatorname{Ann} X=\operatorname{Ann} Y$ and $p(1,1)=1$.

For $\mu=(a,b)$ with $a,b\geqslant0$ let $\delta=\mu-\rho$. The tensor of
$Y$ by $F_\delta$ is the smooth bundle for the restriction of
$F_\delta$ to $\bar P$. Filter by the Levi grading and refine into
irreducible Levi factors. Smooth sections preserve the filtration
and its quotients by smooth splitting of vector bundles. By
\eqref{eq:bundle} and \eqref{eq:unique} the only possible contributing
Levi highest weight for the projection to $[\mu]$ is $\delta$.
This extremal weight occurs once. It is Levi highest exactly when
$b\geqslant1$. Necessity follows from Levi dominance. Sufficiency follows
because the norm bound excludes adding the second simple root $\alpha_2$
to $\delta$ when $b\geqslant1$. For $b\geqslant1$ the surviving fiber has dimension $b$.
For $b=0$ the entire projection vanishes.

All simple factors of $Y$ other than $X$ have
zero models and keep zero models under projection by
Corollary~\ref{cor:nonzero}. Exactness and \eqref{eq:bundle} therefore
give, for the family through $X$,
\[
      \dim\operatorname{Wh}_{\mathcal O}(X_{(a,b)})=b,\qquad
                     p(a,b)=b,\qquad c_{\mathcal O}=1 ,
\]
where the multiplicity follows from the integral calculation
and the rank from Theorem~\ref{th:goldie} and the
calculation at $(1,1)$.

To calculate the return from a wall we may again use $Y$ in
place of $X$. The other projected factors have zero model.
This vanishing persists under tensor products by
Corollary~\ref{cor:tensor} and under passage to a direct summand.

For $a,b>0$ the simple reflections send $(a,b)$ to $(-a,b+a)$
and $(a+b,-b)$, respectively. Return from the first face $(0,b)$ uses
$\operatorname{Sym}^a\mathbb{C}^3$. In the restriction to the Levi, the two
contributing weights on the return are $a\varepsilon_1$ and
$a\varepsilon_2$, where $\varepsilon_i$ is the $i$-th diagonal weight.
The first twists the Levi module by a one-dimensional character,
leaving its dimension $b$ unchanged. The second gives the
highest summand in the tensor product with
$\operatorname{Sym}^a\mathbb{C}^2$. This summand has
dimension $a+b$. The two summands have multiplicity
one, by the branching of the symmetric power and the highest
weight line in the tensor product. On the other face $(a,0)$ the first translation
already vanishes. The two return dimensions are therefore
$a+2b$ and $0$, as predicted by \eqref{eq:wall}.
\section{The descent conjecture for real classical groups}\label{sec:desc}

Throughout this section and Section~\ref{sec:quotients} we take
$G$ and $\pi$ as in Theorem~\ref{th:desc}. In the metaplectic case
$\pi$ is genuine. In the orthogonal case we take all real points
of the special orthogonal group. In the conventions of Jiang, Liu,
Luo, Ma and Zhang \cite[\S2.2]{JLLMZ}, we use the Killing form
$\kappa$ and the additive character $\psi_{\mathbb R}(s)=e^{is}$.
We label orbits by $f$ using $\xi=\kappa(f,\cdot)$. Only the
restriction to the derived algebra matters, since $f$ has zero
central component. Thus the orbit of $f$ here denotes the orbit
of $\xi$ in Theorem~\ref{th:tri}.
Recall that the stable order compares
complexifications and retains every real orbit present over
a maximal complexification.

\subsection{The descent module and its quotients}

Let $V$ denote the defining space, with dimension taken over its
field of scalars. A row includes the isometry class of its
multiplicity line. Its length must be odd in the orthogonal case
and even in the symplectic and metaplectic cases. Both parities
are allowed in the unitary case. Let $a$ be a row of length $p$.
For $p>1$ use the orbit with one block of length $p$ and
$\dim V-p$ blocks of length one. The residual group $H$ is the
group of the orthogonal complement of $a$, with the linear and
metaplectic forms interchanged in the symplectic case.
The action of $H$ on $J_a(\pi)$ comes from the coinvariants of
$\pi$ tensored with the dual oscillator representation
\cite[(2.6) and \S2.3]{JLLMZ}. Choosing a polarization identifies
this space with the quotient in \eqref{eq:polar}. The full group
$H$ need not preserve the chosen polarization.

For an even unitary row fix a \emph{splitting character} of
$\mathbb C^\times$, a character restricting to the sign on
$\mathbb R^\times$. Use the resulting linear action of $H$ on
the oscillator space \cite[after (2.16)]{CJLZ}. If $p=1$, take
$J_a(\pi)=\pi|_H$. When the row exhausts $V$, the residual group
is trivial \cite[after (2.18)]{CJLZ}.

The \emph{first occurrence index} $p_*(\pi)$ is the
largest $p$ for which some $J_a(\pi)$ admits a nonzero continuous
equivariant map to an irreducible Casselman--Wallach representation
of the residual group \cite[(1.4)--(1.5) and Lemma~4.2]{CJLZ}.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:onto}
Let $J$ be a smooth Fr\'echet representation of moderate growth
of $H$. Fix finitely many pairwise inequivalent irreducible
Casselman--Wallach representations $\sigma$ of $H$. For each
$\sigma$ choose a linearly independent list of continuous $H$-maps
$q_{\sigma,j}:J\to\sigma$, $1\leqslant j\leqslant n_\sigma$.
Together they define an open surjection
\[
             J\longrightarrow\bigoplus_\sigma\sigma^{\oplus n_\sigma}.
\]
\end{lemma}
\begin{proof}
By Sun and Zhu \cite[Lemma~3.7 and \S1]{SZ} the map identifies
the quotient by its kernel topologically with its image. The
image is therefore complete and hence closed. If it were proper,
semisimplicity of the finite direct sum would give a nonzero
map from this sum onto a simple summand killing the image. By Schur's lemma this
would give a nontrivial linear relation among the maps to that
summand.
\end{proof}

Each $J_a(\pi)$ is smooth Fr\'echet of moderate growth
\cite[\S2.3]{JLLMZ}. Thus each nonzero map in the definition
of $p_*(\pi)$ is a quotient map even when $J_a(\pi)$ is not admissible.

\subsection{Composition along one row}
Let $a$ have length $p$ and let $\mathcal O'$ be a residual
orbit all of whose Jordan blocks have size at most $p$. Then
\begin{equation}\label{eq:onerow}
 \operatorname{Wh}_{\mathcal O'}(J_a(\pi))
       \cong \operatorname{Wh}_{a\oplus\mathcal O'}(\pi).
\end{equation}
For $p=1$ both sides are the continuous dual of $\pi$.
For $p>1$ apply Theorem~\ref{th:one} of
Appendix~\ref{sec:comp}. The Killing form for the residual group
is a positive multiple of the restricted form on its derived
algebra whenever $\mathcal O'$ is nonzero. The resulting positive
rescaling preserves the real orbit.

Jiang, Liu, Luo, Ma and Zhang \cite[Theorem~3.4]{JLLMZ}
formulated the law for two orthogonal summands. We give the proof
in the appendix because the exchange of subgroups requires
care even in the one-row case. Equal odd lengths can require
an extra exchange. In degree one the subgroup proposed for
exchange need not admit the required character. We keep the
polarization in that degree fixed.

To see that $D(\pi)\subseteq W(\pi)$, start at the end of a
descent. At the zero orbit take any nonzero continuous linear form on the
remaining representation. Its pullback through the preceding
quotient is still nonzero.
Equation~\eqref{eq:onerow} identifies the result with a functional
for the enlarged orbit. The row lengths are nonincreasing, so
we can repeat the argument up to $\pi$.

\subsection{Comparing maximal orbits by dimension}

Recall that $\mathrm{WF}(\pi)$ consists of the real orbits in
the leading term of the character. Write $\downarrow_{\mathbb R}$
for downward closure in the real order. Combining the inclusion just proved
with \eqref{eq:support} and Corollary~\ref{cor:all} gives
\begin{equation}\label{eq:descentinc}
            D(\pi)\subseteq W(\pi)=\downarrow_{\mathbb R}\mathrm{WF}(\pi).
\end{equation}
As in the proof of Lemma~\ref{lem:normal}, a proper real boundary
orbit has strictly smaller dimension. It is also strictly smaller
in the stable order, since its complexification lies in the
Zariski boundary of the larger complex orbit. In particular, every orbit in $D(\pi)$ of the leading dimension
already belongs to $\mathrm{WF}(\pi)$. It suffices to count
these orbits. If their number is $|\mathrm{WF}(\pi)|$, then
$D(\pi)$ contains all of $\mathrm{WF}(\pi)$ and
\eqref{eq:descentinc} gives both maximal-orbit identities in
Theorem~\ref{th:desc}.

For this count write $A(\pi)$ for the \emph{arithmetic wavefront set}
obtained by descending the parameter together with its component
group character \cite[\S5.3, (5.14)]{JLZ}. Write $T(\pi)$ for the real
orbit labels of the nonzero character coefficients in
\cite[(1.1)--(1.2) and the following paragraph]{JLLMZ}, with
the conventions of that paper. Jiang, Liu, Luo, Ma and Zhang
\cite[Corollary~6.2]{JLLMZ} prove
\begin{equation}\label{eq:chararith}
      \max_{\mathbb{R}} A(\pi)=\max_{\mathbb{R}} T(\pi).
\end{equation}
By Corollary~\ref{cor:all} the right side has the same
cardinality and orbit dimensions as $\mathrm{WF}(\pi)$. For this count we do not need to identify individual real
labels across Fourier conventions. Changing the sign or rescaling
the pairing permutes the real orbits and preserves their
dimensions and closure relations.

For the equality of maximal sets alone, the identity
$D(\pi)=A(\pi)$ of Jiang, Liu, Luo, Ma and Zhang
\cite[Theorem~2.5]{JLLMZ} now gives the required count.
To determine which of these orbits one can reach through a
specified quotient, we must follow the individual steps of a
descent.
\Needspace{14\baselineskip}
\subsection{Successive first occurrences}\label{sec:first}
\begin{proposition}\label{th:specified}
Suppose that $\pi$ is as in Theorem~\ref{th:desc}.
\begin{enumerate}
\item At each step choose any row at first occurrence and any
irreducible quotient of its module. Continue until the defining
space is exhausted. All parameters remain
generic and the row lengths are nonincreasing.
The orbits obtained in this way are precisely the maximal members of
both $D(\pi)$ and $W(\pi)$ for either order.
\item Fix such a first row $a$. If a maximal orbit in $W(\pi)$ is the direct
sum of $a$ and a residual orbit $\mathcal O'$, then every irreducible
quotient $\sigma$ of $J_a(\pi)$ has a model for $\mathcal O'$.
The orbit $\mathcal O'$ is itself obtained by successive first
occurrences on $\sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a given length the \emph{descent spectrum} is the union over
all rows of that length of the isomorphism classes of irreducible
quotients, with their residual groups \cite[(1.4)]{CJLZ}.
An \emph{enhanced parameter} is a local $L$-parameter together
with its component group character \cite[\S3.1]{JLZ}.
Chen, Jiang, Liu and Zhang
\cite[Definition~3.1 and Theorems~1.4, 1.5 and~4.1]{CJLZ}
identify $p_*(\pi)$ with the largest length for which the
enhanced parameter of $\pi$ admits an arithmetic descent.
At this length the spectrum consists precisely of the discrete
series whose enhanced parameters occur in that descent.

There is one contragredient to account for. A pairing with
$\tau$ gives a map $J_a(\pi)\to\tau^\vee$, and the spectrum
already lists $\tau^\vee$ \cite[(2.20), Definition~3.1 and Lemma~4.2]{CJLZ}.
Lemma~\ref{lem:onto} makes each nonzero map a quotient map.
The arithmetic descent also takes contragredients and requires
generic parameters \cite[Definition~3.1]{CJLZ}. We may therefore
repeat the comparison on any of the resulting quotients.

The comparison uses the union over all rows of a given length.
Multiplying the invariant pairing by a nonzero scalar and dividing
the nilpotent element by that scalar preserves the grading,
the character and the complementary space. This change permutes
the orbit labels at the given length and leaves the union
defining the spectrum unchanged. Chen, Jiang, Liu and Zhang use the
opposite grading element, so their negative degrees are our
positive degrees \cite[(2.13) and (2.16)]{CJLZ}.

In the unitary Fourier--Jacobi case the \emph{modified parameters}
of Jiang, Liu and Zhang \cite[\S\S4.4.4 and 5.1]{JLZ}
absorb the splitting character \cite[\S\S3.2.4 and 3.4]{CJLZ}.
Its weight on the circle is odd, so restoring ordinary parameters
shifts all weights by the same odd integer. Two choices give
actions of $H$ implementing the same automorphisms of the
Heisenberg group. For each $h\in H$ the two operators therefore
differ by a scalar, by irreducibility of the unitary oscillator
representation \cite[Theorem~2.12]{GGS20}. The scalars form a
character of $H$. It factors through the determinant since the
special unitary subgroup is connected with semisimple Lie algebra.
In particular the two actions agree on every subsequent unipotent
subgroup.

Let $S_\phi$ be the component group of the parameter $\phi$ of
$\pi$, with the conventions of Jiang, Liu and Zhang
\cite[\S\S3.1--3.2]{JLZ}. Suppose first that $S_\phi$ is nontrivial.
Their description of successive first descents
\cite[(7.12), Propositions~7.5--7.6, Definition~7.8 and
Proposition~7.9]{JLZ} associates a partition to the enhanced
parameter. The successive values of $p_*$ are its parts
in nonincreasing order, independently of the choices at each stage.
By \cite[Theorem~9.2]{JLZ} this is the partition of the unique
maximal orbit in $A(\pi)$ for the real closure order. Only the lengths enter the dimension calculation. We can
therefore compare the partitions without matching the signs of
individual rows across parametrizations.

By \eqref{eq:chararith}, $\mathrm{WF}(\pi)$ consists of a single orbit.
Its dimension is determined by the same partition, as one sees
by complexifying the triple and its centralizer.
Each chain of quotients at first occurrence therefore produces
an orbit in $D(\pi)$ of this same dimension. By \eqref{eq:descentinc}
this orbit must be the unique member of $\mathrm{WF}(\pi)$.

Now suppose that $S_\phi$ is trivial and $\dim V>0$.
Then $p_*(\pi)=\dim V$ except for even special orthogonal
groups, where the two lengths are $\dim V-1$ and one \cite[\S6.3, Definition 6.2 and Proposition 6.3]{JLZ}.
All regular real orbits occur in the leading term and admit models
\cite[Theorem 7.1, trivial component group case]{JLLMZ}.
Each regular model gives a quotient at first occurrence, since
the complement is zero or a line with trivial special orthogonal group.
Conversely every such chain gives a regular orbit. For $\mathrm{SO}(V)$ with $\dim V=2$ the group is abelian.
Every irreducible representation is a character and both
rows have length one. In
dimension one the only row gives the zero orbit, and in
dimension zero the chain is empty.

In both cases successive first descents exhaust $\mathrm{WF}(\pi)$. The
dimension argument in Section~\ref{sec:desc} now proves the first
assertion and both maximal-orbit identities in Theorem~\ref{th:desc}.

Finally, fix the first row $a$ and an arbitrary irreducible
quotient $\sigma$ at that row. Starting with $\sigma$, complete
the chain by successive first occurrences.
If $S_\phi$ is nontrivial, the maximal orbit is unique.
The chain and the given decomposition
$a\oplus\mathcal O'$ give the same orbit. To recover $\mathcal O'$, compare
the multiplicity forms in the two decompositions into
$\mathfrak{sl}_2$-modules. Only the form at length $p_*(\pi)$ has been
enlarged. Removing the same nondegenerate line from the two multiplicity
spaces subtracts the same signature on both sides. Thus the
remaining forms are isometric. For a skew-Hermitian
form we take the signature after multiplication by $i$.
For a special orthogonal group, any nonempty remainder in this
chain contains a row of odd length $l$. Reflection in a
nonisotropic line of the corresponding multiplicity space centralizes
the triple and acts on the defining space with determinant
$(-1)^l=-1$. Hence isometry
under the orthogonal group suffices to identify the special orthogonal
orbit as well. In the regular case with trivial component group the
residual orbit is zero. This proves the second assertion.
\end{proof}
\section{Counting irreducible quotients at first descent}\label{sec:quotients}

A quotient of the first descent module contributes a space of
functionals by pullback. We show that these contributions are
independent, identify their cokernel and give a family in which
they exhaust the original model.

\Needspace{5\baselineskip}
\subsection{Quotient maps and residual functionals}
\begin{proof}[Completion of the proof of Theorem~\ref{th:desc}]
Fix a row $a$ at first occurrence and a maximal orbit
$\mathcal O=a\oplus\mathcal O'$. Choose representatives once
and for all, including a polarization for the residual model.
By Proposition~\ref{th:specified} no Jordan block of $\mathcal O'$
has size greater than the length of $a$. Thus \eqref{eq:onerow} applies. Composing a quotient map
with a residual functional on its target defines a map to the model of $\pi$.
As $\sigma$ and the quotient map vary, we obtain an injection
\begin{equation}\label{eq:inj}
 \bigoplus_\sigma
 \operatorname{Hom}^{\mathrm{cont}}_H(J_a(\pi),\sigma)
    \otimes\operatorname{Wh}_{\mathcal O'}(\sigma)
        \lhook\joinrel\longrightarrow
     \operatorname{Wh}_{\mathcal O}(\pi).
\end{equation}
To prove injectivity, take a tensor in the kernel. It involves
only finitely many $\sigma$ and finitely many maps for each
$\sigma$. For each target, express the tensor using a basis of
the span of these maps. Lemma~\ref{lem:onto} now allows
one to prescribe the images in the resulting copies of the
quotients independently. Testing a vector in one copy at a time
shows that each residual functional is zero.

By Proposition~\ref{th:specified} every summand is nonzero.
The target has finite dimension $m_{\mathcal O}(\pi)$ by
Theorem~\ref{th:tri}. Hence there are only finitely many summands,
and both factors of each summand are finite dimensional. This
proves the inequality in \eqref{eq:weighted}.

We can now choose bases of all these Hom spaces at once.
Write $n_\sigma$ for their dimensions. The common kernel of
the basis maps is $R_a$, since they span all quotient maps.
By Lemma~\ref{lem:onto} the resulting sequence
\[
 0\longrightarrow R_a\longrightarrow J_a(\pi)
      \longrightarrow\bigoplus_\sigma\sigma^{\oplus n_\sigma}
      \longrightarrow0
\]
is strictly exact. The kernel $R_a$ is closed and inherits
smoothness and moderate growth from $J_a(\pi)$. Apply
Theorem~\ref{th:exact} for the group $H$ and the residual orbit.
Restriction to $R_a$ now identifies the cokernel of
\eqref{eq:inj} with $\operatorname{Wh}_{\mathcal O'}(R_a)$.
Taking dimensions gives the equality in \eqref{eq:weighted}.
In particular, the upper bound is attained exactly when this
residual model vanishes.
\end{proof}

For a fixed quotient $q:J_a(\pi)\to\sigma$ and any residual orbit
$\mathcal O'$, the universal property of the quotient gives
\[
 q^*\operatorname{Wh}_{\mathcal O'}(\sigma)
 =\{\lambda\in\operatorname{Wh}_{\mathcal O'}(J_a(\pi)):
                      \lambda|_{\ker q}=0\}.
\]
For the orbit in Proposition~\ref{th:specified} this subspace is
nonzero. As the following examples show, it can be proper even
when $\mathcal O$ has just two rows of length greater than one.
\subsection{Equality for holomorphic discrete series}\label{sec:equality}

For holomorphic discrete series of indefinite unitary groups,
the quotients at first occurrence account for the entire model.
For simple Hermitian groups of tube type, the model dimension
equals the dimension of the lowest $K$-type, as shown by Wallach
\cite[Corollary~1 and Theorem~5]{Wal} and by Frahm, \'Olafsson
and {\O}rsted \cite[Theorem~A(1)]{FOO}. For the corresponding
Plancherel multiplicity in the non-tube case, see the latter
authors' account of Yamashita's result \cite[Theorem~B and the ensuing discussion]{FOOn}.

We compute the model dimension from the associated cycle.
Independently, we sum the residual multiplicities over the
interlacing parameters for $\mathrm U(k-1)$ in $\mathrm U(k)$.
Comparing the two numbers will determine the multiplicity of
each quotient as well as their relation to the Goldie rank.

Write $n:=P+Q$ with $P,Q>0$ and take $G=\mathrm U(P,Q)$.
We use the parameter convention of Jiang, Liu, Luo, Ma and Zhang
\cite[\S\S4.1--4.2, 5.3--5.4]{JLLMZ}.
Choose integers
$\alpha_1<\cdots<\alpha_n$ of parity $n-1$.
The summands of the discrete parameter are the characters
$z\mapsto(|z|/z)^{\alpha_i}$. Take the enhancement
\[
  \delta:=(\underbrace{-,\ldots,-}_{Q},
          \underbrace{+,\ldots,+}_{P}),\qquad
  \chi_i:=(-1)^{n-i}\delta_i .
\]
Here $\delta$ gives the signs in Harish-Chandra coordinates and
$\chi$ is the component group character. Denote the corresponding
discrete series by $\pi_\alpha$. We choose the complex structure for
which these discrete series are holomorphic. For a list $A$ of increasing
integers put
\[
  d(A):=\prod_{i<j}\frac{A_j-A_i}{2(j-i)}.
\]
Write $\alpha^-$ and $\alpha^+$ for the two consecutive blocks.

\Needspace{11\baselineskip}
\begin{theorem}\label{th:equal}
For $\pi_\alpha$ we have $p_*(\pi_\alpha)=2$, and there is a unique
row $a$ at first occurrence up to conjugacy. Write the maximal orbit
as $\mathcal O=a\oplus\mathcal O'$. The map \eqref{eq:inj} is an
isomorphism and every quotient in it has multiplicity one.
In particular $\operatorname{Wh}_{\mathcal O'}(R_a)=0$.
The sum in \eqref{eq:weighted} and its upper bound are both
\[
 d(\alpha^-)\,d(\alpha^+)
    =\operatorname{Grk}(U/\operatorname{Ann}_U X_{\pi_\alpha}).
\]
\end{theorem}

\begin{proof}
In the indicated ordering the regular Harish-Chandra parameter
has coordinates $\lambda_i=-\alpha_i/2$
\cite[(5.9) and Proposition~5.4]{JLLMZ}.
Use the upper triangular positive roots. Write $\rho_c$ for the
half-sum of the positive compact roots. In the complexified Lie
algebra let $\mathfrak p^+$ and $\mathfrak p^-$ be the upper and
lower off-diagonal blocks for the decomposition of sizes $Q,P$.
The minimal $K$-type $V_\Lambda$ has highest weight
$\Lambda=\lambda+\rho-2\rho_c$. Every other highest weight is
obtained by adding positive noncompact roots
\cite[Theorem~5.1]{JLLMZ}. Every such root takes value one on $Z=\operatorname{diag}(1_Q,0_P)$.
Consequently $Z$ has its smallest eigenvalue on $V_\Lambda$. Since $\mathfrak p^-$
lowers this eigenvalue by one, it kills $V_\Lambda$. The compact Weyl dimension formula
gives $\dim V_\Lambda=d(\alpha^-)d(\alpha^+)$.

In fact the Harish-Chandra module is freely generated by this
type over $S(\mathfrak p^+)$. Induce $V_\Lambda$ from
$\mathfrak k_{\mathbb C}+\mathfrak p^-$, where
$\mathfrak k_{\mathbb C}$ is the block diagonal algebra.
The induced module maps onto the given simple module. For the Borel with positive compact roots and negative
noncompact roots its highest weight is $\Lambda$, and the
half-sum is $2\rho_c-\rho$. Any nonzero submodule contains a
highest weight vector, by the upper bound on weights for this
Borel. Its shifted weight must be a permutation of $\lambda$.
The first $Q$ entries of $\lambda$ have the largest possible
sum among all choices of $Q$ entries. Since the shift is the
same for both weights, the $Z$-eigenvalue of the new vector
cannot exceed that of the inducing type. Polynomial degree $j$ adds exactly $j$
to this eigenvalue. The vector must have degree zero, so the
submodule contains the whole inducing type.

The filtration by polynomial degree therefore gives the linear
space $(\mathfrak p^+)^*$ as associated variety, with generic
multiplicity $\dim V_\Lambda$. By the cycle comparison of
Schmid and Vilonen \cite[Theorem~1.4]{SV00} and
Theorem~\ref{th:tri},
\begin{equation}\label{eq:holsize}
          m_{\mathcal O}(\pi_\alpha)=d(\alpha^-)d(\alpha^+).
\end{equation}
The formula also holds when a block is empty, by the compact
dimension formula at the zero orbit.

Consider the coherent family through $\lambda=\rho$ with the same
two blocks, using the full weight lattice of $\mathrm{GL}_n$.
All the $\pi_\alpha$ above are its regular dominant members.
Indeed the shifted weights for the Borel just used are $\rho$
and $\lambda$, since $\Lambda+(2\rho_c-\rho)=\lambda$.
Both parameters lie in the chamber for the original upper
triangular system. By \eqref{eq:unique} translation of the
ordinary Verma module for the new Borel therefore gives the
Verma module at the new parameter. Translation of its simple quotient is a nonzero
simple quotient at the new regular parameter. This identifies the
Harish-Chandra modules since $K$ is connected. At $\rho$ the
product in \eqref{eq:holsize} is one, so both the actual rank and
the positive integer $c_{\mathcal O}$ are one by
Theorem~\ref{th:goldie}. This proves the rank formula.

It remains to count the residual models. The adjacent signs of
$\chi$ change at every index except $Q$. The first descent rule
\cite[Proposition~7.3]{JLZ} therefore gives $p_*(\pi_\alpha)=2$.
The explicit rule for the signs \cite[(4.8)--(4.9) and Table~1]{JLLMZ}
indexes the modified residual parameters by pairs of lists
$(\beta^-,\beta^+)$. Within each
block choose one integer of the opposite parity strictly between
each pair of consecutive entries. At a change at index $j$ the new
sign is $(-1)^{n-j+1}\chi_n$. Its index in the shorter list
is $j$ for $j<Q$ and $j-1$ for $j>Q$. Converting back to
Harish-Chandra coordinates gives $Q-1$ minus signs followed by
$P-1$ plus signs, on $\mathrm U(P-1,Q-1)$. The common shift that restores ordinary parity changes neither
these positions nor the differences within each block.

While both blocks are nonempty, the last sign $\chi_n$ equals
$+1$ at each step. The rule therefore gives length-two rows
with the same end sign. Once a block is empty the remaining
group is compact. Thus the multiplicity form at length two
is definite.
The two columns of the signed Young tableau give the same
conclusion \cite[Theorem~5.7(i)]{JLLMZ}. A simultaneous reversal of signs
leaves definiteness unchanged. By Proposition~\ref{th:specified}
every row at first occurrence extends to this maximal orbit. All
its length-two lines are isometric, so every such quotient occurs
for the same $a$. The first descent spectrum theorem
\cite[Theorem~1.5]{CJLZ} now gives one isomorphism class for
each pair of lists. By \eqref{eq:holsize} the corresponding
residual dimension is $d(\beta^-)d(\beta^+)$.

For each block $A$ we need the dimension identity for restriction
from $\mathrm U(k)$ to $\mathrm U(k-1)$, where $k=|A|$,
\[
                        d(A)=\sum_B d(B).
\]
Here $B$ ranges over precisely the lists just described. To check
the parity and the endpoints directly, put $x_i=(A_i-A_1)/2$.
Then $d(A)=\det[\binom{x_i}{j-1}]_{i,j=1}^k$ by the Vandermonde
formula. For $B$ the same determinant of size $k-1$ uses
$y_i=(B_i-A_1-1)/2$ with $x_i\leqslant y_i<x_{i+1}$.
Summing independently in each row replaces $\binom{y_i}{j-1}$
by $\binom{x_{i+1}}j-\binom{x_i}j$. These differences give
$d(A)$ by subtracting consecutive rows in its determinant and
expanding along the first column. Multiplying the two sums gives the full dimension in
\eqref{eq:holsize} even if each quotient is counted only once.
Each residual dimension is positive. Thus \eqref{eq:inj} leaves
room for exactly one copy of each quotient and has zero cokernel.
\end{proof}

For instance, take $P=Q=2$,
$\alpha=(-7,-1,1,3)$ and $\chi=(+,-,-,+)$. The three modified
residual lists are $(-6,2)$, $(-4,2)$ and $(-2,2)$.
Each contributes one dimension to a three-dimensional model on
the orbit of partition $(2,2)$. A nonzero functional from any
one summand cannot factor through either of the other two quotients.
\appendix
\section{Composition of Whittaker models for orthogonal summands}\label{sec:comp}

We give a proof of the composition law of Jiang, Liu, Luo,
Ma and Zhang \cite[Theorem~3.4]{JLLMZ} for two orthogonal summands.
We use compatible invariant forms at the two stages and allow
a zero second orbit. A single first row over $\mathbb R$
gives \eqref{eq:onerow}.
The proof uses gradings and changes of polarization, so it
works over any local field of characteristic zero. We keep track
of the invariant form, since rescaling it can change the orbit
label over such a field.

Let $F$ be a local field of characteristic zero. Take a unitary, special
orthogonal, symplectic or metaplectic group over $F$ and a smooth
representation $\pi$, genuine on the cover. Over archimedean fields
we require $\pi$ to be nuclear Fr\'echet of moderate growth
\cite[\S2 and Theorem 3.4]{JLLMZ}. We use a fixed nontrivial unitary
additive character $\psi$ of $F$. In this appendix $\mathfrak g$ denotes the full Lie algebra
of the group over $F$. Write $V=V'\perp V''$ for an
orthogonal decomposition of the defining space. On $V'$ take
a triple $(h',e',f')$ for which every Jordan block of $f'$ has
size at least $p>1$. On $V''$ take a triple $(h'',e'',f'')$
for which the largest Jordan block of $f''$ has size
$q\leqslant p$. Individual blocks need not be nondegenerate.
The zero orbit on $V''$ is allowed. Put $q=0$ if $V''=0$.
Extend both triples by zero to $V$. Write
\[
  f:=f'+f'',\qquad h:=h'+h'',\qquad
  \mathfrak g=\mathfrak a\oplus\mathfrak b\oplus\mathfrak m,\quad
  \mathfrak a:=\mathfrak g(V'),\quad \mathfrak b:=\mathfrak g(V''),
\]
where $\mathfrak m$ is the off-diagonal space. Take for $B$ the matrix trace
pairing on $\mathfrak g$ or a fixed nonzero $F$-multiple of it. For unitary
groups $\operatorname{tr}(XY)$ is fixed by the field involution and
hence lies in $F$. Only the restriction of $B$ to the
derived algebra enters the construction. Use $B|_{\mathfrak b}$ in the
residual group, whose Lie algebra is $\mathfrak b$ even when its cover changes.
Put $\xi:=B(f,\cdot)$ and define $\xi',\xi''$ similarly. Write $\operatorname{Wh}_f$ for
the generalized Whittaker model with character $\psi\circ\xi$ in
logarithmic coordinates. The twisted Jacquet module
$\mathcal J_{f'}(\pi)$ is obtained by tensoring with the dual
oscillator for $f'$ and taking coinvariants under the positive
subgroup for $h'$ \cite[(2.6)]{JLLMZ}. We take Hausdorff
coinvariants and completed projective tensor products in the
archimedean case.

\Needspace{10\baselineskip}
\begin{theorem}\label{th:one}
With these conventions, for every such $\pi$ there is an isomorphism
\begin{equation}\label{eq:composition}
            \operatorname{Wh}_{f'+f''}(\pi)\cong \operatorname{Wh}_{f''}(\mathcal J_{f'}(\pi)).
\end{equation}
If the residual pairing equals $b B|_{\mathfrak b}$ on its derived
algebra for $b\in F^\times$, the right-hand side with this pairing is isomorphic to
$\operatorname{Wh}_{f'+b f''}(\pi)$. For $F=\mathbb{R}$ and $b>0$ this is the same real orbit
as $f'+f''$.
\end{theorem}

Indeed $bf''$ has the same grading, with raising element $b^{-1}e''$.
Over $\mathbb{R}$, for $b>0$ conjugation by $\exp(-(\log b)h''/2)$ performs this scaling
while fixing $f'$. The intrinsic Killing forms on the two derived
algebras in a given real classical tower differ on restriction by a
positive scalar whenever a residual nonzero nilpotent exists.
On $\mathfrak{sp}_{2n}$ the constant multiplying trace is $2n+2$,
on $\mathfrak{so}_M$ it is $M-2$, and on the derived algebra of
$\mathfrak u(P,Q)$ it is $2(P+Q)$. These constants follow by summing
the squares of the roots on a complex diagonal Cartan subalgebra.
If $f''=0$, \eqref{eq:composition} is just the dual description
of $\mathcal J_{f'}(\pi)$.

\subsection{Weights and brackets}

Write $\mathfrak m_{r,s}$ for the joint weight space in
$\mathfrak m$ on which $h',h''$ act by $r,s$ respectively.
Its total degree is $d=r+s$. An off-diagonal matrix is a map
$V''\to V'$ together with its negative adjoint. For unitary groups
one takes the underlying $F$-space. Thus a Jordan block of size
$P\geqslant p$ on $V'$ contributes weights
$r=1-P,3-P,\ldots,P-1$. The weights on each block of $V''$
also vary in steps of two and satisfy $|s|\leqslant q-1$.

The bracket of $\mathfrak m_{r,s}$ and $\mathfrak m_{t,u}$ takes values in
$\mathfrak a_{r+t}$ if $s+u=0$ and in $\mathfrak b_{s+u}$ if $r+t=0$,
adding the two possibilities when both conditions hold and giving
zero when neither holds. Subscripts on $\mathfrak a$ or $\mathfrak b$ use the grading
of that summand. The functional $\xi$ vanishes on all summands except
$\mathfrak a_2$ and $\mathfrak b_2$.

\subsection{The starting polarization}
On the degree-one space for $h'$ the alternating form is
$\xi'([\cdot,\cdot])$. This space is $\mathfrak a_1\oplus\bigoplus_s\mathfrak m_{1,s}$,
an orthogonal sum of the diagonal and off-diagonal parts for this
form. Opposite $s$-weights pair perfectly. Take a Lagrangian $L_a$
in $\mathfrak a_1$ (zero in the one-row case). For the off-diagonal part put
\[
    L':=\bigoplus_{s>0}\mathfrak m_{1,s}\oplus L_0,\qquad
    L_0\subseteq\mathfrak m_{1,0}\ \text{Lagrangian}.
\]
An absent weight space contributes zero. In $\mathfrak b_1$ choose a Lagrangian $L''$
for $\xi''([\cdot,\cdot])$ and set
\[
 \mathfrak n'':=L''\oplus\mathfrak b_{\geqslant2},\quad
 \mathfrak a_+:=L_a\oplus\mathfrak a_{\geqslant2},\quad
 H_+:=\mathfrak a_+\oplus\mathfrak n'',
\]
\[
 \mathfrak n':=\mathfrak a_+\oplus L'\oplus\bigoplus_{r\geqslant2,s}\mathfrak m_{r,s}.
\]
The group $N'':=\exp\mathfrak n''$ preserves $L'$ since its
Lie algebra raises the second weight. Thus it preserves
$\mathfrak n'$ and the character on $\exp\mathfrak n'$.
We claim that the $N''$-action on the Jacquet module agrees
with its natural action on the twisted coinvariants of $\pi$
by $\exp\mathfrak n'$. To see this, realize the dual oscillator by induction
from the inverse character on $\exp\mathfrak n'$. The polarization stabilizer
acts by change of variables with the usual scalar on the inducing
line. On the unipotent group $N''$ this scalar is one. In the
Schr\"odinger model the linear changes have determinant one and the
quadratic multipliers have value one at the origin. We use only the canonical splitting of the
metaplectic cover over $N''$. Thus the polarized coinvariant
isomorphism and its dual by Frobenius reciprocity are
$N''$-equivariant. This is also the action on representatives
described by Gomez, Gourevitch and Sahi
\cite[Lemmas 2.14, 2.16 and 2.24(iii)]{GGS20}, restricted to the unipotent
subgroup and with the inverse character in the tensor product.

Consequently $\operatorname{Wh}_{f''}(\mathcal J_{f'}(\pi))$ is the space of continuous
functionals on $\pi$ transforming by $\psi\circ\xi$ on the exponential of
\begin{equation}\label{eq:start}
         H_+\oplus L'\oplus\bigoplus_{r\geqslant2,s}\mathfrak m_{r,s}.
\end{equation}
All characters of exponential groups below are evaluated on their
logarithms.

\subsection{Which weight spaces must be exchanged}
For $i\geqslant1$ put
\[
 X_i:=\bigoplus_{\substack{r\geqslant2\\r+s=2-i}}\mathfrak m_{r,s},
 \qquad
 Y_i:=\bigoplus_{\substack{r\leqslant0\\r+s=i}}\mathfrak m_{r,s}.
\]
The bounds on the weights give $X_i=Y_i=0$ for $i>q-1$.
For two single rows of equal odd length $p=q$, the weights
$(2,1-q)$ and $(0,q-1)$ occur at $i=q-1$. In this example
the range ending at $p-2$ in the proof of Jiang, Liu, Luo,
Ma and Zhang \cite[\S3, proof of Theorem~3.4]{JLLMZ}
omits the last pair. We include that pair. At the other end of the range, a
nondegenerate pairing alone does not suffice for an exchange.
We retain $X_1$ and exchange only for $i\geqslant2$.
We will also need the pairing at $i=1$ to check that our final
polarization has the right dimension.
\Needspace{7\baselineskip}
\begin{lemma}\label{lem:pair}
The pairing $(x,y)\mapsto\xi([x,y])$ between $X_i$ and $Y_i$
is perfect.
\end{lemma}
\begin{proof}
Group the Jordan blocks of $f'$ by size $P$, retaining the
full multiplicity space at each size. Work on one such summand.
For a weight $(r,s)$ in $X_i$ the matching weight $(2-r,-s)$
occurs in $Y_i$. Conversely for a weight $(t,u)$ in $Y_i$ we have
$t=i-u\geqslant 2-q\geqslant 2-P$. The lowest weight $1-P$ is excluded.
By parity $t\geqslant3-P$, hence $2-t\leqslant P-1$ is an available weight.
The $f'$ part of the pairing is perfect on these matching spaces.
Indeed $\operatorname{ad} f'$ takes the weight space for $(r,s)$
isomorphically to that for $(r-2,s)$ when $r\geqslant2$.
By invariance, $B$ pairs the latter space perfectly with the
space of opposite weight $(2-r,-s)$. The $f''$ part can pair
$(r,s)$ only with $(-r,2-s)$. This is the diagonal match for
$(r+2,s-2)$ whenever the latter space occurs. Ordering by $r$
therefore gives a block triangular matrix with invertible
diagonal.
\end{proof}

\subsection{Change of polarization}
We proceed in the order $i=q-1,q-2,\ldots,2$. If $q\leqslant2$,
there is nothing to exchange. At step $i$ put
\[
 \mathfrak c_i:=H_+\oplus L'\oplus
   \bigoplus_{\substack{r\geqslant2\\r+s\geqslant3-i}}\mathfrak m_{r,s}
       \oplus
   \bigoplus_{\substack{r\leqslant0\\r+s\geqslant i+1}}\mathfrak m_{r,s},
 \qquad
 P_i:=\mathfrak c_i\oplus X_i\oplus Y_i.
\]
All summands in $P_i$ strictly raise weights on $V$ for the diagonal
operator
\[
                h'+h''+(i-1)\operatorname{sgn}(h').
\]
Here the sign is defined on each $h'$-weight space and is zero
on the zero weight. An element of $\mathfrak m_{r,s}$ raises the weight by
$d+(i-1)\operatorname{sgn}(r)$ in both matrix blocks.
This increase is positive for every joint weight in $P_i$. On the first diagonal block the function
$r\mapsto r+(i-1)\operatorname{sgn}(r)$ is strictly increasing.
On the second block the operator is $h''$. Thus all groups
obtained by exponentiation at this step are unipotent.

We verify that $P_i$ is a Lie algebra and that the only
brackets detected by $\xi$ pair $X_i$ with $Y_i$. A homogeneous
element of $H_+$ increases one of $r,s$ whenever its bracket
with $\mathfrak m_{r,s}$ is nonzero. If the first
weight increases from $r\leqslant0$ to $1$, the second weight
is positive, so the result lies in $L'$. Bracketing $H_+$ with
$L_0$ gives larger total degree and stays in $\mathfrak c_i$. Therefore $[H_+,P_i]\subseteq\mathfrak c_i$
and the character kills this bracket, using isotropy of $L_a$ and $L''$.
Two joint weight spaces with $r,t\geqslant2$ bracket only into
$\mathfrak a_{\geqslant4}$. Those with $r,t\leqslant0$ can
contribute only to $\mathfrak b_{\geqslant2i}$,
since their second weights are positive. For one from each range
the summed total degree is at least two, with equality possible
only for $X_i,Y_i$. The bracket of $L'$ with any summand
having $r\geqslant2$ lies in $\mathfrak a_{\geqslant3}$.
For $r\leqslant0$ its total degree is at least $i+1$.
Finally $[L',L']\subseteq\mathfrak a_2$ is killed by $\xi$ by construction.
It follows that
\[
  [P_i,P_i]\subseteq\mathfrak c_i,\qquad
  \xi([\mathfrak c_i,P_i])=\xi([X_i,X_i])=\xi([Y_i,Y_i])=0 .
\]
By Lemma~\ref{lem:pair} the radical of $\xi([\cdot,\cdot])$
on $P_i$ is exactly $\mathfrak c_i$. Thus
$\mathfrak c_i\oplus X_i$ and $\mathfrak c_i\oplus Y_i$ are
maximal isotropic subalgebras. The change of polarization in
Section~\ref{sec:exact}, with $\mathfrak u=P_i$ and $\mathfrak c=\mathfrak c_i$,
identifies the two spaces of equivariant functionals on $\pi$.
Use $\psi^{-1}\circ\xi$ in logarithmic coordinates for induction.
Over a nonarchimedean field the same two results apply with
smooth compact induction. Over $\mathbb C$ write $\psi(z)=e^{i\ell(z)}$
with $\ell$ real linear and use $\ell\circ\xi$ in the real argument.
The radical is unchanged, since a nonzero complex linear form
is onto. The argument requires $\xi([Y_i,Y_i])=0$ and allows
$[Y_i,Y_i]\ne0$.

\subsection{The polarization for the sum}
In \eqref{eq:start}, replace $X_i$ by $Y_i$ in descending order
down to $i=2$. This gives all weight spaces of total degree at least two
and the following subspace of degree one,
\[
              L_a\oplus L''\oplus L_0\oplus X_1 .
\]
The diagonal and off-diagonal blocks are orthogonal for the
alternating form. On the diagonal $L_a\oplus L''$ is Lagrangian
by construction. In the off-diagonal space
$X_1\oplus\mathfrak m_{1,0}\oplus Y_1$, the bracket rules give
isotropy of $L_0\oplus X_1$ and Lemma~\ref{lem:pair} gives half
the dimension. This proves Theorem~\ref{th:one}.

\subsection{The obstruction in degree one}
The root exchange lemma of Jiang, Liu, Luo, Ma and Zhang
\cite[Lemma 3.2]{JLLMZ} requires abelian subgroups. A degree-one
exchange can fail already in $\mathrm U(2,3)$. Take the Hermitian
form $J_3\oplus J_2$ over $\mathbb C/\mathbb R$, where
\[
 J_3=\begin{pmatrix}0&0&1\\0&-1&0\\1&0&0\end{pmatrix},
 \qquad J_2=\begin{pmatrix}0&i\\-i&0\end{pmatrix}.
\]
Use diagonal elements $\operatorname{diag}(2,0,-2)$ and
$\operatorname{diag}(1,-1)$. The lowering operators have ones
on the first subdiagonal and the raising operators have $2,2$
and $1$, respectively, on the first superdiagonal. For the
$3\times2$ matrix $T_z=zE_{22}$, with $*$ denoting conjugate
transpose, put
\[
        A_z=\begin{pmatrix}
               0&T_z\\-J_2^{-1}T_z^*J_3&0
             \end{pmatrix}\in\mathfrak m_{0,1}\subseteq Y_1 .
\]
Multiplication gives $[A_1,A_i]=-2e''$, so
$\xi([A_1,A_i])=-2B(f'',e'')\ne0$.
A character must be trivial on commutators. Hence no character
on the proposed enlargement can restrict to the prescribed
character on the common subgroup. Retaining $X_1$
avoids this obstruction.
\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}